\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb}
\usepackage[paper=a4paper,left=28mm,right=28mm,top=25mm,bottom=25mm]{geometry}
\usepackage{microtype,booktabs}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\definecolor{waveblue}{HTML}{145F93}
\definecolor{waveorange}{HTML}{B64A0E}
\usepackage[hypertexnames=false,bookmarksnumbered,colorlinks=true,linkcolor=MidnightBlue,
 citecolor=MidnightBlue,urlcolor=MidnightBlue,
 pdftitle={Uniform-time global exact control of three-dimensional semilinear waves},
 pdfauthor={Haibo Lu}]{hyperref}
\usepackage{bookmark}
\ifdefined\pdftrailerid
  \pdftrailerid{}
\fi
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{integraldisplay}{222B}
  \pdfglyphtounicode{integraltext}{222B}
  \pdfglyphtounicode{summationdisplay}{2211}
  \pdfglyphtounicode{summationtext}{2211}
  \pdfglyphtounicode{productdisplay}{220F}
  \pdfglyphtounicode{producttext}{220F}
  \pdfglyphtounicode{uniondisplay}{22C3}
  \pdfglyphtounicode{vextendsingle}{007C}
  \pdfglyphtounicode{vextenddouble}{2016}
  \pdfglyphtounicode{hatwide}{005E}
  \pdfglyphtounicode{mapsto}{007C}
  \def\mapmathsize#1{%
    \pdfglyphtounicode{parenleft#1}{0028}%
    \pdfglyphtounicode{parenright#1}{0029}%
    \pdfglyphtounicode{bracketleft#1}{005B}%
    \pdfglyphtounicode{bracketright#1}{005D}%
    \pdfglyphtounicode{braceleft#1}{007B}%
    \pdfglyphtounicode{braceright#1}{007D}%
    \pdfglyphtounicode{radical#1}{221A}}
  \mapmathsize{big}\mapmathsize{Big}\mapmathsize{bigg}\mapmathsize{Bigg}
\fi
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\HH}{\mathcal H}
\newcommand{\EE}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\one}{\mathbf 1}
\newcommand{\dd}{\,d}
\newcommand{\ii}{\mathrm i}
\newcommand{\eps}{\varepsilon}
\newcommand{\la}{\lambda}
\newcommand{\Om}{\Omega}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\inter}{\operatorname{int}}
\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\Ima}{\operatorname{Im}}
\newcommand{\gc}{T_{\mathrm{GCC}}}
\newcommand{\Qc}{Q_{\mathrm c}}
\newcommand{\Qo}{Q_{\mathrm o}}
\newcommand{\Qm}{Q_{\mathrm m}}
\newcommand{\Nc}{N_{\mathrm c}}
\newcommand{\Duh}{\mathcal D}
\newcommand{\VV}{\mathcal V}
\newcommand{\TT}{\mathcal T}
\newcommand{\Ra}{\Longrightarrow}
\newcommand{\Rel}[1]{\mathrel{\mathop{\Longrightarrow}\limits_{#1}}}
\newcommand{\nn}[1]{\left\lVert #1\right\rVert}
\newcommand{\parthead}[1]{\par\noindent\textbf{#1.}\enspace}
\newcommand{\sect}[1]{Section~\ref{#1}}
\newcommand{\app}[1]{Appendix~\ref{#1}}
\newcommand{\thm}[1]{Theorem~\ref{#1}}
\newcommand{\lem}[1]{Lemma~\ref{#1}}
\newcommand{\prop}[1]{Proposition~\ref{#1}}
\newcommand{\cor}[1]{Corollary~\ref{#1}}
\newcommand{\defn}[1]{Definition~\ref{#1}}
\newcommand{\ex}[1]{Example~\ref{#1}}
\newcommand{\pwp}{\textup{(OA)}}
\newcommand{\sepcond}{\textup{(S)}}
\newcommand{\balcond}{\textup{(B)}}
\newcommand{\Ps}{\mathcal P}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Div}{div}
\DeclareMathOperator{\Id}{Id}
\DeclareMathOperator{\Lip}{Lip}

\title[Uniform-time control of semilinear waves]{Uniform-time global exact control of\\
three-dimensional semilinear waves}
\author{Haibo Lu}
\address{Shanghai Institute of Technology}
\date{}
\begin{document}
\begin{abstract}
We consider defocusing subcritical Dirichlet waves on smooth bounded
open sets in three dimensions. We prove that a force acting near the
entire boundary can join arbitrary finite-energy states in a time
independent of both states. For the cubic equation, geometric control
suffices for every time greater than eight times the geometric control
time. For a reaction $f$ put $I_\pm(R)=\int_0^{\pm R}f(s)\dd s$
and $I_f=I_++I_-$. The same bound holds if $I_f(R)/R^3$ is
unbounded on $[1,\infty)$ and $I_+(R)-I_-(R)=o(I_f(R))$ as
$R\to\infty$. We produce signed forces in an averaged equation
by coupling two harmonics of reflected waves. For general reactions we study
when nearby rays refocus simultaneously in both transverse directions.
Under geometric control we obtain uniform times for strictly convex
domains with analytic boundary and for a residual set of smooth
domains. The extension to arbitrary smooth domains under geometric
control is conditional on either of two optical results of Peng~and~Wu.
\end{abstract}
\maketitle
\markboth{Uniform-time control of semilinear waves}{Uniform-time control of semilinear waves}
\section{The control time and the two endpoint states}\label{sec:intro}

Can a force acting in a prescribed region steer a defocusing wave
to rest in a fixed time, however large the initial energy?
Dehman, Lebeau and Zuazua \cite[Theorem~3, Corollary~4 and
Remark~(1), pp.~529--530]{DLZ} proved exact controllability from
a neighborhood of the boundary in a time depending on an energy
bound for the two endpoint states. They asked whether the time
could be chosen independently of that bound. Coron, Krieger and
Xiang \cite[\S1.3.1, p.~11]{CKX} single out the cubic equation as
an instance of this question. Their Proposition~1.5 concerns
connections between homotopic steady wave maps.

We give conditions under which one can fix the control time before
specifying either endpoint. The size and frequency of oscillation
of the control may depend on both states.

\subsection{The equation and geometric control}
Let $\Om\subset\R^3$ be a smooth bounded open set. Write
$\HH=H^1_0(\Om)\times L^2(\Om)$ and $u[t]=(u(t),\partial_t u(t))$.
For a relatively open set $W\subset\overline\Om$, put
$\omega=W\cap\Om$. We consider the Dirichlet wave equation
\begin{equation}\label{eq:wave}
 Pu+\theta(x)f(u)=\one_\omega g,\qquad
 P=\partial_t^2-\Delta,\qquad u|_{\partial\Om}=0 .
\end{equation}
The spatial coefficient is either $\theta=1$ or a fixed nonnegative
function $\theta\in C_c^\infty(\Om)$. Throughout, we assume that
\begin{equation}\label{eq:dlz}
 \begin{gathered}
 f\in C^3(\R;\R),\qquad f(0)=0,\qquad s f(s)\ge0,\\
 |f^{(j)}(s)|\le C(1+|s|)^{p_0-j},\qquad j=1,2,3,\qquad 1\le p_0<5 .
 \end{gathered}
\end{equation}
These are the bounded-domain assumptions of \cite[(1.2), (1.3),
(1.12)]{DLZ}. In particular $f$ may vanish identically on one
half-line. Our control is a volume force, extended by zero from $\omega$.

We use interior geometric control in the sense of Burq, Dehman and
Le Rousseau \cite[Definitions~2.7, 2.8, 2.10 and Theorem~2.9]{BDL1}.
We require that for some $l>0$ every maximal generalized
bicharacteristic of $P$ with nonzero time covector meet the set
over $(0,l)\times W$. This geometric control condition (GCC)
includes gliding rays and all continuations wherever continuation
is nonunique. We write $\gc(W)$ for the infimum of such $l$.
In physical time the speed in the interior is one.

\subsection{Results}
Our first result gives two ways to obtain a uniform time. We can
impose a condition on the reaction alone, or allow the full
class \eqref{eq:dlz} and impose a geometric condition. To compare
the growth of $f$ on the two half-lines, put
\begin{equation}\label{eq:mass}
 g_\pm(x)=\pm f(\pm x)\quad(x>0),\quad I_\pm(R)=\int_0^R g_\pm(x)\dd x,
 \quad I_f=I_++I_-,\quad M_f(R)=\frac{I_f(R)}{R^3}.
\end{equation}
The sign condition gives $g_\pm\ge0$. We test boundedness of
$M_f$ on $[1,\infty)$. The condition on the reaction is
\begin{equation}\tag{B}\label{eq:balanced}
 \sup_{R\ge1}M_f(R)=\infty,\qquad
 \lim_{R\to\infty}\frac{I_+(R)-I_-(R)}{I_f(R)}=0 .
\end{equation}
For the geometric alternatives let $\nu$ denote the outward unit
normal and $\mathfrak q(X)=X_1^2+X_2^2+X_3^2$. We call a component
strictly convex if the open chord between any two distinct points of
its closure lies in the component.

\begin{theorem}\label{thm:independent}
Assume GCC and \eqref{eq:dlz}. Suppose at least one of the following holds.
\begin{itemize}
\item The reaction satisfies \balcond.
\item On each component one of the following two conditions holds
on the part $\Gamma$ of its boundary outside $W$.
\begin{align}
 &\nu(X)\cdot\nu(Y)>0\quad\text{for all }X,Y\in\Gamma ,
                                      \tag{N}\label{eq:normals}\\
 &e\cdot D_e\nu(X)\le0\quad\text{for every }X\in\Gamma
                    \text{ and tangent vector }e .
                                      \tag{D}\label{eq:disperse}
\end{align}
Both conditions include $W\supset\partial\Om$.
\item Each component is strictly convex with real analytic boundary,
has boundary consisting of concentric spheres, or satisfies the
following polynomial condition. Each boundary point has a neighborhood
on which the boundary lies in a real polynomial surface $F=0$.
The polynomial $F$ is irreducible over $\C$, has a nonsingular real
patch on its zero set, and its top homogeneous part is not divisible
by $\mathfrak q$.
\end{itemize}
For every sufficiently large $L$ and $T=8L$, and for every
$Z_0,Z_T\in\HH$, there is a control and a solution of \eqref{eq:wave}
satisfying
\begin{equation}\label{eq:goal}
 \begin{gathered}
 g\in C_c((0,T);L^2(\omega)),\qquad
 u[\cdot]\in C([0,T];\HH),\qquad u\in L^5(0,T;L^{10}(\Om)),\\
 u[0]=Z_0,\qquad u[T]=Z_T .
 \end{gathered}
\end{equation}
For $\theta=1$ one may take any $L$ such that
\begin{equation}\label{eq:time}
 L>\gc(W),\qquad \lambda_1 L^2>2\pi^2 ,
\end{equation}
where $\lambda_1$ is the first Dirichlet eigenvalue of $-\Delta$.
For compactly supported $\theta$ the threshold for $L$ depends only
on $\Om,W,\theta$. Under \balcond, $L>\gc(W)$ suffices for either
coefficient.
\end{theorem}

For $f(s)=s^3$ we have $I_+(R)=I_-(R)=R^4/4$, so \balcond\ holds.
Thus on every smooth bounded open set with GCC, the cubic equation
is exactly controllable for every $T>8\gc(W)$. We give a direct
proof in \sect{sec:cubic}.

The second alternative gives a uniform time for the full
bounded-domain class in \cite{DLZ} and allows part of the boundary
to remain unobserved.
For instance \eqref{eq:normals} holds if the unobserved normals
lie in an open spherical cap of angular radius $\pi/4$.
Condition \eqref{eq:disperse} allows arbitrary smooth convex
obstacles inside an observed outer wall, provided GCC holds.
A neighborhood of the entire boundary satisfies GCC, since a straight
segment in the interior has length at most $\operatorname{diam}\Om$.
The third alternative includes concentric spherical shells and
certain nonconvex domains with polynomial boundary.

The next result concerns smooth domains of any fixed topology.
In a tubular neighborhood of a reference boundary $\Sigma$ we
parametrize nearby boundaries by $Y+\varphi(Y)\nu(Y)$ for
$Y\in\Sigma$ and $\varphi$ in an open neighborhood of zero in
$C^\infty(\Sigma)$.

\begin{theorem}\label{thm:residual}
In every sufficiently small such chart there is a countable
intersection of open dense sets of graphs for which the conclusions
of \thm{thm:independent} hold for every GCC region and every
reaction satisfying \eqref{eq:dlz}. The set of graphs is independent
of the region, the coefficient and the reaction.
\end{theorem}

For unrestricted geometry we give two reductions to results of
Peng and Wu \cite[Theorems~B and~D, p.~2]{PW}. Theorem~B gives
measure zero for the regular periodic states on the collision
section of every smooth bounded billiard in dimension three.
By Theorem~D the optical action vanishes when reflections followed
by a fixed isometry induce the formal identity on oriented lines.

\begin{corollary}\label{cor:general}
Assume the three-dimensional case of either Theorem~B (periodic
nullity) or Theorem~D (formal optical action) of \cite{PW}.
Then the conclusions of \thm{thm:independent} hold under GCC and
\eqref{eq:dlz} on every smooth bounded $\Om\subset\R^3$, without
the three additional alternatives.
\end{corollary}

In the geometric cases we fix $\Om,W,\theta$ and choose the
time before the reaction and both endpoint states. More precisely,
\[
 \exists L_0\quad\forall L>L_0\quad\forall f\text{ satisfying \eqref{eq:dlz}}
 \quad\forall Z_0,Z_T\in\HH\quad\exists(g,u)\text{ as in \eqref{eq:goal}}.
\]
For compactly supported $\theta$, \cite[Theorem~3]{DLZ} uses controls
in $L^1_t L^2_x$. For $\theta=1$, \cite[Corollary~4]{DLZ} allows
$L^1_t L^2_{\rm loc}\cap L^\infty_t L^{6/5}_x$ controls and leaves
out uniqueness. For the controls in \eqref{eq:goal} the solution is
unique even among continuous energy solutions. Extending $g$ by
zero to the positive half-line gives
$g\in L^1_t L^2_x\cap L^\infty_t L^{6/5}_x$.
We can take the spatial support relative to $\Om$ inside $\omega$.
The proof gives no uniform bound on the energy along the controlled
trajectory or on the cost of control.

\subsection{Why oscillate the wave?}
For a one-dimensional interval, Zuazua \cite[Theorem~1, pp.~111--112]{Z}
obtained control in a fixed time under a growth condition allowing
$f(s)=o(|s|\log^2|s|)$ at infinity. The cubic is already beyond
this growth rate. In three dimensions Laurent \cite[p.~VI-4, discussion after Theorem~1.1]{Laurent}
describes the uniform-time result of Dehman and Lebeau \cite{DL}
for high-frequency data. Here both endpoints, including all
their low modes, are arbitrary.

In a proof by stabilization, the time spent reaching a neighborhood
of zero may depend on the initial energy. Under their analyticity,
growth and geometric assumptions, Joly and Laurent
\cite[Theorem~1, Case~C, p.~4]{JL} give a time bound for each bounded
subset of the energy space. Laurent and Loyola
\cite[Theorem~1.4, (1.5), p.~1327]{LL} prove observation in geometric time for
the uncontrolled analytic subcritical defocusing equation, with a
constant allowed to depend on an energy bound. Perrin \cite[Theorem~4, p.~3]{Perrin}
proves local control near a trajectory under GCC and additional
hypotheses, including a bounded smooth linearized potential analytic
in time. We use local control only near zero. The problem is to
reach that neighborhood from arbitrary data in a fixed time.

We do this by superposing rapidly oscillating waves. To see why
oscillations can produce a force, consider the cubic reaction.
For a random variable $X$ with $\EE X=0$ and $\EE |X|^3<\infty$,
\[
 \EE(s+X)^3=s^3+3s\,\EE X^2+\EE X^3 .
\]
A rare large oscillation can have a prescribed third moment of
either sign while its second moment tends to zero. The cubic average
then differs from $s^3$ by an almost constant term on bounded sets.
To realize this effect with real waves, we couple the first two
harmonics through a single angle. The product of two first
harmonics and one second harmonic has a constant Fourier mode.
Its coefficient retains the phase accumulated at reflections.
We vary the amplitude along a ray to obtain moments in powers of
a parameter that increases where $\theta>0$. The extra sources
involve only lower powers, which we remove by induction.

For a general reaction we distinguish two cases. If $M_f$ is
unbounded on $[1,\infty)$, we average over dilations and obtain
a power law on each half-line along a common sequence. Equal
limiting coefficients allow the same two-harmonic argument.
Unequal coefficients give forces of one sign. To use such forces
we compare the wave with a large multiple of a positive solution
that starts and ends at rest. If $M_f$ is bounded on $[1,\infty)$,
we divide the variance between a Gaussian increment and rare large
jumps. By iterating this operation and stopping at two prescribed
levels, we replace the graph of $f$ between them by a chord.

Both the unequal-coefficient and the bounded-mass arguments require
a family of nearby rays to concentrate during a chosen part of the
flight. For almost every ray in the chosen families and almost every
time $t$ on it, vary the direction at fixed position. We must exclude
\emph{every} other time $s$ at which the position is stationary to
first order under all such variations. A set of exceptional pairs
$(t,s)$ of area zero could still project onto an interval of times $t$.

To transfer these averaged dynamics to the original equation,
we work on a single interval $[0,3L]$. In the final comparison
equation of \sect{sec:control} we change the reaction only on
$(L,2L)$. The outer intervals leave time for a visit to the control region
both before and after each point of the middle interval. Given
a comparison trajectory, we keep its initial state and approximate
both terminal traces by adding local controls to its prescribed force.

Figure~\ref{fig:timeline} illustrates the cubic case. The comparison
wave reaches rest at $2L$ and stays there until $3L$. For the
original equation we obtain a small state at $3L$. Starting from
that state, a local control brings the wave exactly to rest at $4L$.
We then reverse a second connection from $(w_0,-w_1)$ to rest.
The final state at $T=8L$ is $Z_T=(w_0,w_1)$.

\begin{figure}[tbp]
\centering
% Horizontal positions are elapsed time in units of L. The rows are labels, not amplitudes.
\begin{tikzpicture}[x=15.1mm,y=10.5mm,font=\small,
    guide/.style={draw=black!36,line width=.5pt},
    compare/.style={draw=waveorange,dash pattern=on 3.8pt off 2.5pt,line width=1pt},
    actual/.style={draw=waveblue,line width=1pt},
    span/.style={line width=.65pt},
    every node/.style={inner sep=1.6pt}]
  \foreach \t in {0,1,2,3}
    \draw[guide] (\t,0) -- (\t,1.05);
  \draw[span] (0,1.53) -- (0,1.68) -- (3,1.68) -- (3,1.53);
  \node[above] at (1.5,1.70) {Transfer interval};
  \node[left] at (-.13,1.05) {Comparison};
  \draw[compare] (0,1.05) -- (3,1.05);
  \foreach \t in {0,1,3}
    \draw[semithick] (\t,.97) -- (\t,1.13);
  \fill[waveorange] (0,1.05) circle[radius=2.15pt];
  \fill[waveorange] (2,1.05) circle[radius=2.35pt];
  \node[above] at (.5,1.08) {unforced};
  \node[above] at (1.5,1.08) {modified};
  \node[above] at (2.5,1.08) {at rest};
  \node[left] at (-.13,0) {Controlled};
  \draw[actual] (0,0) -- (4,0);
  \draw[actual,-{Stealth[length=2.6mm,width=2.1mm]}] (4,0) -- (8,0);
  \draw[waveblue,line width=2pt] (3,0) -- (4,0);
  \foreach \t/\lab in {0/0,1/L,2/2L,3/3L,4/4L,8/8L}{
    \draw[semithick] (\t,.07) -- (\t,-.09);
    \node[below] at (\t,-.12) {$\lab$};
  }
  \fill[waveblue] (0,0) circle[radius=2.15pt];
  \draw[actual,fill=white] (3,0) circle[radius=2.65pt];
  \fill[waveblue] (4,0) circle[radius=2.65pt];
  \node[above,fill=white] at (0,.12) {$Z_0$};
  \node[above,fill=white] at (3,.12) {small};
  \node[above] at (4,.12) {at rest};
  \node[above] at (6,.12) {Second connection reversed};
  \node[above] at (8,.12) {$Z_T$};
  \draw[span] (3,-.59) -- (3,-.72) -- (4,-.72) -- (4,-.59);
  \node[below] at (3.5,-.74) {Local correction};
\end{tikzpicture}
\caption{The comparison wave and the controlled cubic wave.}
\label{fig:timeline}
\end{figure}

\parthead{Organization}
Sections~\ref{sec:analysis}--\ref{sec:control} reduce exact control
to three sufficient changes of reaction on $(L,2L)$.
Sections~\ref{sec:rays} and~\ref{sec:packets} construct reflected
waves whose superposition produces the averages.
\sect{sec:cubic} completes the proof for the cubic equation.
In \sect{sec:scales} dilation averages extend the argument to
\balcond. The concentration estimate in
\sect{sec:projections} enters the remaining cases in
Sections~\ref{sec:unequal}--\ref{sec:stopping}. We verify the geometric
hypotheses and assemble the conclusions in
Sections~\ref{sec:geometry}--\ref{sec:conclusion}. The appendices
give the algebraic argument for polynomial walls, the positive
solution for compactly supported $\theta$, the integrability of
energy solutions and the reduction to periodic billiard states.

\parthead{Conventions and notation}
All waves are real unless a complex amplitude is specified. We use
$\|Z\|_{\HH}^2=\|\nabla z_0\|_2^2+\|z_1\|_2^2$ for $Z=(z_0,z_1)$.
We put $p=\max(2,p_0)<5$, $s_\pm=\max(\pm s,0)$.
Unspecified spatial norms are over $\Om$.

The letter $C$ denotes finite constants that may change from line
to line. We write $G$ for a standard real Gaussian random variable
and $\EE$ for expectation.

\section{Observation, linear controls and the solution space}\label{sec:analysis}

We need a bounded right inverse for a linear endpoint map and
estimates for perturbations of a given trajectory. We construct
the inverse for $P$ and for $P+V$ with a fixed nonnegative potential
$V$. For general time-dependent potentials GCC alone does not imply
observability. Liao, L\"u, Zhang and Zheng
\cite[Theorem~2.1, p.~5]{LLZZ} give a three-dimensional example
satisfying GCC in which a smooth time-periodic potential admits
a nonzero Dirichlet wave vanishing on the observation cylinder
for all time.

\subsection{An interior region with a margin}
In physical time the base projection of a generalized bicharacteristic
travels at unit speed in the interior. At a transverse collision the tangential
momentum is preserved and the normal momentum changes sign. At
glancing points we keep the generalized rays in the definition of GCC.

Fix $\gc(W)<l_0<l_1<L$. We choose a relatively open $W_0$ with
$\overline{W_0}\subset W$ satisfying GCC at time $l_0$. If
$W=\overline\Om$ we take $W_0=W$. Otherwise we exhaust $W$ by the sets
$W_n=\{x\in\overline\Om:\dist(x,\overline\Om\setminus W)>1/n\}$.
Suppose that each $W_n$ misses a ray
throughout $(0,l_0)$. We align the rays at the midpoint of this
interval and normalize the absolute value of the time covector to
$1/2$. The midpoint data lie in a compact set, with a one-sided
representative at a reflection. Passing to a subsequence with fixed
time orientation and convergent data, we use the compactness argument
in \cite[Appendix~B.2, p.~98, proof of Proposition~2.11]{BDL2}.
On a slightly longer fixed interval the compressed curves have a
uniformly convergent subsequence, and the limit lifts to a generalized
bicharacteristic admitting a maximal extension. In particular the base
points converge uniformly. Where the limit meets $W$ in $(0,l_0)$,
its distance to the complement is positive. The approximating
rays must therefore meet $W_n$ for large $n$, a contradiction.

If $W$ contains the whole boundary, so does $W_n$ for large $n$,
by compactness. We can also preserve \eqref{eq:normals} when
choosing $W_0$. Indeed, $\overline\Om$ has a finite cover by
connected coordinate neighborhoods, so $\Om$ has finitely many
components. If \eqref{eq:normals} failed for arbitrarily large $n$,
we could take a convergent subsequence of violating pairs on one
component. The limiting points would lie outside $W$ and their
normals would have nonpositive inner product.

Put $\omega_0=W_0\cap\Om$. We use the interior observability theorem
of \cite[Definition~1.4 and Theorems~1.6--1.7]{BDL1}. For a compact
smooth manifold with boundary, Euclidean metric, constant density and
homogeneous Dirichlet condition, the estimate we use is
\begin{equation}\label{eq:observe}
 \nn{u[0]}_{\HH}\le C_d\nn{u_t}_{L^2((0,d)\times\omega_0)}
 \qquad(Pu=0,\ d>l_0).
\end{equation}
We apply the theorem separately on each component, all of which
meet $\omega_0$.

When $W$ contains the whole boundary and $L>\operatorname{diam}\Om$,
we can prove \eqref{eq:observe} and obtain the two visits used
in \sect{sec:rays} without generalized ray theory. Choose a smaller
collar $W_0$ with $\overline{W_0}\subset W$ and
$\operatorname{diam}\Om<l_0<l_1<L$. For $d>l_0$ fix
$0<\delta<d-\operatorname{diam}\Om$. We take
$\psi_1,\psi_2\in C_c^\infty(\Om)$ equal to one on a neighborhood
of $\Om\setminus\omega_0$, with $\psi_2=1$ near $\supp\psi_1$.
Let $u$ be the free Dirichlet wave from $Z$. Until time $\delta$ use
\[
 y(t)=(1-\beta(t)+\beta(t)\psi_1)u(t)
\]
with $\beta$ smooth, zero near $0$ and one near $\delta$.
Thereafter take $y=\psi_2\tilde u$, where $\tilde u$ is the free
whole-space wave started at $\delta$ from the zero extension of
$\psi_1u[\delta]$. The two states match since $\psi_2=1$ near
$\supp\psi_1$. As $d-\delta>\operatorname{diam}\Om$, the
three-dimensional Kirchhoff formula gives $\tilde u=0$ in $\Om$
near $d$, first for smooth compactly supported data and then by
energy approximation. From the commutators with the cutoffs we get
$\supp Py\subset[0,d]\times\omega_0$ relative to the interior
and $\|Py\|_{L^2_{t,x}}\le C_d\|Z\|_\HH$. Reversing these null
controls gives a bounded linear map from target states to controls
from rest. Pairing the controlled endpoint with a free wave in
the energy inner product, we obtain \eqref{eq:observe} by duality.
Straight segments suffice for the covering in \sect{sec:rays} in
this case.

\subsection{Fixed potentials and the endpoint map}
Fix $\mu\ge0$ and set $V=\mu\theta$. Let $U_V$ denote the Dirichlet
wave group for $P+V$, which is unitary with respect to the equivalent
norm obtained by adding $\int_\Om V|u|^2\dd x$ to the squared energy
norm $\nn{u[t]}_\HH^2$. For $b\in L^2(\omega_0)$, define
$\mathcal C b=(0,\one_{\omega_0} b)$, extending local sources by zero
whenever they act on $\Om$. We view the endpoint operator $E_d^V$ below
as a bounded linear map from $L^2((0,d)\times\omega_0)$ to $\HH$.

\begin{lemma}\label{lem:hum}
For $d\ge l_1$ the map
\[
 E_d^V b=\int_0^d U_V(d-t)\mathcal C b(t)\dd t
\]
has a bounded linear right inverse $J_d^V$ from $\HH$ into
$C_c((0,d);L^2(\omega_0))$ with a fixed compact time support.
\end{lemma}

\begin{proof}
We first identify a finite-dimensional invariant subspace, then
exclude its eigenmodes and construct the inverse by duality.

\parthead{Step 1. The kernel of observation}
Let $(P+V)u=0$. Comparing $u$ with the free wave from the same
data and using \eqref{eq:observe} and the energy estimate for the
source $-Vu$, we obtain, for $d>l_0$,
\begin{equation}\label{eq:obsweak}
 \nn{u[0]}_{\HH}
 \le C_{V,d}\big(\nn{u_t}_{L^2((0,d)\times\omega_0)}
                  +\nn{u}_{L^2((0,d)\times\Om)}\big).
\end{equation}
The displacement map from the energy space to $C([0,d];L^2)$ is compact
by Rellich's theorem and the uniform velocity bound. Let
$K_d=\{Z\in\HH:\mathcal C^*U_V(t)Z=0\text{ for a.e. }t\in(0,d)\}$,
where $\mathcal C^*$ restricts the velocity to $\omega_0$.
By \eqref{eq:obsweak} the closed unit ball of $K_d$ is compact.
Thus $K_d$ is finite dimensional. Since the spaces decrease
with $d$, we have $K_a=K_b$ for some $l_0<a<b<l_1$. For
$0\le t\le b-a$ we have $U_V(t)K_b\subset K_a=K_b$.
The restriction is injective, hence surjective. By the group law,
$K_b$ is invariant under $U_V(t)$ for all $t\in\R$.

\parthead{Step 2. Unique continuation for eigenmodes}
If $K_b\ne0$, the unitary group on its complexification has a
nonzero mode $u(t)=e^{\ii\sigma t}\phi$ with
$-\Delta\phi=(\sigma^2-V)\phi$. Since $-\Delta_D+V$ is strictly
positive, $\sigma\ne0$. On $\omega_0$ we have
$u_t=\ii\sigma e^{\ii\sigma t}\phi=0$, so $\phi=0$ there.

In each component we place the origin of spherical coordinates
inside a ball contained in $\omega_0$. For smooth functions $w$
compactly supported in a punctured ball about that origin and
positive half-integers $\beta$,
\[
 \frac{\beta}{2}\|r^{-\beta}w\|_{L^2(d\log r\dd e)}
 \le\|r^{-\beta}r^2\Delta w\|_{L^2(d\log r\dd e)},\qquad e\in\mathbb S^2 .
\]
Indeed, after conjugation and Fourier transformation in $\log r$,
the multiplier in spherical degree $j$ is
$(\ii\xi+\beta-j)(\ii\xi+\beta+j+1)$. Its modulus is at least
$\beta/2$ since $|\beta-j|\ge1/2$ and $\beta+j+1>\beta$.

We apply the estimate to $\phi$ times a smooth cutoff equal to
one on $r\le R$ and supported in a larger interior ball. This
product is smooth by elliptic regularity and vanishes near the
origin. For large $\beta$ we absorb the term with
$r^2(\sigma^2-V)$ on the left. The derivatives of the cutoff are
supported in $r\ge R$, so on $r\le R'<R$ the unweighted norm of
$\phi$ is $O((R'/R)^\beta)$. Letting $\beta\to\infty$ and
continuing along chains of balls gives $\phi=0$ on every component,
a contradiction.

Thus $K_b=0$ and observability holds for any length $h>b$.
Otherwise a normalized sequence with vanishing observations on
$(0,h)$ would have a subsequence with Cauchy displacements.
By \eqref{eq:obsweak} the initial data would converge in $\HH$ to
a unit vector in $K_h\subset K_b=0$.

\parthead{Step 3. The right inverse}
For $d\ge l_1$ choose $\zeta\in C_c^\infty(0,d)$ equal to one on
a subinterval of length $h$ with $b<h<d$. We take adjoints in
the energy inner product with potential and define $J_d^V$ by
\begin{equation}\label{eq:right}
 (E_d^V)^*Z(t)=\mathcal C^* U_V(t-d)Z,\qquad
 J_d^V=\zeta^2(E_d^V)^*\big[E_d^V\zeta^2(E_d^V)^*\big]^{-1}.
\end{equation}
By observability on this subinterval and unitarity of $U_V$, the
operator in brackets is self-adjoint with a strictly positive lower
bound. Hence it is invertible and $E_d^V J_d^V=\Id$. Strong
continuity and unitarity give the asserted continuity and bound,
with time support in $\supp\zeta$.
\end{proof}

\subsection{Estimates for trajectories}\label{sec:trajectories}
The oscillatory perturbations may carry large energy, so we estimate
the reaction in terms of mixed norms of the displacement. On a
finite time interval $J$ we use
\begin{equation}\label{eq:spaces}
 S=L^5_tL^{10}_x,\quad N=L^1_tL^2_x,\quad
 X_a=L^a_tL^{2a}_x,\quad D_a=L^{5/a}_tL^2_x,\qquad p\le a<5 .
\end{equation}
When necessary we indicate the time interval by $S(J)$, and similarly
for the other spaces. By the homogeneous estimate of Blair, Smith
and Sogge \cite[Theorem~1.1, p.~1818]{BSS} on compact manifolds with
boundary, for homogeneous Dirichlet waves in dimension three we can
use the pairs $(j,k)=(5,10),(4,12)$. They satisfy
$1/j+3/k=1/2$ and $3/j+2/k\le1$, with regularity one.
Applying Minkowski's integral inequality to the Duhamel formula
and using the energy estimate gives
\begin{equation}\label{eq:wavebound}
 \nn{u[\cdot]}_{C(J;\HH)}+\nn{u}_{S(J)}+\nn{u}_{L^4(J;L^{12})}
 \le C\big(\nn{u[t_0]}_{\HH}+\nn{Pu}_{N(J)}\big)
\end{equation}
for $t_0$ an endpoint of $J$, with a common constant for subintervals
of a fixed finite interval. For fixed $V$ we can use $(P+V)u$ in place
of $Pu$ with a constant depending on $V$, by estimating $Vu$ in $N$
using the energy bound for $P+V$.

Write $q=(t,x)$. We call a reaction $A(q,s)$ \emph{admissible} on an
interval if it is measurable in $q$, continuous in $s$, satisfies
$A(\cdot,0)\in N$, and obeys, for almost every $q$,
\begin{equation}\label{eq:growth}
 |A(q,s)-A(q,s')|\le C(1+|s|^{p-1}+|s'|^{p-1})|s-s'|.
\end{equation}
We write $A(u)(q)=A(q,u(q))$. A \emph{trajectory} of $Pu+A(u)=g$
is a solution with zero Dirichlet data, $u[\cdot]\in C\HH$ and
$u\in S$. For $g\in N$ there is a unique local trajectory with
given energy data. Indeed, on a subinterval $J$, H\"older's
inequality gives
\begin{align}
 \nn{u}_{X_a(J)}&\le C_\Om |J|^{1/a-1/5}\nn{u}_{S(J)},\label{eq:xa}\\
 \nn{A(u)-A(v)}_{N(J)}
 &\le C\big(1+\nn{u}_{X_p(J)}^{p-1}+\nn{v}_{X_p(J)}^{p-1}\big)
                  \nn{u-v}_{X_p(J)} .\label{eq:diff}
\end{align}
In the Duhamel formulation we first fix the radius of a ball in
$S$ using \eqref{eq:wavebound}, the initial norm and
$\|g-A(\cdot,0)\|_N$. By \eqref{eq:xa}--\eqref{eq:diff} the map
preserves that ball and is a contraction for $|J|$ small enough.
The solution has continuous energy traces
by \eqref{eq:wavebound}. A finite $S$ norm up to an endpoint implies
$A(u)\in N$ there and hence an energy limit, so the trajectory extends.
Subdivision along a given trajectory yields continuous dependence
in $C\HH$ and $S$ on the data and the source.

For \eqref{eq:wave}, $\int_0^s f(r)\dd r\ge0$ and the energy satisfies
\begin{equation}\label{eq:energy}
 \begin{aligned}
 \mathcal E(t)&=\tfrac12\nn{u[t]}_{\HH}^2+
       \int_\Om\theta(x)\int_0^{u(t,x)} f(r)\dd r\dd x,\\
 \sqrt{\mathcal E(t)}&\le \sqrt{\mathcal E(t_0)}
                            +2^{-1/2}\nn{g}_{N(J)},\qquad t,t_0\in J.
 \end{aligned}
\end{equation}
The potential energy is $C^1$ on $H^1_0$ since $p+1\le6$. Smoothing
in time on interior intervals gives convergence of displacements in
$C H^1_0$ and $S$, of velocities in $C L^2$ and of reactions in
$N$. Passing to the limit in the integrated chain rule and using
the linear energy identity, we obtain
$\mathcal E'=\int_\omega g u_t\dd x$. Differentiating
$\sqrt{\mathcal E+\eps}$ and letting $\eps\downarrow0$ proves
\eqref{eq:energy}.

In the local argument the radius of the $S$ ball depends only on
bounds for the energy and $\|g\|_N$. For fixed bounds, the factor
$|J|^{1/p-1/5}$ in \eqref{eq:xa} gives a positive lower bound for
the local existence time on each fixed finite interval. Thus
\eqref{eq:wave} is globally well posed for sources in
$L^1_{\rm loc}L^2$. In \app{app:unique} we prove that every continuous
energy solution with source in $N$ belongs to $S$ on the same finite
interval. For auxiliary reactions we need only the local theory
along specified trajectories.

\section{Changing a reaction on one fixed interval}\label{sec:transfer}

We use oscillatory waves to change the reaction along a prescribed
trajectory. The waves may have large velocities, but we arrange
that both their displacement and their velocity vanish at the two
endpoints. Part of the error in the equation converges only weakly.
We use the right inverse of \sect{sec:analysis} to correct it while
preserving both terminal traces.

Throughout the construction we work on
\begin{equation}\label{eq:window}
 \begin{gathered}
 D=3L,\qquad I=[0,D],\quad Q=I\times\Om,\quad
 \Qm=(L,2L)\times\Om,\\
 \Qc=I\times\omega,\quad \Qo=Q\setminus\Qc,\quad
 \Nc=\{b\in N:b=0\text{ a.e. on }\Qo\}.
 \end{gathered}
\end{equation}
The final comparison in \sect{sec:control} changes the reaction
only on $\Qm$. Intermediate reactions may differ throughout $Q$.
We use all of $I$ to approximate the terminal state. A local source in
$\Nc$ may act anywhere in $\omega$. The fixed right inverse $J_D^0$
uses only $\omega_0$, with $\overline{W_0}\subset W$.

\subsection{The order in which sources are fixed}
To iterate the approximation we must keep any prescribed source,
including those left from earlier steps. We compare the terminal
states in the full energy norm.

\begin{definition}\label{def:transfer}
Let $A,H$ be admissible reactions and $\VV$ an additive subset of $N$
containing zero. We write $A\Rel{\VV}H$ if for every $g\in N$, every
trajectory $u$ of $Pu+H(u)=g$ on $I$, and every $\eps>0$, there are
$b\in\Nc$, $a\in\VV$ and a trajectory $y$ on $I$ such that
\begin{equation}\label{eq:transfer}
 Py+A(y)=g+b+a,\qquad y[0]=u[0],\qquad
                    \nn{y[D]-u[D]}_{\HH}<\eps.
\end{equation}
For $\VV=\{0\}$ we write $A\Ra H$.
\end{definition}

For fixed $\VV$ this relation is transitive. Given $A\Rel{\VV}B$
and $B\Rel{\VV}H$, we first apply $B\Rel{\VV}H$ with error
$\eps/2$. We then apply $A\Rel{\VV}B$ to the resulting trajectory
with its \emph{entire} source $g+b+a$ and error $\eps/2$. The
initial state is unchanged and the two sets $\Nc$ and $\VV$ are
additive. We may also change either reaction on $\Qc$ by moving
the difference, evaluated along the relevant trajectory, to the
local source. We always extend reactions specified only on $\Qo$
admissibly to $\Qc$.

If $A\Ra A+h_j$ for each of finitely many $h_j\in N$, then
$A\Ra A+\sum_j h_j$. Indeed, for two terms we view a trajectory
of $Pu+A(u)+h_1+h_2=g$ as one for $A+h_1$ with source $g-h_2$.
We obtain a trajectory $y$ with $Py+A(y)=g-h_2+b_1$. Now
$Py+A(y)+h_2=g+b_1$, so applying $A\Ra A+h_2$ leaves the source
$g+b_1+b_2$, where $b_1,b_2\in\Nc$. We use half the error
tolerance at each step. Likewise, if $A\Ra A-a$ holds separately
for every $a\in\VV$, we can dispense with $\VV$ in
\eqref{eq:transfer}. We first fix the particular $a$ obtained in
\eqref{eq:transfer} and then apply $A\Ra A-a$ to that trajectory.

\subsection{Correcting a weakly convergent error}
Let $\Duh r$ denote the displacement of the free Dirichlet wave with
source $r\in N$ and zero initial data. Define the local correction
operator $B$ and the corrected wave $w(r)$ by
\begin{equation}\label{eq:weakcorr}
 B r=J_D^0\big((\Duh r)[D]\big),\qquad w(r)=\Duh(-r+B r).
\end{equation}
Since $D=3L>l_1$, we may use \lem{lem:hum}. By \eqref{eq:right}
and \eqref{eq:wavebound},
\begin{equation}\label{eq:weakbound}
 \begin{gathered}
 w(r)[0]=w(r)[D]=0,\qquad B r\in\Nc,\\
 \nn{w(r)[\cdot]}_{C\HH}+\nn{w(r)}_S+\nn{B r}_N\le C\nn{r}_N.
 \end{gathered}
\end{equation}
If $r_n\rightharpoonup0$ in $D_a$, then $w(r_n)\to0$ in $C L^2$.
Indeed, by Rellich's theorem and the energy and velocity bounds
in \eqref{eq:weakbound}, the map $r\mapsto w(r)$ is compact from
$D_a$ to $C L^2$. Interpolating between $L^2$ and $L^{10}$ in
space and applying H\"older's inequality in time, we obtain
\begin{equation}\label{eq:compact}
 \nn{w(r_n)}_{X_a}\le
 C\nn{w(r_n)}_{C L^2}^{(5-a)/(4a)}
  \nn{w(r_n)}_S^{1-(5-a)/(4a)}\longrightarrow0 .
\end{equation}
The exponent of the $S$ norm divided by five is $(a-1)/(4a)\le1/a$,
as needed for the time embedding. We use the exact equality
$w(r)[D]=0$ in \eqref{eq:weakbound} because compactness of the
displacement alone gives no control of the terminal velocity.

The next lemma separates a large oscillation $v_n$ from the
correction $w$. We control the remainder $E_n$ in $N$ on bounded
$S$ balls without estimating its derivative. A weight $K_n$
allows the other part of the reaction to vary rapidly on small sets.

\begin{lemma}\label{lem:transfer}
Let $A,H,G_n$ be admissible with $A\Rel{\VV}G_n$ for every $n$.
Write $G_n=F_n+E_n$ with $F_n$ measurable in $q$ and continuous
in the state variable. Suppose $F_n(\cdot,0)\in N$ and, for
some $p\le a<5$,
\begin{gather}
 |F_n(q,s)-F_n(q,s')|\le K_n(q)(1+|s|^{p-1}+|s'|^{p-1})|s-s'|,
                                                 \label{eq:Fbound}\\
 \nn{K_n}_{L^{5/(a-p)}L^{10/(a-p)}}+
 \nn{K_n}_{L^{a/(a-p)}L^{2a/(a-p)}}\le C,\label{eq:weights}\\
 \rho_n(M):=\sup_{\|U\|_S\le M}\nn{E_n(U)}_N
                       \longrightarrow0 \qquad(M<\infty).
                       \label{eq:smallE}
\end{gather}
When $a=p$ the two spaces in \eqref{eq:weights} mean $L^\infty(Q)$.
Assume that for every $g\in N$ and trajectory $u$ for $H$ with source
$g$ there are real Dirichlet waves $v_n$ on $I$ such that
\begin{equation}\label{eq:conditions}
 \begin{aligned}
 &v_n[\cdot]\in C\HH,\quad v_n[0]=v_n[D]=0,\quad
                          \sup_n\nn{v_n}_S<\infty,\\
 &Pv_n=a_n+c_n+e_n,\quad a_n\in\VV,\quad c_n\in\Nc,\quad e_n\to0
                                                     \text{ in }N,\\
 &F_n(u+v_n)-H(u)=r_n+d_n,\quad r_n\rightharpoonup0
                                  \text{ in }D_a,\quad d_n\in\Nc .
 \end{aligned}
\end{equation}
Then $A\Rel{\VV}H$. An additional term converging to zero in $N$ in
the last line may be added to $e_n$ in the proof.
\end{lemma}

\begin{proof}
Set $W_n=w(r_n+e_n)$ and $\widehat u_n=u+v_n+W_n$. By
\eqref{eq:weakcorr} and \eqref{eq:conditions}, we have
\begin{equation}\label{eq:residual}
 P\widehat u_n+F_n(u+v_n)
     =g+a_n+c_n+d_n+B(r_n+e_n).
\end{equation}
Let $z_n$ solve the equation with reaction $G_n$ and the right-hand
side of \eqref{eq:residual}, starting at $u[0]$. It exists at least
locally. For $e=z_n-\widehat u_n$ we have
\[
 Pe=F_n(u+v_n)-F_n(z_n)-E_n(z_n),\qquad e[0]=0.
\]
As long as $\|e\|_{S([0,t])}\le1$, we have
$\|z_n\|_{S([0,t])}\le M$ with $M$ independent of $n$ and $t$,
by \eqref{eq:weakbound} and \eqref{eq:conditions}. Extending $z_n$
by zero past $t$, we get $\|E_n(z_n)\|_{N([0,t])}\le\rho_n(M)$.

By \eqref{eq:Fbound}, the second norm in \eqref{eq:weights}, and
H\"older's inequality, on every subinterval $J\subset[0,t]$ we have
\[
 \nn{F_n(U)-F_n(V)}_{N(J)}
 \le C\big(1+\nn{U}_{X_a(J)}^{p-1}+\nn{V}_{X_a(J)}^{p-1}\big)
           \nn{U-V}_{X_a(J)}.
\]
The reciprocal time exponents add to $(a-p+p-1+1)/a=1$, and the
reciprocal space exponents to $1/2$. For $U=u+v_n$ and $V=z_n$ we
have $U-V=-W_n-e$, so by \eqref{eq:xa} the last factor is at most
$\|W_n\|_{X_a}+C|J|^{1/a-1/5}\|e\|_{S(J)}$.
By \eqref{eq:wavebound} we can absorb the term involving
$\|e\|_{S(J)}$ on subintervals of a fixed sufficiently short length.
Carrying the energy bound from each subinterval to the next gives
\begin{equation}\label{eq:bootstrap}
 \nn{e[\cdot]}_{C\HH([0,t])}+\nn{e}_{S([0,t])}
 \le C_M\big(\nn{W_n}_{X_a}+\rho_n(M)\big)=o(1).
\end{equation}
Here we used \eqref{eq:compact} for $r_n$, \eqref{eq:weakbound}
for $e_n$ and \eqref{eq:smallE} for $\rho_n(M)$. Hence $\|e\|_S$
cannot first reach one for $n$ large. Since the $S$ norm of $z_n$
stays finite, $z_n$ extends to $D$ by \sect{sec:trajectories}.
The constants in \eqref{eq:bootstrap} are independent of the size of
$a_n+c_n$ and of the Lipschitz constants of $E_n$.

Since $\widehat u_n[D]=u[D]$, for any $\eps>0$ we may fix $n$ large
enough that $\|z_n[D]-u[D]\|_\HH<\eps/2$. Applying $A\Rel{\VV}G_n$ to
this trajectory $z_n$ with the full right-hand side of
\eqref{eq:residual} and tolerance $\eps/2$ yields \eqref{eq:transfer},
because all local terms belong to $\Nc$ and $\VV$ is closed under
addition.
\end{proof}

\subsection{Three consequences for taking limits}\label{sec:limits}
We record how we will check \lem{lem:transfer}. In each use the
original $A$ and the source $g$ in \defn{def:transfer} remain fixed.

\parthead{(i) Locally uniform limits}
Suppose $A\Rel{\VV}G_n$ and $G_n(q,s)\to H(q,s)$ for almost every
$q$ locally uniformly in $s$, with a common bound $C(1+|s|^p)$.
If $H$ is admissible, we obtain $A\Rel{\VV}H$ by taking $v_n=0$
and $F_n=H$ in \lem{lem:transfer}. Indeed, for each $R$ the
supremum of $|G_n-H|$ over $|s|\le R$ converges to zero in $N$
by dominated convergence. On $|U|>R\ge1$, for $p<p'<5$ we have
\[
 1+|U|^p\le 2R^{p-p'}|U|^{p'},\qquad
 \nn{|U|^{p'}}_N\le C\nn{U}_S^{p'}.
\]
This proves \eqref{eq:smallE} by first taking $n\to\infty$, then
$R\to\infty$.

\parthead{(ii) Additive sources}
Let $H$ be admissible and $h_n\to h$ in $N$. If $A\Rel{\VV}H+h_n$
for every $n$, then $A\Rel{\VV}H+h$. With $F_n=H+h$ and $v_n=0$
in \lem{lem:transfer}, the error in \eqref{eq:smallE} is just
$\|h_n-h\|_N$.

\parthead{(iii) Weak tests}
Using the first norm in \eqref{eq:weights} together with H\"older's
inequality gives
\begin{equation}\label{eq:weaktest}
 \nn{F_n(U)-F_n(V)}_{D_a}
 \le C(1+\nn{U}_S^{p-1}+\nn{V}_S^{p-1})\nn{U-V}_S.
\end{equation}
The reciprocal exponents add to $a/5$ in time and $a/10<1/2$
in space. We used boundedness of $\Om$ for the last embedding.
Suppose $\one_{\Qo}F_n(v_n)$ is bounded in $D_a$ and that for every
rational $s$ the difference
$\one_{\Qo}(F_n(s+v_n)-H(s))$ tends weakly to zero there, with
$\one_{\Qo}H(0)\in D_a$. By multiplying tests by indicators we
get the same convergence for rational-valued simple functions.
By density in $S$ and \eqref{eq:weaktest} it holds at each fixed
$u\in S$. Taking the difference on $\Qc$ as $d_n$ gives the last
line of \eqref{eq:conditions}. For a bounded sequence in $D_a$
it suffices to test against a countable dense set of bounded
functions in the dual space $D_a^*=L^{5/(5-a)}_t L^2_x$.
In particular, bounded additive terms converging weak-$*$ in
$L^\infty$ may be combined with errors satisfying \eqref{eq:smallE}.

\parthead{Application to measurable choices}
Let $H_1,H_0$ be admissible with $H_1(0)-H_0(0)\in D_p$. Suppose
$A\Ra\one_E H_1+(1-\one_E)H_0$ for every measurable $E\subset\Qo$.
Let $\psi(q,s)\in[0,1]$ be measurable with $\psi(q,u(q))$ measurable
for each trajectory $u$. Then on $\Qo$
\begin{equation}\label{eq:choice}
 A\Ra \psi(q,s)H_1(q,s)+(1-\psi(q,s))H_0(q,s)
\end{equation}
whenever the reaction on the right is admissible. We first fix
a trajectory $u$ for that reaction and put $\alpha(q)=\psi(q,u(q))$.
On each cell $C$ of successively finer rectangular grids we choose
a measurable subset of $C\cap\Qo$ of measure
$\int_{C\cap\Qo}\alpha(q)\dd q$. Let $U_n$ be the union of these
subsets at level $n$. Testing first against continuous functions and
then against $L^1$ functions gives
$\one_{U_n}\rightharpoonup^*\alpha$ in $L^\infty(\Qo)$.
Since $H_1(u)-H_0(u)\in D_p$, we have
$(\one_{U_n}-\alpha)(H_1(u)-H_0(u))\rightharpoonup0$ in $D_p$
on $\Qo$. For this $u$ we now apply the proof of \lem{lem:transfer}
with $v_n=0$ and $E_n=0$. The sets $U_n$ may depend on $u$.
We use no convexity of the set of reachable endpoints.

\section{From a change of reaction to exact control}\label{sec:control}

We give three changes of reaction on $\Qm$, each sufficient for
exact control. We use $\Ra$ in the sense of \defn{def:transfer},
leave the reaction unchanged outside $\Qm$ and abbreviate
$\theta(x)f(s)$ by $\theta f$.

\begin{proposition}\label{prop:enough}
It suffices for \eqref{eq:goal} that at least one of the following
relations hold on $I$.
\begin{enumerate}
\item[\textup{(i)}] For some fixed $\mu\ge0$, $\theta f\Ra H$, where
$H=\mu\theta s$ on $\Qm$.
\item[\textup{(ii)}] For every $h\in N$ supported in the middle time
interval up to null sets, $\theta f\Ra\theta(f+h)$.
\item[\textup{(iii)}] For some fixed sign $\sigma\in\{-1,1\}$,
$\theta f\Ra\theta(f+\sigma h)$ for every such $h\ge0$.
\end{enumerate}
In \textup{(i)} and \textup{(ii)} any $L>\gc(W)$ suffices.
In \textup{(iii)} we require $L>\gc(W)$ and a solution of
\eqref{eq:positive} below. For $\theta=1$, condition \eqref{eq:time},
including $\lambda_1 L^2>2\pi^2$, guarantees such a solution.
For nonzero $\theta\in C_c^\infty(\Om)$, \app{app:bridge} gives
one for every sufficiently large $L$, with threshold depending only
on $\Om,W,\theta$. For $\theta=0$ we may take $H_+=0$.
\end{proposition}

\subsection{A positive wave with zero endpoint states}
With a source of one sign we can move the displacement far into
the half-line on which we can cancel the reaction. To specify the
direction of this displacement in case~(iii), we seek a real
Dirichlet wave $H_+$ on $[0,L]$ satisfying
\begin{equation}\label{eq:positive}
 \begin{gathered}
 H_+[0]=H_+[L]=0,\quad PH_+=g_H+\theta a,\quad
 a\ge0,\quad a\in N,\quad g_H\in L^1(0,L;L^2(\omega_0)),\\
 H_+(t,x)>0\quad\text{if }0<t<L,\quad\theta(x)>0 .
 \end{gathered}
\end{equation}
When $\theta=1$, let $\phi$ be a positive first Dirichlet eigenfunction
on each connected component of $\Om$, with corresponding eigenvalue
$\la\ge\lambda_1$. Taking $g_H=0$ and $H_+(t,x)=\sin^2(\pi t/L)\phi(x)$
gives $H_+[0]=H_+[L]=0$ and
\[
 \frac{a}{\phi}=\frac{\la}{2}+
        \left(\frac{2\pi^2}{L^2}-\frac{\la}{2}\right)\cos(2\pi t/L)
 \ \ge\ \min\left(\frac{2\pi^2}{L^2},\,\lambda_1-\frac{2\pi^2}{L^2}\right)>0
\]
by \eqref{eq:time}. For nonzero $\theta\in C_c^\infty(\Om)$ the
source in \eqref{eq:positive} must vanish outside
$\supp\theta\cup\omega_0$. The construction in \app{app:bridge}
uses the observability margin for this fixed inner region.

\subsection{The strong approximation needed at time \texorpdfstring{$3L$}{3L}}
We prove first that in each case, given $Z\in\HH$,
\begin{equation}\label{eq:approach}
 0\in\overline{\{u[D]\mid u[0]=Z,\ Pu+\theta f(u)\in\Nc\}}^{\,\HH}.
\end{equation}
The set consists of terminal states of trajectories on $I$. On
$[0,L]$ we let the uncontrolled nonlinear wave evolve from $Z$
to a state $Z_L$. We then continue it on $[L,3L]$ with the
modified reaction and a local source in $\Nc$.

\begin{proof}[Proof of \eqref{eq:approach}]
\textbf{(i)}\enspace On $[L,2L]$ we take $V=\mu\theta$ and use
the local control $J_L^V(-U_V(L)Z_L)$ in translated time. By
\eqref{eq:right} the linear solution reaches zero at $2L$. We
continue it by zero on $[2L,3L]$ and apply the relation in (i)
to obtain \eqref{eq:approach}.

\noindent\textbf{(ii)}\enspace With $V=0$ let $y$ be the same
linear connection to zero, with local source $g_y$. Since
$f(y)\in N$, we may set $h=-f(y)$ on $(L,2L)$ and $h=0$
elsewhere. Then $Py+\theta(f(y)+h)=g_y$ on the middle interval.
Continuing by zero and using (ii) gives \eqref{eq:approach}.

\noindent\textbf{(iii)}\enspace Suppose first that $\sigma=1$.
We use $Py=g_y$ from (ii) and translate $H_+$, $a$ and $g_H$
from \eqref{eq:positive} to $[L,2L]$. For $M>0$ let
\begin{equation}\label{eq:positiveuse}
 \begin{aligned}
 f^\uparrow(s)&=f(s_+),\qquad Y_M=y-MH_+,\\
 Pz_M+\theta f^\uparrow(z_M)&=g_y-Mg_H-M\theta a,\qquad z_M[L]=Z_L .
 \end{aligned}
\end{equation}
The truncated reaction $f^\uparrow$ satisfies \eqref{eq:growth}
and has nonnegative primitive. The proof of \eqref{eq:energy}
therefore applies and $z_M$ exists on $[L,2L]$.
Almost everywhere on $(L,2L)\times\{\theta>0\}$ we have
$Y_M\to-\infty$ and $(Y_M)_+\le y_+$. Since $1+|y|^p\in N$,
dominated convergence gives $\|\theta f^\uparrow(Y_M)\|_N\to0$.
For $e=z_M-Y_M$ we have
\[
 Pe=-\theta f^\uparrow(Y_M+e),\qquad e[L]=0,\qquad
 |\theta(f^\uparrow(Y_M+e)-f^\uparrow(Y_M))|
   \le C(1+|y|^{p-1}+|e|^{p-1})|e| .
\]
In this bound we used $(Y_M+e)_+\le y_++|e|$ on $\{\theta>0\}$.
While $\|e\|_S\le1$ on the elapsed interval, the subdivision and
absorption in \eqref{eq:bootstrap} therefore give
\[
 \nn{e[\cdot]}_{C\HH}+\nn{e}_S
       \le C_y\nn{\theta f^\uparrow(Y_M)}_N=o(1).
\]
We choose the subinterval lengths in terms of $\|y\|_S$,
independently of $M$. Thus $\|e\|_S$ cannot reach one for large
$M$. Since $Y_M[2L]=0$, we conclude $z_M[2L]\to0$ in $\HH$.

For each finite $M$ define a function of space and time by
\begin{equation}\label{eq:addsign}
 h_M=Ma+f^\uparrow(z_M)-f(z_M)\ge0,\qquad
                Pz_M+\theta(f(z_M)+h_M)=g_y-Mg_H .
\end{equation}
Here $h_M\ge0$ because $a\ge0$, $f^\uparrow=f$ on $[0,\infty)$
and $f(s)\le0$ for $s\le0$. We have $h_M\in N$ and extend it by
zero outside $(L,2L)$. From the actual state $z_M[2L]$ we solve
the original uncontrolled equation to $3L$. By continuous
dependence the terminal state tends to zero as $M\to\infty$.
Given $\eps>0$, we first fix $M$ so that this state has norm
less than $\eps/2$. We then apply (iii) to the fixed $h_M$ in
\eqref{eq:addsign} with tolerance $\eps/2$.

If $\sigma=-1$, the substitution $(u,g,f(s))\mapsto(-u,-g,-f(-s))$
preserves \eqref{eq:dlz} and changes (iii) to the positive sign.
Applying the construction to $-Z$ and changing back proves
\eqref{eq:approach}.
\end{proof}

\subsection{Exact control on the final interval}
For each initial state we pass from \eqref{eq:approach} to exact
control to rest on one more interval of length $L$, regardless
of the number of approximations used on $I$.

\begin{proof}[Completion of the proof of \prop{prop:enough}]
Set $\mu_0=f'(0)\ge0$ and $V=\mu_0\theta$. On $[0,L]$, let $\Duh_V$
denote the zero-data solution operator for $P+V$. Given an initial
state $Z'\in\HH$ and a function $v\in S([0,L])$, define
\begin{equation}\label{eq:fixedpoint}
 \begin{aligned}
 h_v&=-\theta(f(v)-\mu_0v),&
 X_v(t)&=U_V(t)Z'+(\Duh_V h_v)[t],\\
 b_v&=-J_L^V X_v(L),&
 \TT(v)(t)&=\pi_1\big(X_v(t)+(\Duh_V b_v)[t]\big),
 \end{aligned}
\end{equation}
where $\pi_1$ projects onto the displacement. For every $v$, the state inside the
parentheses starts at $Z'$ and ends at $X_v(L)+E_L^V b_v=0$.

For each $\eta>0$, continuity of $f'$ at zero and \eqref{eq:dlz} give
$|f'(s)-\mu_0|\le\eta+C_\eta |s|^{p-1}$. By \eqref{eq:right},
\eqref{eq:wavebound} and Hölder's inequality, on the closed $S$ ball
of radius $d$,
\[
 \nn{\TT(v)-\TT(w)}_S\le C_L(\eta+C_\eta d^{p-1})\nn{v-w}_S,
 \qquad \nn{\TT(0)}_S\le C'_L\nn{Z'}_{\HH}.
\]
We choose first $\eta$ and then $d$ so that the coefficient is at
most $1/2$. Fix $\eps_*>0$ with $C'_L\eps_*\le d/2$. For
$\|Z'\|_\HH<\eps_*$ the map $\TT$ is a contraction of the closed
ball into itself. Its fixed point $v$ solves \eqref{eq:wave} with
$b_v\in C_c((0,L);L^2(\omega_0))$ and exact terminal state zero.

Given $Z\in\HH$, by \eqref{eq:approach} we can choose a single
control in $\Nc$ with $\|u[3L]\|_\HH<\eps_*/3$. By continuous
dependence, if we approximate this control closely enough in
$\Nc$ by a function in $C_c^\infty((0,3L)\times\omega)$, the
resulting state at $3L$ has norm less than $2\eps_*/3$.
Starting from this state, the fixed point in \eqref{eq:fixedpoint}
brings the wave exactly to rest at $4L$. The smoothed force has
compact spatial support in $\omega$. On the last interval the
relative spatial support lies in
$\overline{W_0}\cap\Om\subset\omega$.

For $Z_T=(w_0,w_1)$ put $\mathcal R Z_T=(w_0,-w_1)$.
We apply the construction on $[0,4L]$ first to $Z_0$ and then
to $\mathcal R Z_T$, obtaining pairs $(u^+,g^+)$ and $(u^-,g^-)$.
Reversing time in the second connection, we set
\[
 (u,g)(t)=
 \begin{cases}
 (u^+,g^+)(t),&0\le t\le4L,\\
 (u^-,g^-)(8L-t),&4L\le t\le8L .
 \end{cases}
\]
Both traces match at every join, in particular
$u^+[4L]=u^-[4L]=0$, so the second time derivative has no impulse.
Time reversal preserves $P$ and the sign of the source and reverses
velocity. Thus $u[8L]=(w_0,w_1)$. The controls vanish near the ends
of their respective intervals. We obtain \eqref{eq:goal} and
\[
 \nn{g}_{L^1 L^2}\le T\nn{g}_{C L^2},\qquad
 \nn{g}_{L^\infty L^{6/5}}\le|\Om|^{1/3}\nn{g}_{C L^2}.
\]
After $T$ we can continue with zero force by \eqref{eq:energy}.
\end{proof}

\section{Families of rays with two visits to the control region}\label{sec:rays}

To realize the changes of reaction in \prop{prop:enough}, we
superpose oscillatory waves on $I=[0,3L]$ that start and stop
inside $\omega$. Their centers follow families of reflected rays.
Linear observability required all generalized rays. Here we
integrate over phase space and may discard a set of measure zero.

\subsection{The flow between transverse collisions}
Let $\Lambda=\{\xi\in\R^3:1<|\xi|<2\}$. In the interior, the
Hamiltonian $|\xi|$ gives velocity $v=\xi/|\xi|$ and constant
momentum. At $X\in\partial\Om$ with outward unit normal $\nu$,
specular reflection acts by
\[
 O_X=I_3-2\nu\nu^T,\qquad \xi^+=O_X\xi^- .
\]
We call an arc \emph{regular} if it has finitely many transverse
collisions and no other boundary contacts. Starting at time $\ell$
from $z=(q_\ell,p_\ell)\in\Om\times\Lambda$, we write
$\Phi_t z=(q_t(z),p_t(z))$ for the reflected flow. At a collision
the superscripts $\pm$ denote one-sided values. We parametrize
ray families by their initial phase points $z$.

On a chart with fixed collision sequence, each collision time $c$
and collision point $X$ depends smoothly on $z$ by transversality.
Extending the two adjacent segments to the reference time of
collision, we obtain position differentials $dX-v^\pm dc$.
Since $dX$ is tangent to the boundary, $O_XdX=dX$ and
\begin{equation}\label{eq:reflectdiff}
 dX-v^+dc=O_X(dX-v^-dc).
\end{equation}
On each straight segment $v\cdot dv=0$. Applying
\eqref{eq:reflectdiff} at successive collisions, we obtain
\begin{equation}\label{eq:oneform}
 p_t\cdot d_z q_t=p_\ell\cdot d q_\ell,\qquad
 p_t\cdot dq_t=p_\ell\cdot d q_\ell+|p_\ell|\dd t .
\end{equation}
Here $d_z$ differentiates at fixed time, whereas $d$ allows
time to vary. The fixed-time flow is locally invertible by
backward reflection. Taking the exterior derivative in $z$ in
\eqref{eq:oneform}, we see that $\Phi_t$ is symplectic and preserves
volume on each smooth branch. Backward reflection at an interior
phase point $(x,\xi)$ at time $t$ determines the past of a regular
ray uniquely. Thus different pasts on distinct branches cannot
intersect in phase space at that time.

\begin{lemma}\label{lem:regular}
For a fixed bounded time interval, almost every interior initial
phase point in $\Om\times\Lambda$ has a regular trajectory throughout
the interval, in either time direction. The set meeting the boundary
at a prescribed time also has measure zero.
\end{lemma}

\begin{proof}
For rays with $j$ successive transverse collisions we use the
time $s$, boundary point $X$ and incoming momentum $\xi^-$ of the
$j$th collision as coordinates. Changing variables on a short
segment just before the collision and pulling back to the initial
time by \eqref{eq:oneform}, we obtain the volume element
\[
 \frac{|\nu(X)\cdot\xi^-|}{|\xi^-|}\dd s\dd S_X\dd\xi^- .
\]
The images in these coordinates for different $j$ are disjoint
since backward reconstruction to a fixed initial time is unique.
Thus over a forward interval of length $d$, the integral of the
number of consecutive transverse hits before the first failure
of regularity is at most
\[
 d\int_{\partial\Om}\int_\Lambda
                \frac{|\nu(X)\cdot\xi|}{|\xi|}\dd\xi\dd S_X<\infty.
\]
Hence the set of initial phase points with infinitely many such
hits is null. A first tangency after finitely many transverse
hits can be parametrized backwards by time, boundary point and
tangent momentum, five real parameters in all. In countably
many charts the preceding transverse hits depend smoothly on
these parameters along extended segments. Their reconstruction
therefore has null image in the six-dimensional phase space.
At a prescribed time the transverse parametrization also loses
one parameter. Time reversal gives the backward assertion.
\end{proof}

\subsection{Projections from phase space}\label{sec:visits}
By \lem{lem:regular}, for almost every $(t,x,\xi)\in\Qm\times\Lambda$
the regular arc through $(x,\xi)$ at $t$ extends to a maximal
generalized ray. By GCC at time $l_0<L$ it meets $\omega_0$ both
in the preceding $L$ units of time and in the following $L$.
Indeed, at a boundary hit in $W_0$ there are nearby interior points
in $\omega_0$. We use the strict time margin to choose families
of arcs with the same two visits.

\begin{definition}\label{def:family}
A family consists of times $0<\ell<r_{\rm e}<D$, an open set
$\mathcal U$ of initial phase points at $\ell$, and a function
$0\le\chi\le1$ in $C_c^\infty(\ell,r_{\rm e})$. The closure of
$\mathcal U$ is a compact subset of a larger regular chart with
a fixed sequence of transverse collisions on $[\ell,r_{\rm e}]$
and interior endpoints. On two short intervals at the ends all
positions stay in a compact subset of $\omega$.
Outside these intervals within $[\ell,r_{\rm e}]$ we have $\chi=1$.
\end{definition}

Shrinking a chart if necessary, we obtain uniform positive margins
for transversality, separation of consecutive collisions and
inclusion of the end intervals in $\omega$. Near each triple
$(t,x,\xi)$ with the two visits we can take rational
$\ell<t<r_{\rm e}$ with $\chi=1$ near $t$. We index the families
by $\alpha$. We say that $\xi\in\Lambda$ at $(t,x)$ is
\emph{covered with $\chi(t)=1$} if for some $\alpha$ we have
$\ell_\alpha<t<r_{{\rm e},\alpha}$, $(x,\xi)\in
\Phi_{\alpha,t}(\mathcal U_\alpha)$ and $\chi_\alpha(t)=1$.
By second countability we can choose countably many families covering
almost every $(t,x,\xi)\in\Qm\times\Lambda$ with $\chi(t)=1$.
Constants may depend on the family. It suffices that a countable
collection have the weaker covering property
\begin{equation}\label{eq:cover}
 \begin{gathered}
 \text{for almost every }(t,x)\in\Qm,\ \text{the covered set of}\\
 \text{momenta }\xi\in\Lambda\text{ with }\chi(t)=1
                   \text{ has positive volume}.
 \end{gathered}
\end{equation}
If $W_0$ contains the entire boundary, we can take straight arcs.
In either direction we can visit $\omega_0$ before the first
boundary contact and within time $L$. When $L>\operatorname{diam}\Om$
these visits are available directly without invoking GCC.

For a function $h(t,z)$ on a single family we define its projection by
\begin{equation}\label{eq:projection}
 (\Pi h)(t,x)=\int_\Lambda h(t,\Phi_t^{-1}(x,\xi))\dd\xi ,
\end{equation}
where we include a term only when $\ell<t<r_{\rm e}$ and the
inverse point $z=\Phi_t^{-1}(x,\xi)$ exists in $\mathcal U$.
We call such points \emph{active}. We project each family
separately. Since $\Phi_t$ preserves volume, for every $j\ge1$,
\begin{equation}\label{eq:alongray}
 \int_\ell^{r_{\rm e}}\int_{\mathcal U}
     |b(t,q_t(z))|^j\dd z\dd t
       \le |\Lambda|\nn{b}_{L^j(Q)}^j .
\end{equation}
In the integral of $b(t,x)\Pi h(t,x)$ the test function pulls
back to $b(t,q_t(z))$. Thus $\Pi$ is contractive in $L^1$, bounded
on $L^\infty$ and weak-$*$ continuous on bounded sets in $L^\infty$.
By a \emph{finite projection} we mean a sum
\begin{equation}\label{eq:finiteB}
 B=\sum_{\text{finitely many families}}\chi^2\Pi b,
       \qquad 0\le b\in C_c^\infty(\mathcal U) .
\end{equation}
On $\Qo$ we can omit the factor $\chi^2$ on the active part of
each family, since $\chi(t)\ne1$ would imply $x\in\omega$.
Choose countably many nonnegative smooth weights $b$ as in
\eqref{eq:finiteB} whose positivity sets cover each $\mathcal U$.
For almost every $(t,x)\in\Qm$ some projection in this list is
positive. Indeed, wherever \eqref{eq:cover} holds, vanishing of all the
projections would put a positive-volume set of momenta in a
countable union of null sets.

\subsection{The transverse differential}
For unequal limiting coefficients and for bounded $M_f$ we shall
need an additional geometric condition. After shrinking $\mathcal U$
if necessary, we choose a smooth orthonormal frame at $\ell$ with
first axis in the direction of motion. We propagate it by $O_X$ at
each collision. At fixed time, an initial displacement along the ray
shifts the time parameter by the same amount. Varying $|p_\ell|$ at
fixed direction changes only the momentum length. Conversely, by
\eqref{eq:oneform} and conservation of $|p_t|$, transverse variations
in position and momentum stay transverse. We express the differential
in the frame of the reference ray without differentiating the frame.

The transverse block of $D_z\Phi_t$ is thus a symplectic
$4\times4$ matrix $S_t^\perp$. Write
\begin{equation}\label{eq:Ut}
 U_z(t)=(I_2,0)S_t^\perp,\qquad \mathcal K_z(t)=\ker U_z(t).
\end{equation}
The matrix $U_z(t)$ has rank two. Its rows are continuous across
collisions by \eqref{eq:reflectdiff} and affine in time on each
segment. On a compact chart $U_z(t)$ is uniformly Lipschitz in
$t$, with its smaller nonzero singular value bounded away from zero.

\begin{definition}\label{def:sep}
A collection of families as in \defn{def:family} satisfies separation
if on each family
\begin{equation}\tag{S}\label{eq:sep}
 \text{for a.e. }(t,z),\qquad
 \mathcal K_z(s)\ne\mathcal K_z(t)
 \quad\text{for every }s\in[\ell,r_{\rm e}]\setminus\{t\}.
\end{equation}
\end{definition}

At a noncollision time $t$, $S_t^\perp$ maps $\mathcal K_z(t)$
bijectively onto the plane of pure angular variations, with a fixed
scale factor between angular and momentum coordinates. Thus
$\mathcal K_z(s)=\mathcal K_z(t)$ means that every infinitesimal
change of direction at $q_t(z)$ leaves $q_s(z)$ unchanged to first
order. On a straight segment, varying the unit velocity by
$e\perp v$ at fixed position at $t$ gives position variation
$(s-t)e$ at $s$. Hence \sepcond\ holds for straight families.
Before treating general reflected arcs in \sect{sec:geometry},
we verify \sepcond\ under \eqref{eq:normals} or \eqref{eq:disperse}.

\subsection{An unobserved part of the boundary with acute normals}
By \eqref{eq:cover} a positive volume of momenta suffices at
almost every point. Thus we can use a family near a normal ray
even when that ray refocuses in both transverse directions, as
along a diameter of the unit ball in \ex{ex:diameter}.

\begin{proposition}\label{prop:acute}
If \eqref{eq:normals} holds, for every $L>\gc(W)$ we can choose
families satisfying \eqref{eq:cover} and \sepcond\ with at most
one reflection per family.
\end{proposition}

\begin{proof}
We first find a suitable ray through each interior point. We then
exclude full refocusing for almost every nearby ray by computing
the differential at a single contact.

\parthead{Step 1. Finding the direction}
Fix an interior $x$ and work on its component. Let $K$ be the
set of outward normals on the part of its boundary outside $W_0$.
If $K$ is empty, straight arcs suffice as in \sect{sec:visits}.
Otherwise, by compactness, \eqref{eq:normals} and our choice of
$W_0$ in \sect{sec:analysis}, we have $n\cdot n'\ge c>0$ for all
$n,n'\in K$. Let $D_K$ consist of the unit vectors obtained by
normalizing convex combinations of elements of $K$. The convex
hull stays away from zero, so $D_K$ is compact. Every $v\in D_K$
satisfies $v\cdot n\ge c$ for all $n\in K$.

The first boundary contact along $-v$ must lie in $W_0$, since
the incident direction $-v$ has nonnegative scalar product with
the outward normal at a first contact. Thus there is a backward
visit to $\omega_0$ before any collision and within time $L$.
Indeed, if the contact is at distance at least $L$, GCC at time
$l_0<L$ already gives an interior visit. If some $v\in D_K$ also
admits such a forward visit, we use that straight segment.

Otherwise, for every $v\in D_K$ the first forward hit lies outside
$W_0$. It is transverse since $v\cdot n\ge c$, and its distance
$\tau(v)$ is less than $L$ by GCC. By transversality and the
absence of earlier contacts, $\tau$ varies smoothly near each $v$.
Let $v$ minimize $\tau$ on $D_K$ and put $n=\nu(x+\tau(v)v)\in K$.
For $0\le\epsilon\le1$ the unit vector in the direction
$(1-\epsilon)v+\epsilon n$ belongs to $D_K$. Differentiating the
boundary equation at $\epsilon=0$ gives
\[
 \left.\frac{d}{d\epsilon}\right|_0
 \tau\left(\frac{(1-\epsilon)v+\epsilon n}
                 {|(1-\epsilon)v+\epsilon n|}\right)
       =-\tau(v)\frac{1-(n\cdot v)^2}{n\cdot v}.
\]
Minimality implies $n=v$. The reflected ray retraces the
segment to $x$ and then follows $-v$. Its next boundary contact
lies in $W_0$, so we can stop at an interior point of $\omega_0$
before that contact. If the contact is at least $L$ units of time
from the start, GCC already gives such a visit within time $L$.

Choosing any momentum length in $(1,2)$, we obtain through each
$(t,x)\in\Qm$ a regular arc with both interior visits and at most
one transverse reflection. Hence one family covers an open
neighborhood of $(t,x,\xi)$. A countable subcover of the union
of these neighborhoods gives \eqref{eq:cover}.

\parthead{Step 2. The angular differential}
Consider a single transverse hit at $X$ with incident direction $v$,
normal $n$, $c=v\cdot n>0$, and let $S_X=D_{\tan}\nu$ on the tangent
plane. Suppose times on opposite sides of the hit are at distances
$a,b>0$ in time from it. For an initial angular variation
$e\in v^\perp$ the hit varies by $a T e$, where
\[
                   T e=e-v(n\cdot e)/c .
\]
The map $T:v^\perp\to n^\perp$ is invertible, with inverse given
by orthogonal projection onto $v^\perp$. Differentiating
$O_X v=v-2cn$ and using \eqref{eq:reflectdiff}, we obtain the
final position variation in the incident frame,
\[
 (a+b)e-2ab\big(c S_X T e-n(v\cdot S_X T e)\big).
\]
If it vanishes for every $e$, pairing with each $e'\in v^\perp$
gives $(a+b)e\cdot e'=2abc\, S_X T e\cdot T e'$. Equivalently,
on the tangent plane,
\begin{equation}\label{eq:onehit}
 S_X=\frac{a+b}{2abc}\big(I_2-v_{\tan}v_{\tan}^T\big),
                      \qquad v_{\tan}=v-cn .
\end{equation}
For fixed $X$, \eqref{eq:onehit} is possible for at most two
incident unit directions even as $a,b>0$ vary. Indeed the two
eigenvalues must be positive, with ratio of smaller to larger
equal to $c^2$. If they are distinct, the smaller eigenspace
determines the direction of $v_{\tan}$ up to sign, and its length
is $\sqrt{1-c^2}$. If they coincide, $c=1$ and $v=n$. A collision
time itself cannot share a kernel with another time, by the variation
$(s-t)e$ on the adjoining segment and \eqref{eq:reflectdiff}.
By the collision volume element in the proof of \lem{lem:regular},
the exceptional initial phase points have measure zero. This
proves \sepcond.
\end{proof}

\subsection{Reflections at a dispersing wall}
Under \eqref{eq:disperse} we can allow arbitrarily many transverse
reflections. We choose the visits so that all intervening contacts
on a reference arc lie outside $W$. Nearby arcs may strike the
wall inside $W$, so we also check stability of the separation.

\begin{proposition}\label{prop:disperse}
Under \eqref{eq:disperse}, for every $L>\gc(W)$ we can choose
families satisfying \eqref{eq:cover} and \sepcond.
\end{proposition}

\begin{proof}
For almost every $(t,x,\xi)\in\Qm\times\Lambda$ we have a regular
arc and two visits to $\omega_0$ as in \sect{sec:visits}. In either
time direction, if a collision in $W$ precedes the chosen visit,
we replace the visit by an interior point of $\omega$ just before
the first such collision. All intervening contacts on this reference
arc lie outside $W$.

Fix a starting time $t$ and a nonzero angular variation there.
Let $Y,Z$ be the position and unit velocity variations at fixed
later times. On a free segment $\dot Y=Z$, $\dot Z=0$, and
$(Y\cdot Z)'=|Z|^2$. At a hit $X$ we use $T,c,S_X$ from Step~2
of the proof of \prop{prop:acute}. Since the impact time changes
by $-n\cdot Y^-/c$, the contact variation is $TY^-$. In the
incident frame we obtain
\[
 O_XY^+=Y^-,\qquad O_X Z^+=Z^- -2c T^* S_X T Y^- .
\]
Indeed the derivative due to the change of the normal,
expressed back in that frame, is
$-2(c S_X T Y^- -n(v\cdot S_X T Y^-))$.
Here $T^*$ denotes the Euclidean adjoint. By \eqref{eq:disperse},
\begin{equation}\label{eq:monotone}
       Y^+\cdot Z^+-Y^-\cdot Z^-
       =-2c\, (TY^-)\cdot S_X(TY^-)\ge0 .
\end{equation}
Starting with $Y=0$ and $Z\ne0$, we have $Y\cdot Z>0$ at every
strictly later time, also when we start on the outgoing side of a
collision. Thus no two times on the reference arc share a kernel.

For nearby initial phase points we choose $\delta>0$ uniformly so
that an interval of length $h<\delta$ contains at most one collision.
By transversality $\|2c T^* S_X T\|$ is uniformly bounded. If a hit
divides the interval into lengths $a,b$, the position map on initial
angles in the incident frame is $h I_2-2abc T^* S_X T$.
Since $ab\le h^2/4$, this map is invertible for $0<h<\delta$ once
$\delta$ is small enough. For $|s-t|\ge\delta$ the orthogonal
projections onto the kernels in \eqref{eq:Ut} are distinct along
the reference arc. Their distance has a positive minimum by
compactness. The projections vary continuously with time and
initial phase point, including across collisions by
\eqref{eq:reflectdiff}. Hence separation persists on a smaller
chart. We can now take a countable subcover as for \eqref{eq:cover}.
\end{proof}

Through \sect{sec:scales} only \eqref{eq:cover} and regularity
are needed. The estimates in \sect{sec:projections} will also use \sepcond.

\section{Reflected waves and averages of translates}\label{sec:packets}

We construct high-frequency waves concentrated near the regular
rays of \sect{sec:rays}. To satisfy the Dirichlet condition exactly,
we integrate over momentum at the observation point. Reflection of
the integration variable will cancel the boundary traces, including
those of the transport corrections. We then superpose independent
samples of these waves to change the reaction in the sense of
\defn{def:transfer}.

\subsection{Transport on a regular family}
Fix a family as in \defn{def:family}. For an initial phase point
$z'=(Q_0,P_0)\in\mathcal U$ write $(x,\xi)=\Phi_t z'$. On each
smooth branch we use the matrices
\begin{equation}\label{eq:matrices}
\begin{gathered}
 \lambda=|\xi|=|P_0|,\qquad v=\xi/\lambda,\quad
 J=\partial_\xi v=(I_3-vv^T)/\lambda,\qquad
 S_t=D\Phi_t=\begin{pmatrix} A&B\\ C&D'\end{pmatrix},\\
 Y=A+\ii B,\quad M=(C+\ii D')Y^{-1},\quad
 V=AA^T+BB^T,\quad U=CA^T+D'B^T .
\end{gathered}
\end{equation}
The top rows $(A,B)$ of $S_t$ have rank three. By symplecticity,
$YY^*=V>0$, $(C+\ii D')Y^*=U+\ii I_3$ and
$Y^T(C+\ii D')$ is symmetric. Thus $M=M^T=(U+\ii I_3)V^{-1}$.
Along the ray from $z'$ we define the amplitude $a(t,z')$ by
\begin{equation}\label{eq:amplitude}
 \dot a=-\tfrac12\tr(JM)a,\qquad a(\ell,z')=1,\qquad a^+=-a^-,
 \qquad \rho=|a|^2=|\det Y|^{-1}.
\end{equation}
Indeed, $\dot Y=J(C+\ii D')$ gives
$\frac{d}{dt}\log|\det Y|=\Rea\tr(JM)$ between collisions.
At each collision $Y^+=O_XY^-$ by \eqref{eq:reflectdiff}, so
$|\det Y|$ is unchanged. Thus $|a|^2=|\det Y|^{-1}$ throughout,
with uniform positive upper and lower bounds on the chart.

For a fixed $2\le r<5$ introduce a parameter along each ray by
\begin{equation}\label{eq:accumulate}
 R(t,z')=\int_\ell^t\theta(q_s(z'))|a(s,z')|^{r-1}\dd s .
\end{equation}
The function $R$ is continuous and smooth on each closed branch,
as one sees by splitting the integral at the smooth collision
times. For $d\in C_c^\infty(\mathcal U;\C)$ and integers $j\ge0$ put
\begin{equation}\label{eq:moments}
 T_j[d]=\Pi\big(\theta(q_t)\,d\, |a|^{r-3}a R^j\big),\qquad R^0=1 .
\end{equation}
Let $\VV_{k-1}$ be the real linear span of $\Rea T_j[d]$ over
all our families and all $d$ as above, with $0\le j<k$ and
$\VV_{-1}=\{0\}$. These functions are bounded. The factor $a$ in
\eqref{eq:moments} retains the phase acquired along the ray,
including the change of sign at each reflection.

We build a packet with leading amplitude proportional to $R^k$.
Outside the control region its source involves only the lower
power $R^{k-1}$ when $k>0$, apart from an error tending to zero.

\begin{lemma}\label{lem:packet}
Fix a compact set of centers $z=(q_\ell,p_\ell)$ in $\mathcal U$
and an integer $k\ge0$. For $0<h\le1$ there are complex Dirichlet
waves $Z_{h,k,z}$, vanishing near both ends of $I$, such that
\begin{equation}\label{eq:packetP}
\begin{aligned}
 PZ_{h,k,z}&=-2\ii k h^{-2}T_{k-1}[\lambda(\cdot)b_{h,z}]+c_h+e_h,\\
 |Z_{h,k,z}|+h^{-2}|e_h|&\le
 C\one_{(\ell,r_{\rm e})}(t)\exp(-c|x-q_t(z)|^2/h^2).
\end{aligned}
\end{equation}
Here $b_{h,z}\in C_c^\infty(\mathcal U;\C)$,
$c_h\in\Nc+\ii\Nc$, and the first term is omitted if $k=0$.
The constants are uniform in $h,z$. At interior points of the ray,
locally uniformly on each open branch for bounded $y\in\R^3$,
\begin{equation}\label{eq:packetlimit}
 e^{-\ii p_t(z)\cdot y/h}Z_{h,k,z}(t,q_t(z)+hy)
 \longrightarrow
 \chi(t) R(t,z)^k a(t,z)\exp\big(\ii y^T M(t,z)y/2\big).
\end{equation}
\end{lemma}

\begin{proof}
We first differentiate a momentum integral and solve the resulting
transport equation with cancellation at the wall. We then prove
a uniform Gaussian bound and compute the limit in the interior.

\parthead{Step 1. Integration over final momentum}
Let $\Delta q=Q_0-q_\ell$, $\Delta p=P_0-p_\ell$,
$\Psi=\Delta q-\ii\Delta p$. Set
\begin{equation}\label{eq:packetphase}
 \begin{aligned}
 \phi(z')&=\tfrac12(P_0+p_\ell)\cdot\Delta q+
                 \tfrac{\ii}{4}(|\Delta q|^2+|\Delta p|^2),\\
 I_h(F)(t,x)&=(4\pi)^{-3/2}h^{-3}\int
         e^{\ii\phi(\Phi_t^{-1}(x,\xi))/h^2} F(t,x,\xi)\dd\xi .
 \end{aligned}
\end{equation}
We integrate over the active branches of the family. The amplitudes
$F$ are supported in a common compact set of initial phase points
inside $\mathcal U$. Products in the phase differentials are bilinear.

To differentiate in $t,x$ and integrate by parts in $\xi$, we
check that there are no boundary terms over the interior of $\Om$.
In $(t,z')$ a segment is bounded by the graphs of its collision
times and the chart boundary, with the initial and final times kept
fixed. The segment extends smoothly through each adjacent collision.
By transversality the extended position just beyond a collision
lies outside $\Om$. At fixed $t$ the extended phase map is a local
diffeomorphism up to the collision by the one-sided symplectic
identities. Thus the collision boundaries project to $\partial\Om$.
The other lateral boundaries lie outside the support of $F$.
On a finite cover of this support the smooth inverse charts agree
on overlaps by uniqueness of the past. For $x\in\partial\Om$, the
incoming and outgoing inverse points coincide for $\xi$ and
$O_x\xi$. This change of variables has absolute Jacobian one,
so $I_h(F)$ has zero trace if $F^+=-F^-$ in this pairing.

By \eqref{eq:oneform}, $P_0\cdot dQ_0=\xi\cdot dx-\lambda\dd t$.
Using the symplectic inverse of $S_t$, we obtain
\[
 \begin{aligned}
 d\phi&=\xi\cdot dx-\lambda\dd t+
                   \tfrac{\ii}{2}\overline\Psi^{\,T}d\Psi,\\
 \Psi_\xi&=-\ii\overline Y^{\,T},\qquad
 \Psi_x=(D')^T+\ii C^T,\qquad \Psi_t=-\Psi_x v.
 \end{aligned}
\]
Consequently $L_0=\Psi_\xi^{-1}\Psi_x=-\overline M$.
With $X=(X_1,X_2,X_3)$ define
\[
 X_j F=\partial_{x_j}F-\Div_\xi((L_0)_{\cdot j}F),\qquad
 X_0 F=\partial_t F+\Div_\xi(L_0vF).
\]
Integrating by parts in $\xi$, we find that $\partial_{x_j}$
and $\partial_t$ acting on $I_h(F)$ act on $F$ inside the integral
as $\ii h^{-2}\xi_j+X_j$ and $-\ii h^{-2}\lambda+X_0$, respectively.
In $P$ the $h^{-4}$ terms cancel since $\lambda^2=|\xi|^2$.
The commutators satisfy
\[
 [X_0,\lambda]=v^T L_0 v,\quad
 \sum_j[X_j,\xi_j]=-\tr L_0,\quad
 X_0+v\cdot X=\partial_t+v\cdot\nabla_x+\tr(L_0J).
\]
The sum of the two commutator contributions is
$v^T L_0 v-\tr L_0=-\tr(L_0(I_3-vv^T))=-\lambda\tr(L_0J)$.
Combining this with the first-order terms and using
$L_0=-\overline M$, we obtain
\begin{equation}\label{eq:identity}
 \begin{aligned}
 P I_h(F)&=I_h(-2\ii\lambda h^{-2}\TT F+\Ps F),\\
 \TT&=\partial_t+v\cdot\nabla_x-\tfrac12\tr(\overline M J),
 \qquad \Ps=X_0^2-\sum_{j=1}^3 X_j^2 .
 \end{aligned}
\end{equation}

\parthead{Step 2. The correction and the wall trace}
Choose a smooth cutoff $\zeta_z(z')$ equal to one near $z$, with
support in a small compact neighborhood inside $\mathcal U$,
uniformly over the chosen centers. We evaluate functions of
$(t,z')$ at $z'=\Phi_t^{-1}(x,\xi)$. Write
$W_a=1/\bar a$ and $F_0=\zeta_z W_a R^k$. By
\eqref{eq:amplitude} and \eqref{eq:accumulate},
\[
 \TT W_a=0,\qquad
 \TT F_0=k\zeta_z\theta |a|^{r-3}a R^{k-1}
\]
with zero right-hand side for $k=0$. Along the rays we define
\[
 F_1(t,\Phi_t z')=W_a(t,z')\int_\ell^t
    \frac{(\Ps F_0)(s,\Phi_s z')}{2\ii\lambda(z')W_a(s,z')}\dd s .
\]
Here $\Ps$ also differentiates $\zeta_z$. Splitting the integral
at the collision times shows that $F_1$ is smooth up to both ends
of each segment, with uniform bounds on derivatives of every fixed
order. The ratio $F_1/W_a$ is continuous across a collision, and
$W_a$ changes sign. Thus $F_0$ and $F_1$ both change sign and the wave
\[
 Z_{h,k,z}=\chi I_h(F_0+h^2F_1),\qquad
 b_{h,z}(z')=(4\pi)^{-3/2}h^{-3}\zeta_z(z') e^{\ii\phi(z')/h^2}
\]
has zero Dirichlet trace. We extend $Z_{h,k,z}$ by zero on the rest
of $I$. For fixed $h$, differentiation up to the boundary from the
inside on the smooth branch extensions gives finite energy and
continuous energy traces. In the weak equation the spatial tests
have zero trace.

Since $2\ii\lambda\TT F_1=\Ps F_0$, \eqref{eq:identity} gives
\eqref{eq:packetP} with
\[
 \begin{aligned}
 c_h&=[P,\chi]I_h(F_0+h^2F_1)
      -2\ii k h^{-2}(\chi-1)T_{k-1}[\lambda(\cdot)b_{h,z}],\\
 e_h&=h^2\chi I_h(\Ps F_1).
 \end{aligned}
\]
The factor $\lambda$ in $T_{k-1}[\lambda(\cdot)b_{h,z}]$ is
evaluated at the integration point $z'$. Both terms in $c_h$ are
local. Indeed, wherever $\chi-1$ or a derivative of $\chi$ is
nonzero on an active branch, the position $q_t(z')$ lies in $\omega$.

\parthead{Step 3. Uniform bound}
The position $q_t(z')$ is Lipschitz in $z'$ uniformly in time.
Indeed each change of velocity adds
$(t-c(z'))_+(v^+-v^-)$ to the straight trajectory. Half of the
Gaussian decay from $\Ima\phi$ therefore gives the exponential in
\eqref{eq:packetP}. On each branch extended near the center, the
final momentum is Lipschitz in $z'$. Thus the remaining Gaussian
is bounded by $\exp(-c'|\xi-p_t^{\rm ext}(z)|^2/h^2)$. Its
$\xi$-integral is $O(h^3)$, canceling the prefactor $h^{-3}$.
Near a collision we use the two extensions separately. Outside a
fixed neighborhood of $z$ the Gaussian is $O(h^m)$ for every $m$.
This proves the bound even for centers within distance $O(h)$ of
a wall.

\parthead{Step 4. Interior limit}
Set $x=q_t(z)+hy$ and $\xi=p_t(z)+h\eta$. For bounded $y,\eta$,
\[
 z'-z=h S_t^{-1}(y,\eta)+O(h^2),\qquad
 \Rea\phi=h p_t(z)\cdot y+\tfrac12 h^2\eta\cdot y+O(h^3).
\]
To expand $\Rea\phi$, we integrate $P_0\cdot dQ_0$ along the
straight segment in phase space from $z$ to $z'$. By
\eqref{eq:oneform} this is the integral of final momentum against
the differential of final position. The constant momentum term
is exact and the product of the linear increments integrates to
$\tfrac12 h^2\eta\cdot y$. By the symplectic inverse,
\[
 |S_t^{-1}(y,\eta)|^2=y^T V^{-1}y+
         (\eta-UV^{-1}y)^T V(\eta-UV^{-1}y).
\]
The Fourier transform of the Gaussian is
\[
 (4\pi)^{-3/2}\int e^{\ii\eta\cdot y/2-|S_t^{-1}(y,\eta)|^2/4}\dd\eta
     =(\det V)^{-1/2}\exp(\ii y^T M y/2).
\]
The momentum bound in Step~3 controls the tails uniformly on
compact interior charts. Since $(\det V)^{-1/2}=|\det Y|^{-1}
=\rho=|a|^2$, multiplying by $W_a=1/\bar a$ gives the amplitude
$a$. This proves \eqref{eq:packetlimit}.
\end{proof}

\subsection{Deterministic selection from independent samples}
In both sampling arguments we need one deterministic sequence for
all rational states and for the countable dense set of bounded tests
in \sect{sec:limits}(iii). In the next lemma the samples
are independent across $i$. Each pair $(X_i,D_i)$ is a function
of the $i$th sample alone.

\begin{lemma}\label{lem:sampling}
Let $X_i$ be independent real random functions on $Q$, in an array of
length $O(\eps^{-3})$ as $\eps\downarrow0$. All random functions are
jointly measurable in the sample and $q$. Suppose that for nonnegative
functions $D_i$ of the corresponding individual samples,
\begin{equation}\label{eq:tube}
 |X_i|\le C D_i,\qquad 0\le D_i\le1,\qquad
 \int_Q D_i\le C\eps^3,\qquad
 \mathop{\rm ess\,sup}_{q\in Q}\EE D_i(q)\le C\eps^3 .
\end{equation}
Assume $X=\sum_i X_i$ converges in law at almost every $q$ to
$X_*(q)$. Let $H_s(q,w)$, for countably many $s$, be measurable
in $q$, continuous in $w$ on the range in question, with
$|H_s(q,w)|\le C_s(1+|w|^m)$ for some fixed $m$. Suppose either
\[
 |H_s(q,w)-H_s(q,w')|\le C_s(1+|w|^m+|w'|^m)|w-w'|
\]
or each $D_i$ is an indicator. Given a countable collection of
bounded tests $\varphi$ and a finite $h_0\ge1$, there is a
deterministic sequence with $\eps\to0$ such that
\begin{equation}\label{eq:selected}
 \sup_\eps\int_Q(\textstyle\sum_i D_i)^{h_0}<\infty,\qquad
 \int_Q\varphi H_s(q,X)\longrightarrow
                     \int_Q\varphi\EE H_s(q,X_*) .
\end{equation}
\end{lemma}

\begin{proof}
For $b>0$, independence and $e^{bD_i}\le1+(e^b-1)D_i$ give a
uniform bound on $\EE e^{b\sum_i D_i(q)}$. Thus the expected
integrals converge by uniform integrability and dominated
convergence. To estimate the variance of $Y=\int_Q\varphi H_s(q,X)$,
let $Y^{(i)}$ be obtained by replacing the $i$th sample by an
independent copy with envelope $D_i'$. In either case of the lemma,
\[
 |Y-Y^{(i)}|\le C_{\varphi,s}
     \int_Q(D_i+D_i')(1+|\textstyle\sum_{j\ne i}X_j|^m).
\]
In the indicator case the integrands agree outside the union of
the two supports. By weighted Cauchy--Schwarz we can take a factor
$\int_Q(D_i+D_i')\le C\eps^3$ out of the square. The pair
$(D_i,D_i')$ is independent of the remaining samples. By the
uniform moment bounds and \eqref{eq:tube} we therefore have
$\EE|Y-Y^{(i)}|^2\le C_{\varphi,s}\eps^6$.
For the filtration obtained by revealing the samples in order, the
$i$th martingale difference of $Y$ is the conditional expectation
of $Y-Y^{(i)}$ given the first $i$ samples. By orthogonality and
Jensen's inequality,
$\Var Y\le\sum_i\EE|Y-Y^{(i)}|^2\le C_{\varphi,s}\eps^3$.

For any finite list of pairs $(\varphi,s)$ and fixed tolerance,
the probability of simultaneous success tends to one. Markov's
inequality gives the moment bound in \eqref{eq:selected} with a
fixed constant and probability at least $3/4$. Increasing the
finite lists and decreasing the tolerances gives the sequence.
\end{proof}

\subsection{Two harmonics with a common phase}
We call $F$ a \emph{bounded perturbation} of $f$ if
\begin{equation}\label{eq:perturb}
 F(q,s)=f(s)+K_0(q,s),\qquad
 \sup_q\big(\|K_0(q,\cdot)\|_\infty+\Lip K_0(q,\cdot)\big)<\infty
\end{equation}
with measurable dependence on $q$. Essential suprema suffice here
and below. The term $K_0$ allows us to repeat the construction
after changing the reaction by a bounded perturbation.

For each of finitely many families we choose a nonnegative smooth
compactly supported probability density $w(z)$ on $\mathcal U$,
a number $c_0>0$ and an independent mark $\gamma$ with law
$\PP_\gamma$. Let $c_j(z,\gamma)$, $j=1,2$, be bounded complex
coefficients, measurable in $\gamma$ and continuous in $z$. Either
coefficient may vanish. In each family choose integers $k_1,k_2\ge0$
and let $k$ be the maximum of the chosen orders over all families.
For $q=(t,x)$ write $z=\Phi_t^{-1}(x,\xi)$ on active branches.
With $y\in\R^3$ and $\alpha$ uniform on $[0,2\pi)$ we define a
real jump and its intensity measure by
\begin{equation}\label{eq:poisson}
 \begin{aligned}
 C_*&=2\chi\Rea\left(a\sum_{j=1}^2 c_j R^{k_j}
                   e^{\ii j\alpha}e^{-j|y|^2/2}\right),\\
 d\nu&=c_0 w(z)\rho^{-1}\dd\xi\dd y\,\frac{d\alpha}{2\pi}
                       \dd\PP_\gamma .
 \end{aligned}
\end{equation}
We add the intensities of different families on a disjoint union.
The Poisson sum $X_*$ of these jumps has characteristic function
$\EE e^{\ii\tau X_*}=\exp\int(e^{\ii\tau C_*}-1)\dd\nu$.
For finite intensity this follows by conditioning on the Poisson
count and sampling the normalized measure independently. We sum
over disjoint bounded annuli in $y$ to obtain the general formula,
since $\int|C_*|\dd\nu<\infty$ ensures absolute convergence. The
same calculation with real exponentials gives finite moments of
all orders, uniformly in $q$ for fixed parameters.

\begin{proposition}\label{prop:poisson}
For $F$ as in \eqref{eq:perturb} and $X_*$ as in \eqref{eq:poisson},
\begin{equation}\label{eq:firsttransfer}
             \theta F\Rel{\VV_{k-1}}\theta\EE F(q,s+X_*).
\end{equation}
\end{proposition}

\begin{proof}
For each family we take $\floor{c_0\eps^{-3}}$ independent samples,
also independent across families. Within each sample we draw
independently a center $z$ with density $w$, a mark $\gamma$ and
a uniform angle $\alpha$. Both harmonics share this angle in the
real wave
\[
 X_i=2\Rea\sum_{j=1}^2 c_j(z,\gamma)e^{\ii j\alpha}
              Z_{\eps/\sqrt j,k_j,z}.
\]
By \eqref{eq:packetP}, \eqref{eq:tube} holds with
$D_i=\one_{(\ell,r_{\rm e})}(t)\exp(-c|x-q_t(z)|^2/\eps^2)$.
We get the integral bound by integrating in $x$ and the expectation
bound by changing the center variables to $(q_t,p_t)$.

At a fixed interior point $(t,x)$ write $q_t(z)=x-\eps Y_0$
and $p_t(z)=\xi$. By volume preservation the absolute Jacobian is
$\eps^3$. In \eqref{eq:packetlimit} the argument is $\sqrt j\,Y_0$.
The fast phase $\xi\cdot Y_0/\eps$ and the real quadratic phase
$Y_0^T(\Rea M)Y_0/2$ are both multiplied by $j$. Thus we can absorb
them by translating the \emph{same} uniform angle. In the limit,
setting $y=(\Ima M)^{1/2}Y_0$ gives $dY_0=\rho^{-1}\dd y$ since
$\det(\Ima M)=\det(V^{-1})=\rho^2$.

More explicitly, in the characteristic function of one sample we
subtract one, divide by $\eps^3$ and change center variables as
above. For fixed $Y_0,\xi$ with an interior inverse point, we use
\eqref{eq:packetlimit} and continuity of the coefficients after
averaging over the angle. The density extends by zero off the
chart. Any contributing limit point in its support has an interior
inverse by compactness and $x\in\Om$. The integrable bound
$C_\tau e^{-c|Y_0|^2}$ follows from \eqref{eq:packetP}. Thus for
one family
\[
 \eps^{-3}(\EE e^{\ii\tau X_i}-1)\longrightarrow
          c_0^{-1}\int(e^{\ii\tau C_*}-1)\dd\nu .
\]
Multiplying the characteristic functions over all samples and
families gives convergence in law to $X_*(q)$ at almost every $q$.
No independence between different space-time points is required.

We apply \lem{lem:sampling} to $\one_{\Qo}\theta F(q,s+w)$ for
rational $s$ and the dense set of bounded tests in
\sect{sec:limits}(iii), with $h_0\ge10$. For the selected waves $v_n=\sum_i X_i$, the $L^{10}(Q)$
bound gives a common $S$ bound, and the total residual from the $e_h$
in \eqref{eq:packetP} is $O(\eps^2)$ in $N$. For each fixed sample
array the remaining sources belong to $\VV_{k-1}+\Nc$.
The limiting reaction is admissible by \eqref{eq:growth} and the
moment bounds. Since $v_n$ is bounded in $S$, the evaluations at
rational states are bounded in $D_p$. By \eqref{eq:weaktest} and
the density argument in \sect{sec:limits}(iii), \eqref{eq:conditions}
holds for every fixed $u\in S$. We obtain \eqref{eq:firsttransfer}
from \lem{lem:transfer} with $G_n=F_n=\theta F$ and $a=p$.
\end{proof}

A useful specialization gives Gaussian averages with a prescribed
finite projection as variance.

\begin{corollary}\label{cor:gaussian}
For every finite projection $B$ in \eqref{eq:finiteB} and every
$F$ in \eqref{eq:perturb},
\begin{equation}\label{eq:gaussian}
             \theta F\Ra\theta\EE F(q,s+\sqrt B\,G).
\end{equation}
\end{corollary}

\begin{proof}
For each nonzero summand of $B$ take $c_0 w=m b$,
$c_1=(2m\pi^{3/2})^{-1/2}$, $c_2=0$ and $k_1=k_2=0$ in
\eqref{eq:poisson}. By angular averaging, $\int C_*\dd\nu=0$.
Since $|a|^2=\rho$ and $\int_{\R^3}e^{-|y|^2}\dd y=\pi^{3/2}$, we have
$\int C_*^2\dd\nu=B$. The jumps are $O(m^{-1/2})$, so the integral
of $|C_*|^3$ is $O(m^{-1/2})$. Expanding the characteristic exponent
gives convergence in law to $\sqrt B\,G$ at each point. Subtracting
the zero first moment in the exponential moment formula gives
uniform bounds for every fixed exponential moment as $m\to\infty$.
Thus the averages converge locally uniformly in $s$ by
\eqref{eq:growth}, with common growth $C(1+|s|^p)$. Applying the
locally uniform limit in \sect{sec:limits}(i) to \eqref{eq:firsttransfer}
proves \eqref{eq:gaussian}.
\end{proof}

\section{An exact third moment and the cubic equation}\label{sec:cubic}

For $f(s)=s^3$ a single amplitude scale in \prop{prop:poisson}
suffices at each stage of approximation. We first show how to
eliminate the lower powers of $R$ and obtain arbitrary signed
sources on $\Qm$. We give this argument for all $2\le r<5$ since
we will use it again in \sect{sec:harmonics}.

\subsection{Eliminating the lower moments}
Recall $R$ and $T_j$ from \eqref{eq:accumulate}--\eqref{eq:moments}
for a fixed $2\le r<5$. At order $k$ the lower moments are the
$T_j$ with $0\le j<k$. A source on the right-hand side of the
equation enters the reaction with a minus sign.

\begin{lemma}\label{lem:induct}
Suppose that on every family, for every $k\ge0$ and
$d_0\in C_c^\infty(\mathcal U;\C)$,
\begin{equation}\label{eq:remove}
       \theta f\Rel{\VV_{k-1}}\theta f-\Rea T_k[d_0].
\end{equation}
Then for every $h\in N$ supported in the middle interval,
$\theta f\Ra\theta(f+h)$.
\end{lemma}

\begin{proof}
We remove the lower sources by induction and then use polynomial
approximation along the rays.

\parthead{Step 1. Induction on the order}
For $k=0$ we have $\VV_{-1}=\{0\}$. Suppose inductively that
$\theta f\Ra\theta f-a_0$ for all $a_0\in\VV_{k-1}$.
We apply \eqref{eq:remove} with half the desired tolerance.
The resulting trajectory for $\theta f$ has a local source and a
particular $a_0\in\VV_{k-1}$ in addition to the prescribed source.
We view it as a trajectory for $\theta f-a_0$ and apply the induction
hypothesis with the remaining tolerance. This removes $a_0$ at the
cost of a second local source. By finite addition as proved after
\defn{def:transfer}, we obtain $\theta f\Ra\theta f-a_0$ for every
$a_0\in\VV_k$. Thus even the factors $h^{-2}$ in \eqref{eq:packetP}
are fixed before the lower orders are removed. Each transfer uses
the same interval $I$.

\parthead{Step 2. Density}
Let $\varphi\in L^2(Q;\R)$ be orthogonal to $\VV_k$ for every
$k\ge0$. Testing against both $d_0$ and $\ii d_0$ in
\eqref{eq:moments} and using \eqref{eq:alongray}, we find that
on each family, for almost every $z$ and simultaneously for all $j\ge0$,
\[
 \int_\ell^{r_{\rm e}}\varphi(t,q_t(z))\theta(q_t(z))
                         |a|^{r-3}a R^j\dd t=0 .
\]
Indeed, for each $j$ the integral is locally integrable in $z$
and has zero pairing with every smooth test. For each such $z$ the
density preceding $R^j$ defines a finite complex measure in time.
All moments of its pushforward under $R(\cdot,z)$ vanish. By
polynomial approximation on a compact interval this pushforward
is zero. Now $R$ is nondecreasing and strictly increasing on every
open interval where $\theta(q_t)>0$. Each closed subinterval of
such an interval is the full preimage of its image. Hence the
original density vanishes almost everywhere there. It also vanishes
where $\theta(q_t)=0$. Since $|a|>0$, by \eqref{eq:cover} and
volume preservation we obtain $\varphi\theta=0$ almost everywhere
on $\Qm$.

Taking orthogonal complements, we see that the $L^2(Q)$ closure
of $\bigcup_{k\ge0}\VV_k$ contains $\theta h$ for every $h\in L^2(Q)$
supported in $\Qm$. Convergence in $L^2(Q)$ implies convergence
in $N$. For $h\in N$ with the same support we truncate at finite
levels and pass to the strong $N$ limit of the additive sources
as in \sect{sec:limits}(ii).
\end{proof}

\subsection{A pair of harmonics}
Fix a family, $k\ge0$, a nonnegative $w\in C_c^\infty(\mathcal U)$
and $\beta\in C_c^\infty(\mathcal U;\C)$. For $0<\delta\le1$
choose $k_1=0$, $k_2=k$ and coefficients proportional to
$(1,\delta\beta)$ in \eqref{eq:poisson}. Here $\gamma$ denotes
the phase of the transported amplitude $a=|a|e^{\ii\gamma}$.
We use no independent mark in the following pair of harmonics.
With $\vartheta=\alpha+\gamma$ and $g_0=e^{-|y|^2/2}$, the jump $d$
and its reference intensity $\nu_0$ are given by
\begin{equation}\label{eq:mix}
 \begin{aligned}
 d&=2\chi |a|g_0\big[\cos\vartheta+
            \delta R^k g_0\Rea(\beta e^{-\ii\gamma}e^{2\ii\vartheta})\big],\\
 d\nu_0&=\delta^{-1} w(z)\rho^{-1}\dd\xi\dd y\,\frac{d\vartheta}{2\pi}.
 \end{aligned}
\end{equation}
Here and in \eqref{eq:poisson} we normalize nonzero center weights
by absorbing their total mass into $c_0$. Only $a/|a|$ enters, so
we need no continuous choice of the argument $\gamma$.

\begin{proposition}\label{prop:cubic}
For $f(s)=s^3$ and either choice of $\theta$, GCC suffices for
\eqref{eq:goal} for every $T>8\gc(W)$.
\end{proposition}

\begin{proof}
We take $r=3$ and $\delta=1$ in \eqref{eq:mix}. For $A\ge1$ we
use the jump $Ad$ with intensity $(2A^3)^{-1}\dd\nu_0$. This
corresponds to $c_1=A$ and $c_2=A\beta$ in \eqref{eq:poisson},
with no additional mark. By angular averaging $\int d\dd\nu_0=0$.
Differentiating the characteristic function of $X_*$ at zero,
we see that the second and third moments of the sum equal the
single-jump integrals of the corresponding powers. Thus
\begin{equation}\label{eq:cubicmean}
 \EE(s+X_*)^3=s^3+\frac{3s}{2A}\int d^2\dd\nu_0+
                              \frac12\int d^3\dd\nu_0 .
\end{equation}
In the cube of the bracket in \eqref{eq:mix}, only the product
of two first harmonics and one second harmonic can have nonzero
angular mean. For $b\in\C$ the mean of
$\cos^2\vartheta\,\Rea(b e^{2\ii\vartheta})$ is $\Rea b/4$.
Since $\rho=|a|^2$ and $\int_{\R^3} g_0^4\dd y=(\pi/2)^{3/2}$, we get
\begin{equation}\label{eq:cubicmoment}
 \frac{\theta}{2}\int d^3\dd\nu_0
 =C_3\chi^3\Rea T_k[w\bar\beta],\qquad C_3=3(\pi/2)^{3/2}.
\end{equation}
Averaging removes the common random angle $\alpha$. The transported
phase remains in $\Rea(\bar\beta a)$ in \eqref{eq:cubicmoment}.

Given $d_0$ in \lem{lem:induct}, choose $w$ strictly positive on
a neighborhood of $\supp d_0$. Set $\beta=-\bar d_0/(C_3w)$
there and extend it by zero. On $\Qo$ all active points have
$\chi=1$. For each fixed $A$, \prop{prop:poisson} gives
\eqref{eq:firsttransfer}. The added linear term in
\eqref{eq:cubicmean} is $O(A^{-1}|s|)$ uniformly in $q$, so it
tends to zero from bounded $S$ balls to $N$. By the locally
uniform limit under a common growth bound in \sect{sec:limits}(i)
and \eqref{eq:cubicmoment}, we obtain \eqref{eq:remove} without
dividing by $\theta$.

By \lem{lem:induct}, alternative (ii) of \prop{prop:enough} holds.
For every $T>8\gc(W)$ we may therefore take $L=T/8$.
\end{proof}

\section{Averaging a reaction of unbounded normalized mass}\label{sec:scales}

Beyond the cubic case, the appropriate jump sizes depend on the
growth of $M_f$ in \eqref{eq:mass}. Throughout this section suppose
$\sup_{R\ge1}M_f(R)=\infty$. We choose a distribution of jump
amplitudes in \eqref{eq:poisson} so that the averaged reaction
approaches a power on each half-line along a common sequence of
scales. We also estimate the error from translating the jump by
a trajectory of bounded $S$ norm.

\subsection{A common sequence of dilations}
The exponent to be used in \eqref{eq:accumulate} is
\begin{equation}\label{eq:index}
 r=2+\limsup_{R\to\infty}\frac{\log M_f(R)}{\log R}\in[2,p].
\end{equation}
Here $p>2$ by unboundedness of $M_f$, but $r=2$ is possible.
For large integers $i$ put
\[
 r_-=\max(2,r-1/(4i)),\qquad r_+=r+1/(4i)<5,\qquad
 W_i(t)=e^{-\sqrt{1+t^2}/i}.
\]
For $x>0$ define
\begin{equation}\label{eq:smoothed}
 \begin{aligned}
 F_{\pm,i}(x)&=\int_0^\infty \one_{\{xb\ge1\}}g_\pm(xb)
                       W_i(\log b)b^{-r-1}\dd b,\\
 F_i(x)&=F_{+,i}(x)+F_{-,i}(x),\qquad m_i(x)=F_i(x)/x^2 .
 \end{aligned}
\end{equation}
The cutoff at $xb=1$ is used only to choose scales.

\begin{lemma}\label{lem:records}
For each sufficiently large $i$ there exist $A=A_i$ and $m=m_i(A)$
such that
\begin{equation}\label{eq:records}
 \min(A,m)\ge e^{i^9},\qquad
 \frac{F_i(Au)}{m A^2}\le
 \begin{cases}u^{r_-},&0<u\le1,\\ u^{r_+},&u\ge1 .\end{cases}
\end{equation}
\end{lemma}

\begin{proof}
The substitution $y=xb$ expresses $F_i(x)/x^r$ as the integral of
$W_i(\log y-\log x)$ against
$\one_{\{y\ge1\}}(g_++g_-)(y)y^{-r-1}\dd y$.
By \eqref{eq:index}, for every $\eps>0$ the mass of this measure
on $[e^j,e^{j+1}]$ is at most $C_\eps e^{\eps j}$ for $j\ge0$.
Summing against $e^{-|j-\log x|/i}$ with $0<\eps<1/i$, we see
that $F_i$ is finite and continuous, with
$F_i(x)\le C_{i,\eps}x^{r+\eps}$ for $x\ge1$.
On $b\le1$ we have $W_i(\log b)b^{-r-1}\ge e^{-1}$, so
\begin{equation}\label{eq:massrecover}
 I_f(x)\le I_f(1)+e x F_i(x)\qquad (x\ge1).
\end{equation}
Thus $m_i$ is unbounded on $[1,\infty)$ with upper logarithmic
growth exponent $r-2$.

The function $F_i(x)x^{-r_-}$ is unbounded by this exponent
if $r_->2$ and by unboundedness of $m_i$ otherwise. We choose
$A_0\ge e^{i^9}$ such that $F_i(A_0)A_0^{-r_-}$ is maximal on
$[1,A_0]$ and at least $e^{i^9}$. We then maximize $F_i(x)x^{-r_+}$
over $x\ge A_0$. The maximum is attained at some $A\ge A_0$
since the function tends to zero by the bound with $\eps<1/(4i)$.
For $A_0\le x\le A$,
\[
 F_i(x)x^{-r_-}\le F_i(A)A^{-r_+}x^{r_+-r_-}
                         \le F_i(A)A^{-r_-}.
\]
By our choice of $A_0$ the final bound also holds on $[1,A_0]$.
In particular $m_i(A)\ge m_i(A_0)\ge e^{i^9}$. These inequalities
give \eqref{eq:records} for $Au\ge1$. If $x=Au<1$, then
$W_i(\log y-\log x)\le W_i(\log y)$ for $y\ge1$. Thus
$F_i(x)\le x^r F_i(1)\le x^{r_-}F_i(1)$, which yields the same
bound.
\end{proof}

Let $0\le\xi_0\le1$ be smooth, supported in $[-1,1]$ and equal
to one on $[-1/2,1/2]$. For $b>0$ define a finite measure and an
averaged function by
\begin{equation}\label{eq:dilation}
 d\lambda_i(b)=W_i(\log b)\xi_0(\log b/i^3)b^{-r-1}\dd b,\qquad
 J_i(d)=\frac{1}{m A^2}\int f(Abd)\dd\lambda_i(b) .
\end{equation}
The total mass $\Lambda_i=\lambda_i((0,\infty))$ is bounded below
by a positive constant independent of $i$. Since
$e^{-i^3}\le b\le e^{i^3}$ on the support, the mass, the density
and the first derivative of the density are bounded by $e^{C i^3}$.
As in \eqref{eq:poisson}, we normalize a finite mark measure by
absorbing its total mass into the intensity.

\begin{lemma}\label{lem:power}
There is a common subsequence with
$F_{\pm,i}(A)/(m A^2)\to \kappa_\pm$, where $\kappa_\pm\ge0$,
$\kappa_++\kappa_-=1$. On this subsequence
\begin{gather}
 |J_i(d)|\le |d|^{r_-}+|d|^{r_+}
                     +e^{C i^3}|d|/(m A),\label{eq:Jbound}\\
 J_i(d)\longrightarrow H_r(d)=\kappa_+ d_+^r-\kappa_- d_-^r
              \quad\text{locally uniformly in }d.\label{eq:Jlimit}
\end{gather}
Under \balcond\ every such limit has $\kappa_+=\kappa_-=1/2$.
\end{lemma}

\begin{proof}
By compactness of $[0,1]$ we may take a common subsequence for
the two ratios, whose sum is one. In \eqref{eq:dilation} we use
\eqref{eq:records} to bound the integral over $Ab|d|\ge1$ and
$|f(Abd)|\le C Ab|d|$ on the complement. This gives
\eqref{eq:Jbound}. For $|d|$ in a compact subinterval of
$(0,\infty)$ put $\alpha=|\log |d||/i$. Changing variables to
$y=xb$ in \eqref{eq:smoothed} and using $|(\log W_i)'|\le1/i$,
we obtain for each sign $\sigma$
\[
 e^{-\alpha}|d|^r F_{\sigma,i}(A)
 \le F_{\sigma,i}(A|d|)\le e^\alpha |d|^r F_{\sigma,i}(A).
\]

To estimate the effect of $\xi_0$, we split the range into
intervals $k\le\log b<k+1$ and put $b=e^k c$. Since $W_i(\log c)$
is bounded below for $1\le c\le e$, the absolute contribution of
one interval with $Ab|d|\ge1$, divided by $m A^2$, is at most
\[
 C e^{-|k|/i-rk}\frac{F_i(A|d|e^k)}{m A^2}
       \le C_d e^{-3|k|/(4i)}
\]
by \eqref{eq:records}, with $C_d$ uniform on the compact subinterval.
Summing over $|k|\ge i^3/2-1$ gives $O(i e^{-c i^2})$.
The last term of \eqref{eq:Jbound} controls the contribution from
$Ab|d|<1$. This proves \eqref{eq:Jlimit} away from zero. Since
$r_-\ge2$, \eqref{eq:Jbound} gives uniformity near zero as well.

Now assume \balcond\ and set $k_i(y)=y^{-r-1}W_i(\log(y/A))$.
This kernel is strictly decreasing since
$y k_i'(y)/k_i(y)\le -(r+1)+1/i<0$.
For fixed $i$ we have $k_i(y)I_f(y)\to0$ as $y\to\infty$ by
\eqref{eq:index} with $0<\eps<1/i$. By \eqref{eq:records},
\[
 \frac{A^r k_i(1)}{F_i(A)}
 \le\frac{A^{r-r_- -1/i}}{F_i(1)}
 \le \frac{A^{-3/(4i)}}{F_i(1)}\longrightarrow0.
\]
Indeed, we may fix $R_1>1$ with $I_f(R_1)>I_f(1)$ since $I_f$
is unbounded. On $[1,R_1]$ the weight $W_i(\log y)$ has a uniform
positive lower bound, so $F_i(1)$ does too. For fixed $R_0>1$,
the integral of $k_i(g_+-g_-)$ over $[1,R_0]$ and the boundary
term $k_i(R_0)(I_+-I_-)(R_0)$ are both
$O_{R_0}(A^r k_i(1)/F_i(A))=o(1)$ after multiplication by
$A^r/F_i(A)$. Given $\eps>0$, choose $R_0$ with
$|I_+-I_-|\le\eps I_f$ on $[R_0,\infty)$. Integrating by parts
there, we bound $|F_{+,i}(A)-F_{-,i}(A)|/F_i(A)$ by $o(1)$ plus
\[
 \eps\frac{A^r}{F_i(A)}\int_1^\infty (-k_i') I_f\dd y
   =\eps\left(1+\frac{A^r k_i(1)I_f(1)}{F_i(A)}\right).
\]
Since $\eps$ is arbitrary, $\kappa_+=\kappa_-=1/2$.
\end{proof}

\subsection{Translation and the probability of several jumps}
We now estimate the error in \eqref{eq:Jlimit} after translation
by a trajectory with bounded $S$ norm. A pointwise estimate using
only the upper growth exponent $p$ could be too large compared
with $m A^2$. Given the undilated values $d_j$, we choose an index
maximizing $|d_j|$, condition on the other dilations and integrate
first in the dilation at that index.

\begin{lemma}\label{lem:rare}
At each $q\in\Qo$ consider a Poisson sum $X_i$ with jumps $Abd$
and intensity $d\varrho_i\dd\lambda_i(b)$, where $d$ depends on
the first mark only. Both the first mark measure and $d$ may
depend measurably on $i,q$. Suppose uniformly on $\Qo$ that
\begin{equation}\label{eq:raremom}
 \gamma_i=\int d\varrho_i\le e^{-i^8},\qquad
 m A^2\int (|d|^{r_-}+|d|^{r_+})\dd\varrho_i\le C .
\end{equation}
Assume for each fixed $i$ that the jump integrals of $|Abd|^p$ are
bounded in $q$. Then
\begin{equation}\label{eq:rare}
 \begin{aligned}
 \EE f(s+X_i)&=f(s)+a_i(q)+E_i(q,s),&
 a_i&=m A^2\int J_i(d)\dd\varrho_i,\\
 \sup_i\|a_i\|_{L^\infty(\Qo)}&<\infty,&
 \sup_{\|U\|_S\le B}\|\one_{\Qo}E_i(q,U)\|_N&\longrightarrow0
                         \quad(B<\infty).
 \end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
For $|Abd|\ge1$, the single-jump integral of $|f(Abd)|$ is bounded
by \eqref{eq:records} and \eqref{eq:raremom}. On the complement
it is at most $C\Lambda_i\gamma_i$. This proves the bound on $a_i$
without an estimate of the first moment by higher powers near zero.
We treat multiple jumps and then the translation of one jump.

\parthead{Step 1. Several jumps}
We temporarily normalize $\lambda_i$ to a probability. Given
$n\ge1$ first marks, put $d_*=\max_j|d_j|$. If $Ad_*<1$ or
$|s|>2n e^{i^3}Ad_*$, the growth bound for $f$ suffices.
Otherwise we condition on all dilations except the one at
an index $j$ with $|d_j|=d_*$. The translated sum then
has a density bounded by $e^{C i^3}/(Ad_*)$ and supported in
$[-R,R]$ with $R=3n e^{i^3}Ad_*$. Its integral against $|f|$
is at most $e^{C i^3} I_f(R)/(Ad_*)$. By \eqref{eq:massrecover}
and \eqref{eq:records} we obtain in all cases
\begin{equation}\label{eq:many}
 \EE_b\left|f\left(s+\sum_{j=1}^n Ab_jd_j\right)\right|
 \le e^{C i^3}(1+n)^6
 \left(1+|s|^p+m A^2\sum_{j=1}^n(|d_j|^{r_-}+|d_j|^{r_+})\right).
\end{equation}
Here $R/(Ad_*)=3n e^{i^3}$ and $1+r_+<6$. Cancellation among
the jumps does not affect the density bound.

Restoring the mass $\Lambda_i$ and integrating over the first
marks, we bound the sum over $n\ge2$ in the Poisson expansion by
\[
 \begin{aligned}
 &e^{C i^3}\sum_{n\ge2}
   \frac{(1+n)^6\Lambda_i^n}{n!}
    \big(\gamma_i^n(1+|s|^p)+C n\gamma_i^{n-1}\big)\\
 &\hspace{20mm}\le e^{C' i^3}
            \big(\gamma_i^2(1+|s|^p)+\gamma_i\big).
 \end{aligned}
\]
For $n=0,1$, replacing $e^{-\Lambda_i\gamma_i}$ by one costs at
most $e^{C i^3}\gamma_i(1+|s|^p)$ by \eqref{eq:many}.
All these errors satisfy \eqref{eq:smallE}.

\parthead{Step 2. One jump}
Set $B_i=e^{i^4}$ and $K_i=e^{i^5}$. On $|s|\le B_i$ the region
$A|d|\le K_i$ contributes at most $e^{C i^5}\gamma_i$ to the
difference of the translated and untranslated single-jump integrals.
For $A|d|>K_i$ we translate the density of $Abd$. Its change is
bounded by $e^{C i^3}B_i/(A|d|)^2$ and supported on
$|y|\le3e^{i^3}A|d|$. Integrating against $|f(y)|$ as in
\eqref{eq:many} for $n=1$ and then in $\varrho_i$, we obtain a
bound of $C e^{C i^3}B_i/K_i$. Both bounds tend to zero.

For $|s|>B_i$ the difference is at most $e^{C i^3}(1+|s|^p)$
by \eqref{eq:many}. With $p'=(5+p)/2\in(p,5)$ the $N$ norm on
the $S$ ball of radius $B$ is bounded by
$C_B e^{C i^3}B_i^{p-p'}\to0$. This proves \eqref{eq:rare}.
\end{proof}

In particular, if $\theta f\Rel{\VV}\theta\EE f(s+X_i)$ and
$a_i\rightharpoonup^* a_*$ in $L^\infty(\Qo)$, then
\begin{equation}\label{eq:addlimit}
 \theta f\Rel{\VV}\theta(f+a_*) .
\end{equation}
Indeed, we apply \lem{lem:transfer} with zero oscillation to
$\theta(f+a_i)$ and the remainder $\theta E_i$ in \eqref{eq:rare}.
The additive term cancels in the difference in \eqref{eq:Fbound}.
We set $a_i,E_i,a_*$ to zero on $\Qc$, using the freedom to change
reactions there. The fixed-$i$ averages are admissible by their
moment bounds. Only the values of $E_i$ on trajectories enter
the argument. Their state derivatives need no common bound.

\subsection{Signed sources from equal limiting coefficients}\label{sec:harmonics}

When $\kappa_+=\kappa_-=1/2$, the limiting power law
$H_r(d)=|d|^{r-1}d/2$ in \eqref{eq:Jlimit} is odd. With only
the first harmonic in \eqref{eq:mix}, the law of $d$ under the
uniform angle $\vartheta$ is symmetric for fixed values of the
other variables. Hence the angular average of $H_r(d)$ vanishes.
A small second harmonic driven by the same angle changes the
average to first order in $\delta$, with a sign we can choose
along each family.

Under \balcond\ the coefficients agree on every subsequence
given by \lem{lem:power}. One such subsequence suffices.

\begin{proposition}\label{prop:equal}
Suppose $\kappa_+=\kappa_-=1/2$ along some common subsequence
in \lem{lem:power}. Then for every $h\in N$ supported in $\Qm$
up to null sets we have $\theta f\Ra\theta(f+h)$.
Only the regular covering \eqref{eq:cover} is needed.
\end{proposition}

\begin{proof}
We verify \eqref{eq:remove} in \lem{lem:induct} in two steps.
We first scale the jumps in \eqref{eq:mix} to apply \lem{lem:rare},
then compute the first variation of the average in $\delta$.

\parthead{Step 1. The two harmonics at large amplitudes}
Fix a family and $k,w,\beta,\delta$ as in \eqref{eq:mix}, with
$r$ from \eqref{eq:index}. In \eqref{eq:poisson} we take
$c_1=Ab$ and $c_2=Ab\delta\beta(z)$, sharing the dilation mark
$b$ and the angle $\alpha$. The center and mark measure before
normalization is $w(z)\dd z\dd\lambda_i(b)/(\delta m A^2)$.
Thus the jump is $Abd$ with intensity $d\varrho_i\dd\lambda_i$, where
$d\varrho_i=(m A^2)^{-1}\dd\nu_0$.

To apply \lem{lem:rare}, we first restrict the intensity to
$|y|\le\log A$. There the mass of $\varrho_i$ is
$O_\delta((\log A)^3/(m A^2))$, at most $e^{-i^8}$ for large $i$
by \eqref{eq:records}. The moment condition \eqref{eq:raremom}
follows from $|d|\le Cg_0$. On $|y|>\log A$ we have for each integer $j\ge1$
\[
 \int |Abd|^j\dd\varrho_i\dd\lambda_i
      \le C_{\delta,j} e^{C_j i^3} A^j e^{-c_j(\log A)^2}.
\]
This decays faster than any inverse power of $A$. Over all of
$\R^3$ the corresponding bounds are polynomial in $A$. For
nonnegative jumps $Y$ with intensity $\nu$, the $j$th moment
of their Poisson sum is
\begin{equation}\label{eq:partitions}
 \sum_{\mathcal P_j}\ \prod_{B\in\mathcal P_j}
                  \int Y^{|B|}\dd\nu ,
\end{equation}
where the sum runs over partitions of $\{1,\ldots,j\}$. For
finite intensity we expand the power and group factors having
the same sampled index. The Poisson factorial moments follow by
differentiating $\exp(\nu(\text{total})(z-1))$ at $z=1$.
Monotone convergence extends \eqref{eq:partitions} to general
intensities. Applying it to absolute jump sizes, we bound every
fixed moment of the omitted sum by any inverse power of $A$.
By \eqref{eq:growth} and H\"older's inequality, omitting this
tail changes the averaged reaction by $o(1)(1+|s|^{p-1})$,
uniformly in $q$ for fixed $\delta$. This error satisfies
\eqref{eq:smallE}. The restriction on $y$ enters only in the
estimate of the average. We use the original waves of
\lem{lem:packet}, which have zero Dirichlet trace.

By \eqref{eq:Jbound}--\eqref{eq:Jlimit}, $|d|\le Cg_0$ and dominated
convergence, the additive part in \eqref{eq:rare} converges to
$\int H_r(d)\dd\nu_0$. Thus by \eqref{eq:firsttransfer} and
\eqref{eq:addlimit} we have
\begin{equation}\label{eq:mixresult}
 \theta f\Rel{\VV_{k-1}}\theta f+\theta\int H_r(d)\dd\nu_0 .
\end{equation}

\parthead{Step 2. The coefficient of the moment}
By homogeneity we can expand $H_r$ on the bracket in \eqref{eq:mix}.
Its derivative $r|s|^{r-1}/2$ is Lipschitz on bounded sets, even
for $r=2$. The constant term has zero angular average. In the
linear term the sine component averages to zero. Writing angular
averages as $\langle\cdot\rangle$, we obtain by integration by parts
\[
 m_r=\langle|\cos\vartheta|^{r-1}\cos(2\vartheta)\rangle
 =\frac{r-1}{r+1}\langle|\cos\vartheta|^{r-1}\rangle>0.
\]
Indeed $\langle|\cos\vartheta|^{r+1}\rangle=
r\langle|\cos\vartheta|^{r-1}\rangle/(r+1)$.
After integration against $\nu_0$ the second-order remainder is
$O(\delta)$ since $R$ is bounded and $g_0^{r+2}$ is integrable.

Recall that $e^{\ii\gamma}=a/|a|$ in \eqref{eq:mix}.
Using $\int_{\R^3} g_0^{r+1}\dd y=(2\pi/(r+1))^{3/2}$ and
$|a|^r\rho^{-1}\Rea(\beta e^{-\ii\gamma})
=|a|^{r-3}\Rea(\bar\beta a)$, we obtain
\begin{equation}\label{eq:mixconstant}
 \theta\int H_r(d)\dd\nu_0
 = C_r\chi^r\Rea T_k[w\bar\beta]+O(\delta),\qquad
 C_r=2^{r-1}r m_r(2\pi/(r+1))^{3/2}.
\end{equation}
The error is uniform in $q$.

Given $d_0\in C_c^\infty(\mathcal U;\C)$, choose $w$ positive
on a neighborhood of $\supp d_0$ and set $\beta=-\bar d_0/(C_r w)$
there, extended by zero. On active branches over $\Qo$ we have
$\chi=1$. Letting $\delta\downarrow0$ in \eqref{eq:mixresult}
gives \eqref{eq:remove}. For a prescribed accuracy we choose
first $\delta$, then $i$ and finally the finite wave array for
that pair. Applying \lem{lem:induct} to the resulting lower-order
sources completes the proof.
\end{proof}

\section{Concentration during part of a ray's flight}\label{sec:projections}

For an asymmetric reaction, changing the relative phase of two
harmonics need not change the sign of the averaged force. We now
distribute nearby initial phase points so that their position
density concentrates during prescribed intervals and stays bounded
in a moment sense at almost every other time. This is where we
use \sepcond.

\subsection{Sampling the variance}
First we derive an averaging result that uses only regularity
of the families. We will apply it both to \eqref{eq:gaussian}
and to iterated Gaussian averages in \sect{sec:stopping}.
Suppose $F$ satisfies \eqref{eq:perturb} and for every finite
projection $B$ in \eqref{eq:finiteB},
\begin{equation}\label{eq:Hstart}
 \theta F\Ra\theta H(q,B,s),\qquad H(q,0,s)=F(q,s).
\end{equation}
Here $H$ is measurable in $q$, continuous in $(v,s)\in[0,\infty)
\times\R$, and for some integer $d\ge1$ satisfies
\begin{equation}\label{eq:Hbounds}
 \begin{aligned}
 |H(q,v,s)|&\le C(1+|s|^p+v^d),\\
 |H(q,v,s)-H(q,v,s')|
 &\le C(1+v^d)(1+|s|^{p-1}+|s'|^{p-1})|s-s'| .
 \end{aligned}
\end{equation}

On each of finitely many families we again take a smooth compactly
supported probability density $w(z)$ on $\mathcal U$ and an
independent mark $\gamma$ with law $\PP_\gamma$. Take a bounded
nonnegative multiplier $d_\gamma$ and a probability density
$g_{z,\gamma}(e)$ on $\R^6$, smooth in $e$, jointly continuous
in $(z,e)$ and measurable in $\gamma$. Assume common compact
support and a uniform bound for fixed parameters. We use the
density of the linearized position projection
\begin{equation}\label{eq:K}
 K(t,z,\gamma,y)\dd y=(D_z q_t)_\#\big(g_{z,\gamma}(e)\dd e\big).
\end{equation}
Since $D_z q_t$ has rank three with a uniformly bounded right
inverse, $K$ is bounded and supported on a common ball in $y$.
At collisions we may use the frame on either side, with the
corresponding rotation of $y$. For $q=(t,x)$ and
$z=\Phi_t^{-1}(x,\xi)$ on active branches as in \sect{sec:visits},
let $W_*$ be the Poisson sum with jumps and intensity
\begin{equation}\label{eq:secondlaw}
 h=\chi^2 d_\gamma K(t,z,\gamma,y),\qquad
 d\nu=c_0w(z)\dd\xi\dd y\dd\PP_\gamma ,
\end{equation}
where $y$ is restricted to that ball and $c_0>0$ may depend on
the family.

\begin{lemma}\label{lem:second}
Under \eqref{eq:Hstart}--\eqref{eq:Hbounds},
\begin{equation}\label{eq:secondtransfer}
                \theta F\Ra\theta\EE H(q,W_*,s).
\end{equation}
In particular for $H(q,v,s)=\EE F(q,s+\sqrt v\,G)$ we may use
the sum of jumps $\sqrt h\,G_i$ with independent standard Gaussian
marks in place of $\sqrt{W_*}\,G$.
\end{lemma}

\begin{proof}
In each family we take $\floor{c_0\eta^{-3}}$ samples $(z_i,\gamma_i)$,
independently within and across families. Let $W_\eta=\sum_i X_i$ with
\[
 X_i=\chi^2\Pi\!\left[
 d_{\gamma_i}\eta^{-3} g_{z_i,\gamma_i}((\,\cdot-z_i)/\eta)\right].
\]
For small $\eta$ these are finite projections since the centers
have compact support in the chart. Each weight in phase space has
mass $O(\eta^3)$. By Lipschitz dependence of $q_t$ on initial
phase points, $X_i$ is supported in a tube $|x-q_t(z_i)|\le C\eta$.
On each extended segment the final momentum is within $C\eta$ of
the extended center momentum, so the momentum volume cancels
$\eta^{-3}$. By volume preservation, \eqref{eq:tube} holds with
the tube indicators as $D_i$.

At a fixed interior point $(t,x)$ put $q_t(z_i)=x-\eta y$ and
$p_t(z_i)=\xi$, with Jacobian $\eta^3$. In the projection integral
for $X_i$ we write the final momentum as $\xi+\eta\zeta$. The
increment in initial phase space divided by $\eta$ then tends to
$(D_z\Phi_t)^{-1}(y,\zeta)$. Integrating $g_{z,\gamma}$ at this
vector over $\zeta$ gives $K(t,z,\gamma,y)$ since
$\det D_z\Phi_t=1$. For sufficiently small $\eta$ all contributing
points near the center lie on the same branch by transversality
and the positive distance of $x$ to the boundary. By the compact
tube bound and the characteristic function calculation in the
proof of \prop{prop:poisson}, $W_\eta$ converges in law to $W_*$
at almost every $q$.

We apply \lem{lem:sampling} to $\one_{\Qo}\theta H(q,w,s)$ for
rational $s$ and the countable dense set of bounded tests in
\sect{sec:limits}(iii). We take $a=(5+p)/2$ and
\[
 h_0\ge\max\{10d/(a-p),\,2d,\,5d/a\}.
\]
Since $2a\le10$, we have $2ad/(a-p)\le10d/(a-p)$ for the second
mixed norm in \eqref{eq:weights}. By the finite measure embeddings,
$1+W_\eta^d$ is uniformly bounded in both spaces of
\eqref{eq:weights} and in $D_a$. Each fixed $W_\eta$ is bounded.
The limiting average satisfies \eqref{eq:growth} by the bounded
moments of $W_*$. Extending weak convergence to each fixed
$u\in S$ as in \sect{sec:limits}(iii), we apply \lem{lem:transfer}
with $v_n=0$ and $G_n=F_n=\theta H(q,W_\eta,s)$ using
\eqref{eq:Hstart}. This proves \eqref{eq:secondtransfer}.
The last assertion follows by adding independent centered
Gaussians conditionally on the jumps.
\end{proof}

In the Gaussian case we have taken the limits first in the packet
width $\eps\downarrow0$, next in $m\to\infty$ in \cor{cor:gaussian}
and finally in $\eta\downarrow0$. For a prescribed tolerance and
a fixed trajectory in \defn{def:transfer}, we first choose a
realization of $W_\eta$, then an approximation to its Gaussian
average and finally the finite array of wave packets.

\subsection{Singular values of the transverse projection}
Fix one family and rescale its time interval $[\ell,r_{\rm e}]$
affinely to $[0,1]$. We retain the notation $U_z(t)$ and
$\mathcal K_z(t)$ from \eqref{eq:Ut} in the rescaled variable.
Choose a $4\times2$ matrix $E_z(s)$ whose columns form an
orthonormal basis of $\mathcal K_z(s)$, continuous in $z$ and
uniformly Lipschitz in $s$. Indeed, the projection
$I_4-U_z^T(U_zU_z^T)^{-1}U_z$ has these properties. Starting
from the vertical frame at zero, on each subinterval of a fine
fixed grid we project the frame at the preceding grid point
onto $\mathcal K_z(s)$ and orthonormalize. The smaller singular
value of the projected frame stays uniformly positive.

For $1\le j\le n$ let $\sigma_{1j}\ge\sigma_{2j}$ be the singular
values of $U_z(t)E_z(j/n)$. The kernels at $j/n$ and $t$ agree
precisely when \emph{both} singular values vanish. The next lemma
distinguishes rank zero from rank one.
\begin{lemma}\label{lem:grid}
With $D_j=\prod_{\nu=1}^2(\sigma_{\nu j}+1/n)^{-1}$ we have
\begin{equation}\label{eq:grid}
 \sum_{j=1}^n D_j\le C n^2,\qquad
 \sum_{|j/n-t|\ge b}D_j\le C_{t,z,b}\, n\log(2n)\quad (b>0).
\end{equation}
The first bound holds on the whole chart. The second holds at
each $(t,z)$ satisfying the comparison with every $s$ in \sepcond.
\end{lemma}

\begin{proof}
On the segment containing $s$ we use transverse phase coordinates
at its beginning. In these coordinates $\mathcal K_z(s)$ consists
of $(-ue,e)$ with $e\in\R^2$, where $u$ is elapsed physical time
on the segment divided by $|p_\ell|$. Write $U_z(t)$ in the same
input coordinates as $(A_0,B_0)$. The singular values of
$U_z(t)E_z(s)$ are comparable to those of $B_0-u A_0$ since $u$,
the coordinate changes and their inverses are uniformly bounded.
The rows of $(A_0,B_0)$ are the position rows of a symplectic
matrix, so $A_0B_0^T=B_0A_0^T$. Multiplying both blocks on the
left by $(A_0A_0^T+B_0B_0^T)^{-1/2}$ gives blocks $A,B$ with
$A+\ii B$ unitary, again with bounded change and inverse.

We apply real orthogonal changes on the left and right to both
blocks so that $A=\diag(a_1,a_2)$ with $a_i\ge0$. Unitarity gives
$B^TB=BB^T=I_2-A^2$, so $B$ preserves each eigenspace of $A^2$.
On each positive block $AB^T=BA^T$ implies symmetry of $B$,
and a common orthogonal change diagonalizes it. On the zero
block $B$ is orthogonal and a right change suffices. Thus after
ordering, the two singular values are comparable to $|b_i-u a_i|$
with $a_i^2+b_i^2=1$.

On a bounded interval of $u$, either $a_i\ge c$ or
$|b_i-u a_i|\ge c$ throughout the interval, with $c>0$ depending
only on the interval. In the first case each band of width $1/n$
in the values of $b_i-u a_i$ contains a bounded number of grid
points since $u$ changes by a fixed multiple
of $1/n$. Hence the sums of $(|b_i-u a_i|+1/n)^{-1}$ and
$(|b_i-u a_i|+1/n)^{-2}$ are $O(n\log(2n))$ and $O(n^2)$,
respectively. Cauchy--Schwarz and summation over the finitely
many segments prove the first estimate in \eqref{eq:grid}.
Under the pointwise hypothesis, continuity and compactness give
\begin{equation}\label{eq:offdiag}
 \inf_{|s-t|\ge b}\|U_z(t)E_z(s)\|_{\rm op}>0
\end{equation}
whenever the set is nonempty. Thus only $\sigma_{2j}$ can
approach zero for $|j/n-t|\ge b$. There $D_j$ is bounded by a
constant times the sum of the two regularized affine reciprocals,
proving the second estimate in \eqref{eq:grid}. We will use
\eqref{eq:offdiag} pointwise without integrating its reciprocal.
\end{proof}

To obtain \eqref{eq:offdiag} for all $b>0$ we must rule out a second
time at which both transverse factors vanish. In
\ex{ex:diameter} both vanish along a diameter of the ball, whereas
only one vanishes at the corresponding focus on a cylindrical patch.

\subsection{Position densities for a prescribed set of times}
Let $J\subset[0,1]$ be a finite union of closed intervals, possibly
empty. We now construct the densities $g_{z,\gamma}$ in \eqref{eq:K}.
At fixed $(t,z)$ we distinguish the product measure
$dy\dd\PP_\gamma$ in \eqref{eq:secondlaw} from the probability measure
\begin{equation}\label{eq:tilt}
 d\PP^*=K(t,z,\gamma,y)\dd y\dd\PP_\gamma,\qquad v=\sqrt K/H ,
\end{equation}
where $H\ge1$ here denotes a scale. Negative powers of $v$ under
$\PP^*$ are evaluated only where $K>0$.

\begin{proposition}\label{prop:density}
Assume \sepcond. For each $J$ and $H\to\infty$ there are densities
as in \eqref{eq:K} supported in a fixed ball such that
\begin{equation}\label{eq:concentration}
 \begin{aligned}
 \EE^*v^4&\le C,\qquad \EE^*v^{-2}\le C H^2
                                      &&\text{on the whole chart},\\
 \limsup_{H\to\infty}\EE^*v^{-2}&\le C &&(t\in\inter J),\\
 \limsup_{H\to\infty}\EE^* K&\le C
                         &&\text{for a.e. }(t,z)\text{ with }t\notin J .
 \end{aligned}
\end{equation}
The constants depend only on the fixed family. The thresholds for
the last two bounds may depend on $t,z,J$.
\end{proposition}

\begin{proof}
We construct a distribution on transverse perturbations using binary
digits. To estimate the second and third moments of its projected
density, we reveal sampled paths one at a time. We then mix
independent copies of the distribution.

\parthead{Step 1. One distribution of digits}
For an integer $n$ put $E_j=E_z(j/n)$ and
\[
 d_j=\begin{cases}1/n,&j/n\in J,\\1,&j/n\notin J,\end{cases}
 \qquad \delta_j=\max_{1\le l\le n}2^{-|l-j|/2}d_l.
\]
To each nonempty word $p$ of length at most $n$ on the alphabet
$\{0,1\}^2$ we assign an independent translation $T_p$ in $\R^4$
with a fixed smooth probability density supported in the unit ball.
These translations at the vertices of a tree form a mark.
Conditional on the tree we draw independent uniform digits $a_j$
in the alphabet, a uniform tail $u_*\in[0,1]^2$ and an independent
translation $T_*$ with the same law as $T_p$. The transverse perturbation is
\begin{equation}\label{eq:digits}
 e_\perp=\sum_{j=1}^n 2^{-j}
       (E_j a_j+\delta_j T_{a_1\ldots a_j})
             +2^{-n}(E_n u_*+\delta_n T_*).
\end{equation}
Paths with a common prefix share the corresponding vertex
translations. Each path has its own independent $T_*$. We append
independent longitudinal position and momentum perturbations with
fixed smooth compactly supported densities in the initial frame.
By the decomposition of the differential preceding \eqref{eq:Ut},
the final longitudinal position keeps its initial density.
The last smooth translation $T_*$ in \eqref{eq:digits} gives a
smooth conditional density in six variables, continuous also in
$z$. Its bound may depend on $n$, while the support radius is
absolute.

Write $M_j=U_z(t)E_j$. We subtract the position of a fixed prefix
of length $j-1$ and divide the remaining transverse position by
$2^{1-j}$. The result is within $C\delta_j$ of $M_j u$, where
\[
 u=\sum_{l=j}^n 2^{j-1-l}a_l+2^{j-1-n}u_*
\]
is uniform on the unit square before any restrictions on later
digits. Indeed $\|E_l-E_j\|\le C|l-j|/n$,
$\delta_l\le2^{|l-j|/2}\delta_j$ and $1/n\le\delta_j$.
Since $|T_p|,|T_*|\le1$, summing the geometric series gives this
error bound uniformly over the translations.

For $t\in\inter J$ take $j/n$ nearest to $t$. Eventually $j$ is
more than $2\log_2 n$ indices away from every grid point outside
$J$. Thus $\delta_j=1/n$ and $\|M_j\|\le C/n$ since $U_z(t)E_z(t)=0$.
The transverse support lies in $4^{j-1}$ disks of radius
$C2^{1-j}/n$. Including the longitudinal variable, the position
density $K_0$ of one tree has support volume at most $C/n^2$
for such $t$ and large $n$.

\parthead{Step 2. Conditional densities after observing paths}
For fixed $t,z$ define
\[
 B_n=\sum_{j=1}^n\prod_{\nu=1}^2(\sigma_{\nu j}+\delta_j)^{-1}.
\]
We reveal $l=1$ or $2$ paths, including their digits, tails,
longitudinal variables and the translations at the vertices
visited. The unvisited translations retain their original independent
laws. Conditional on this information, we claim that the density
of the next position is bounded by $ClB_n$.

\begin{figure}[tbp]
\centering
% One possible branch for l=2, 1<j<n. Intermediate vertices are suppressed.
\begin{tikzpicture}[x=10mm,y=10mm,font=\small,
    known/.style={draw=waveblue,line width=1pt},
    fresh/.style={draw=waveorange,line width=1.05pt,dash pattern=on 4pt off 2.1pt},
    tail/.style={-{Stealth[length=2.1mm,width=1.65mm]},line width=.65pt},
    every node/.style={inner sep=1.8pt}]
  \node at (1.7,1.73) {Fixed prefix};
  \node at (5.4,1.73) {Level $j$};
  \node at (9.85,1.73) {Level $n$};
  \node at (12.32,1.73) {Independent tails};
  \draw[known] (.10,0) -- (3.25,0);
  \node[above] at (1.65,.10) {length $j-1$};
  \node at (1.43,-.55) {probability $4^{1-j}$};
  \node at (1.43,-1.09) {inverse area $4^{j-1}$};
  \draw[densely dotted,line width=.9pt,black!55] (3.25,0) -- (5.4,-1.14);
  \draw[black!55] (5.4,-1.14) circle[radius=2pt];
  \node[right] at (5.55,-1.14) {unused};
  \foreach \yy/\k in {1.14/1,.38/2}{
    \draw[known] (3.25,0) -- (5.4,\yy) -- (9.85,\yy);
    \fill[waveblue] (5.4,\yy) circle[radius=2.25pt];
    \fill[waveblue] (9.85,\yy) circle[radius=2.25pt];
    \node[fill=white] at (7.60,\yy) {exposed path \k};
  }
  \draw[fresh] (3.25,0) -- (5.4,-.38) -- (9.85,-.38);
  \fill[waveblue] (3.25,0) circle[radius=2.4pt];
  \draw[waveorange,line width=1.2pt,fill=white] (5.4,-.38) circle[radius=3pt];
  \draw[waveorange,line width=.8pt,fill=white] (9.85,-.38) circle[radius=2.15pt];
  \node[fill=white] at (7.60,-.38) {third path};
  \foreach \yy in {1.14,.38,-.38}{
    \draw[tail] (10.04,\yy) -- (11.29,\yy);
    \node at (12.32,\yy) {$(u_*,T_*)$};
  }
  \draw[waveorange,line width=.65pt] (5.52,-.48) -- (7.78,-1.14) -- (8.14,-1.14);
  \node[right] at (8.18,-1.14) {first new translation $T_{a_1\ldots a_j}$};
\end{tikzpicture}
\caption{A third path first leaves the exposed vertices at level $j$.}
\label{fig:tree}
\end{figure}

Figure~\ref{fig:tree} shows the case $l=2$ and $1<j<n$, with
intermediate levels suppressed. Suppose the first unvisited vertex
of the new path occurs at level $j$. There are at most $l$ possible
exposed prefixes of length $j-1$, each of probability $4^{1-j}$.
For a fixed such prefix and a target $y'$ in normalized transverse
coordinates, Step~1 gives the necessary condition
$|M_j u-y'|\le C\delta_j$. All unexposed translations are already
accounted for in the error $C\delta_j$. Thus the condition involves
only the exposed prefix, the digits $a_j,\ldots,a_n$ and the tail
$u_*$. Dropping the first-departure restriction when estimating
its probability, we can use the uniform law of $u$ to bound it by
\[
 C\prod_{\nu=1}^2\frac{\delta_j}{\sigma_{\nu j}+\delta_j}.
\]
Indeed, in singular vector coordinates each side length is bounded
by the smaller of a constant and $C\delta_j/\sigma_{\nu j}$.

For digits and tail satisfying the condition and the first-departure
restriction we now integrate in $T_{a_1\ldots a_j}$. This translation
is still independent and its coefficient is $\delta_j/2$ in the
normalized coordinates. Since both singular values of $U_z(t)$
are uniformly bounded away from zero, the projected density is
bounded by $C\delta_j^{-2}$. Returning to the original coordinates
multiplies the bound by $4^{j-1}$, canceling the prefix probability
$4^{1-j}$. If the path never departs, it has at most $l$ possible
words of probability $4^{-n}$. The independent pair $(u_*,T_*)$ at
scale $2^{-n}$ gives the same estimate as the last summand using
$M_n,\delta_n$. The longitudinal density is bounded. Summing over
$j$ proves the conditional bound.

Let $\varphi_\epsilon$ be a nonnegative smooth approximate identity
on $\R^3$. For the path positions $Y_i$, conditional independence
given the \emph{entire} tree gives, for $h=2,3$,
\[
 \EE\int K_0(\varphi_\epsilon*K_0)^{h-1}\dd y
 =\EE\prod_{i=2}^h\varphi_\epsilon(Y_1-Y_i)
 \le (h-1)!(C B_n)^{h-1}.
\]
For the inequality we condition successively on only the paths
already observed and use the bound $ClB_n$. Conditioning on the
entire tree here would leave no fresh vertex translations.
By continuity of $K_0$ and Fatou's lemma as $\epsilon\downarrow0$,
we obtain $\EE\int K_0^h\dd y\le C_h B_n^{h-1}$.

\parthead{Step 3. Mixing independent copies}
Put $n=\ceil{H^3}$ and $m=\ceil{n^2/H^2}$. We mix $m$ independent
trees with equal weights, giving each tree an additional independent
transverse translation with a fixed smooth compactly supported
density. All the trees and translations belong to one mark
$\gamma$. The resulting conditional density of perturbations
satisfies the assumptions of \eqref{eq:K} for fixed $H$.

At each $y$ the $h$th moment of a translated tree's position density
is bounded by $C_h B_n^{h-1}$ for $h=1,2,3$. Indeed the extra
transverse translation has a uniformly bounded projected density,
so we can integrate the transverse density to power $h$ and use
Step~2. The longitudinal factor is fixed and bounded, and its $h$th
power has strictly positive integral. We expand $K^2$ and $K^3$
and separate equal tree indices from different ones. By independence
and the common support,
\begin{equation}\label{eq:treebounds}
 \EE\int K^2\dd y\le C(1+B_n/m),\qquad
 \EE\int K^3\dd y\le C(1+B_n/m+(B_n/m)^2).
\end{equation}

By \eqref{eq:grid}, $B_n\le Cn^2$ everywhere. For $t\notin J$
a fixed neighborhood of $t$ is disjoint from $J$, so $\delta_j=1$
for grid points there. Applying the second bound of \eqref{eq:grid}
on the complement yields $B_n=O_{t,z,J}(n\log(2n))$ at almost
every such point. Since $m\asymp H^4$, we have $B_n/m\le C H^2$
everywhere and $B_n/m\to0$ almost everywhere off $J$.
On $\inter J$, Step~1 gives a support volume of at most
$Cm/n^2\le C/H^2$ eventually. We conclude \eqref{eq:concentration}
from \eqref{eq:treebounds} and
\[
 \EE^*v^4=H^{-4}\EE\int K^3\dd y,\qquad
 \EE^*v^{-2}=H^2\EE|\{K>0\}|,\qquad
 \EE^*K=\EE\int K^2\dd y .
\]
\end{proof}

Thus on $\inter J$ both $v$ and $v^{-1}$ are tight under
$\PP^*$, while off $J$ even $\sqrt K$ is tight almost everywhere.
This last conclusion will be important when the exponent
\eqref{eq:index} equals two. From now on we return to physical time,
using the affine image of $J$ on each family.

\section{One sign of forcing from unequal limiting coefficients}\label{sec:unequal}

Suppose $M_f$ is unbounded on $[1,\infty)$ and the subsequence
in \lem{lem:power} has $\kappa_+\ne\kappa_-$. By Gaussian symmetry,
$\EE H_r(G)=(\kappa_+-\kappa_-)\EE G_+^r\ne0$.
We use \prop{prop:density} to concentrate this average on a chosen
time interval of a ray family. We then prove density in the cone
of nonnegative sources.

\begin{proposition}\label{prop:unequal}
Assume \sepcond\ and let $\sigma=\sgn(\kappa_+-\kappa_-)$.
For every $h\in N$ nonnegative and supported in $\Qm$,
$\theta f\Ra\theta(f+\sigma h)$.
\end{proposition}

\begin{proof}
We first obtain weights bounded above and below by positive
constants independent of the interval on a fixed family. We need
this uniformity in the Lebesgue point argument in Step~2.

\parthead{Step 1. An interval of one family}
Fix a family and a closed interval $J\subset[\ell,r_{\rm e}]$
with rational endpoints. Returning to \lem{lem:records}, we write
$A=A_i$ and $m=m_i(A_i)=F_i(A_i)/A_i^2$. We use the densities of
\prop{prop:density} at scale $H=A_i$ and put $v=\sqrt K/A_i$.
For a nonnegative
$w\in C_c^\infty(\mathcal U)$ we take in \eqref{eq:secondlaw}
the multiplier $b^2$ with dilation mark measure $\lambda_i$ from
\eqref{eq:dilation} and center weight $w/m$, normalizing as needed.
By \cor{cor:gaussian} and \lem{lem:second} we have
$\theta f\Ra\theta\EE f(s+X_i)$, where on $\Qo$ the jumps and
first mark measure of \lem{lem:rare} are
\[
 d=vG,\qquad Ab d=b\sqrt K\,G,\qquad
 d\varrho_i=m^{-1}w(z)\dd\xi\dd y\dd\PP_\gamma\dd\PP_G .
\]
Here $G$ is independent and $y$ ranges over a fixed ball. Since
$m\ge e^{i^9}$, the total mass $O(1/m)$ of $\varrho_i$ is at most
$e^{-i^8}$ for large $i$. All required moments are finite uniformly
in $q$ for fixed $i$. For $s_0\in\{r_-,r_+\}$,
\[
 m A^2\int |d|^{s_0}\dd\varrho_i
   =\int w(z)\,\EE^*v^{s_0-2}\,\EE|G|^{s_0}\dd\xi\le C
\]
by \eqref{eq:concentration}, since $0\le s_0-2<3$.
Thus \eqref{eq:raremom} holds eventually and the additive term in
\eqref{eq:rare} is
\begin{equation}\label{eq:tiltadd}
 a_i=\Pi(w h_i),\qquad
 h_i(t,z)=\EE^*\!\left[v^{-2}J_i(vG)\right],
\end{equation}
where the expectation includes the independent $G$. We define
$h_i$ by \eqref{eq:tiltadd} on the entire family, including its
end intervals. We need the identity for $a_i$ only on $\Qo$,
where $\chi=1$ on active branches. Points with $K=0$ contribute
zero to the original integral.

By Cauchy--Schwarz and \eqref{eq:concentration} the contribution
of the last term in \eqref{eq:Jbound} to $h_i$ is bounded by
\[
 \frac{C e^{C i^3}}{m A}\EE^*v^{-1}\le\frac{C e^{C i^3}}{m}.
\]
The first two terms are dominated by $C(1+v^3)(1+|G|^5)$, with
uniformly bounded $6/5$ moment since $\EE^*v^{18/5}\le C$ by
\eqref{eq:concentration}. In particular $h_i$ is uniformly bounded
on the family.

At almost every $(t,z)$ with $t\notin J$, the variables $\sqrt K\,G$
are tight under $\PP^*$ by \eqref{eq:concentration}. On
$|\sqrt K\,G|\le R_0$ the argument $AbvG=b\sqrt K\,G$ in
\eqref{eq:dilation} is bounded by $e^{i^3}R_0$. By the original
growth bound and $\EE^*v^{-2}\le CA^2$, the contribution to $h_i$
is at most $C_{R_0}e^{C i^3}/m$, which tends to zero.
Uniform integrability of the first two terms and the vanishing last
term of \eqref{eq:Jbound} now give $h_i\to0$. This also treats
$r=2$, when $v^{-2}|vG|^2=|G|^2$ need not be small.

On $\inter J$ both $v$ and $v^{-1}$ are tight. Restricting first
to a compact subinterval of $v>0$ and bounded $G$, we can use
\eqref{eq:Jlimit}. We remove the restrictions by the same moment
bounds. Since $\EE G_-^r=\EE G_+^r$ by symmetry, we obtain
\[
 h_i-(\kappa_+-\kappa_-)\EE G_+^r\,\EE^*v^{r-2}\longrightarrow0 .
\]
By \eqref{eq:concentration} we can choose a compact subinterval
of $(0,\infty)$ independent of $J$ such that, at each such point,
$v$ lies in this subinterval with probability at least $1/2$
eventually. Hence the lower limit of $\sigma h_i$ on $\inter J$
is at least a positive constant independent of $J$.

Since $h_i$ is independent of $w$, we may extract a weak-$*$
convergent subsequence in $L^\infty(dt\dd z)$ before choosing $w$,
by separability of $L^1$. Testing against nonnegative functions and
using Fatou's lemma, we find that the limit is $\sigma\one_J H_J$
with $0<c\le H_J\le C$ almost everywhere on $J\times\mathcal U$.
The constants depend only on the family and reaction. By weak-$*$
continuity of $\Pi$, \eqref{eq:tiltadd} and \eqref{eq:addlimit},
we obtain
\begin{equation}\label{eq:intervalforce}
 \theta f\Ra\theta\big(f+\sigma\Pi(w\one_J H_J)\big)
           \quad\text{for every nonnegative } w\in C_c^\infty(\mathcal U).
\end{equation}
Each interval may have its own subsequence.

\parthead{Step 2. The positive cone}
In real $L^2(Q)$ take the convex cone generated by the nonnegative
projections $\Pi(w\one_J H_J)$ in \eqref{eq:intervalforce} over
all families and rational intervals. Add the subspace of functions
supported on $\Qc$. If $\varphi\in L^2(Q)$ pairs nonnegatively
with this cone, then $\varphi=0$ on $\Qc$. By \eqref{eq:alongray}
and the freedom to choose $w\ge0$, for almost every $z$ in each family
\[
 \int_J\varphi(t,q_t(z))H_J(t,z)\dd t\ge0
\]
for all rational intervals simultaneously. If the value of
$\varphi(t,q_t(z))$ at a Lebesgue point were $p_*<0$, the integral
over shrinking rational intervals containing that point would be
at most
\[
 c p_* |J| + C \int_J|\varphi(t,q_t(z))-p_*|\dd t<0
\]
eventually, a contradiction. Thus $\varphi(t,q_t(z))\ge0$ almost
everywhere on each family, and by \eqref{eq:cover} and volume
preservation $\varphi\ge0$ almost everywhere on $\Qm$.
By separation of closed convex cones, every nonnegative $L^2$
function supported in $\Qm$ lies in the strong closure of this cone.
Multiplication by $\sigma\theta$ is bounded on $L^2(Q)$, and we
absorb the added local subspace into the controls. We use finite
addition as proved after \defn{def:transfer}, truncate a general
nonnegative $h\in N$ supported in $\Qm$ as in \lem{lem:induct}
and pass to the strong $N$ limit by \sect{sec:limits}(ii).
\end{proof}

\section{Choosing where to average when the normalized mass is bounded}\label{sec:selection}

In this section and the next we assume \sepcond\ and
\begin{equation}\label{eq:boundedmass}
                 \sup_{R\ge1} I_f(R)/R^3<\infty .
\end{equation}
Rare large jumps can now contribute at the same order as many
small Gaussian increments. We keep both contributions. Our aim
is to apply a Gaussian average on any prescribed measurable set
and leave the reaction unchanged on its complement. We first
allow an additive term proportional to the variance there.

\begin{definition}\label{def:choice}
For a real constant $k$, let $\mathcal P(k)$ be the following
assertion. For every $F$ in \eqref{eq:perturb}, every finite
projection $B$ in \eqref{eq:finiteB}, and every measurable
$E\subset\Qo$,
\begin{equation}\label{eq:properties}
 \theta F\Ra\theta
 \begin{cases}
 \EE F(q,s+\sqrt{B}\,G),&q\in E,\\
 F(q,s)+kB,&q\in\Qo\setminus E .
 \end{cases}
\end{equation}
\end{definition}

We first obtain $\mathcal P(k)$ for one $k$ by averaging over
long intervals of logarithmic amplitude. In \sect{sec:stopping}
an iteration will give $k=0$ even for reactions vanishing on one
half-line.

\subsection{Dividing a given variance}
The iteration requires a more general version of \eqref{eq:properties}.
After fixing the desired projection $B$ we may choose the averaging
operation $H$. We need to know its behavior at large variance.

\begin{lemma}\label{lem:allocate}
Fix $F,B$ as in \defn{def:choice}. Suppose
\eqref{eq:Hstart} holds for \emph{every} finite projection in
place of $B$, and $H$ satisfies \eqref{eq:Hbounds}. Suppose further
that
\begin{equation}\label{eq:asymp}
 |H(q,v,s)|\le C(1+|s|^p+v),\qquad
 H(q,v,s)/v-\ell(v)\longrightarrow0\quad(v\to\infty)
\end{equation}
with convergence uniform in $(s,q)$ for $s$ in any fixed compact
interval and $q$ outside a null set.
Here $\ell$ is bounded continuous on $[0,\infty)$,
$u\mapsto\ell(e^{2u})$ is uniformly continuous, and
\begin{equation}\label{eq:logmean}
 \frac{1}{l_j}\int_{b_j}^{b_j+l_j}\ell(e^{2u})\dd u\longrightarrow k',
                 \qquad b_j,l_j\longrightarrow\infty .
\end{equation}
Then for every measurable $E\subset\Qo$,
\begin{equation}\label{eq:allocated}
 \theta F\Ra\theta
 \begin{cases}
 H(q,B,s),&q\in E,\\
 F(q,s)+k'B,&q\in\Qo\setminus E .
 \end{cases}
\end{equation}
\end{lemma}

\begin{proof}
We first assign time sets to the summands of $B$ and identify the
limiting law of the variance. We then evaluate the contribution of
large jumps. Finally we divide the weights of the summands to
approximate the desired space-time set.

\parthead{Step 1. The law at fixed time sets}
Index the summands of $B$ by $\alpha$, counting copies separately.
To each weight $b_\alpha$ we assign a finite union $J_\alpha$ of
closed intervals in that family's time interval. On $\Qo$ put
$D_b=\sum_\alpha\chi_\alpha^2\Pi_\alpha(b_\alpha\one_{J_\alpha})$,
so $0\le D_b\le B$. We suppress $\alpha$ when considering one summand.
Choose scales $H_j$ with $e^{b_j+l_j}/H_j\to0$ and take the
densities $K_j$ of \prop{prop:density} at scale $H_j$ for the
assigned sets. On active branches over $\Qo$ the jumps and
intensity in \eqref{eq:secondlaw} are
\begin{equation}\label{eq:variance}
 h=e^{2u}K_j/H_j^2,\qquad
 d\nu_j=b(z)H_j^2 e^{-2u}\dd\xi\dd y\dd\PP_\gamma\,\frac{du}{l_j},
                  \quad b_j\le u\le b_j+l_j .
\end{equation}
After absorbing normalization constants into $c_0$, the weights
and marks factor as required by \lem{lem:second}. For fixed $j$
all multipliers are bounded. The first moment measure is
\begin{equation}\label{eq:firstmeasure}
             h\dd\nu_j=b(z)\dd\xi\dd\PP^*\,du/l_j .
\end{equation}
Thus the Poisson sum $W_j$ has mean $B$. The logarithmic variable
$u$ is uniform on $[b_j,b_j+l_j]$ in \eqref{eq:firstmeasure}.

Put $v=\sqrt{K_j}/H_j$, so $h=e^{2u}v^2$. At interior times of
$J$ the jump $h$ tends to infinity in probability under the
probability factor in \eqref{eq:firstmeasure}. Indeed, by
\eqref{eq:concentration} the probability of $h\le R$ is at most
$R e^{-2b_j}\EE^*v^{-2}\to0$. For almost every $(t,z)$ with
$t\notin J$ we have $h\to0$ in probability since $\EE^*K_j$
is eventually bounded and $e^{2(b_j+l_j)}/H_j^2\to0$. By volume
preservation these limits hold at almost every $q\in\Qo$ for
almost every contributing $\xi$. We can integrate the probabilities
against $b(z)\dd\xi$ using the bound one. We take the remaining
limits in Steps~1 and~2 at such a fixed $q$.

Write $W_j=Y_j+Z_j$, where $Y_j$ sums the jumps outside their
assigned time sets and $Z_j$ sums those inside. We claim that
\begin{equation}\label{eq:YZ}
 Y_j\to B-D_b\quad\text{in }L^1(\PP),\qquad
 Z_j\to0\quad\text{in probability},\qquad \EE Z_j=D_b .
\end{equation}
For $Y_j$ the expected sum over $h>\eps$ tends to zero and the
variance of the remaining sum is at most $\eps B$. Letting
$j\to\infty$ and then $\eps\downarrow0$ gives convergence in $L^1$.
For $Z_j$ the expected sum over $h\le R$ tends to zero, while
the probability of any remaining jump is at most $B/R$. Letting
$j\to\infty$ and then $R\to\infty$ gives convergence in probability.

\parthead{Step 2. The contribution from large jumps}
By \lem{lem:second}, $\theta F\Ra\theta\EE H(q,W_j,s)$.
On a fixed compact interval of states, \eqref{eq:asymp} gives for
every $\eps>0$
\[
 \|H(q,W_j,\cdot)-W_j\ell(W_j)\|_\infty\le C_\eps+\eps W_j .
\]
Since $\EE W_j=B$, the left-hand side is uniformly integrable.
Indeed, on an event of probability $\eta$ its integral is at most
$C_\eps\eta+\eps B$. We first choose $\eps$ small and then $\eta$.
Also $Y_j\ell(W_j)$ is uniformly integrable by \eqref{eq:YZ}.
By continuity and convergence in probability, uniformly on the
compact state interval,
\[
 \EE H(q,W_j,s)
       =H(q,B-D_b,s)+\EE[Z_j\ell(W_j)]+o(1).
\]
We must retain the second term even though $Z_j\to0$ in probability.
Singling out one jump in the Poisson series and using
$n/n!=1/(n-1)!$ gives the Palm identity
\begin{equation}\label{eq:palm}
 \EE[Z_j\ell(W_j)]
       =\sum_{\rm families}\int \one_J(t)\,h\,\EE\ell(W_j+h)\dd\nu_j ,
\end{equation}
where the remaining sum $W_j$ on the right has its original law.

For fixed $R$ the small jumps in \eqref{eq:palm} satisfy
$\sum_{\rm families}\int \one_J(t)\one_{\{h<R\}}h\dd\nu_j\to0$.
For $h\ge R$, Markov's inequality gives $\PP(W_j>\eps h)\le B/(\eps R)$.
On $\{W_j\le\eps h\}$ we have $\tfrac12\log(1+W_j/h)\le\eps/2$.
By uniform continuity on the logarithmic scale we may therefore
replace $\ell(W_j+h)$ by $\ell(h)$ with arbitrarily small error
by choosing $\eps$ small and $R$ large.

Now $h=e^{2(u+\log v)}$. For $v$ in a fixed compact subinterval
of $(0,\infty)$, shifting the interval in \eqref{eq:logmean} by
$\log v$ changes the mean by at most
$2\|\ell\|_\infty|\log v|/l_j$. By \eqref{eq:concentration} we
can discard both tails of $v$ under $\PP^*$ with arbitrarily small
error at interior times of $J$. Using bounded convergence in $\xi$
again, we obtain $\EE[Z_j\ell(W_j)]\to k'D_b$. By the common bound
$C(1+|s|^p+B)$ from \eqref{eq:asymp} and the locally uniform limit
in \sect{sec:limits}(i), we conclude that
\begin{equation}\label{eq:timed}
          \theta F\Ra\theta\big(H(q,B-D_b,s)+k'D_b\big).
\end{equation}

\parthead{Step 3. Choosing the space-time set}
For each summand of $B$ with weight $b$ we approximate
$\one_{\Qo\setminus E}(t,q_t(z))$ in $L^1(b(z)\dd t\dd z)$
by $\sum_\nu\one_{I_\nu}(t)g_\nu(z)$ on a finite time partition,
where the $g_\nu$ are smooth with $0\le g_\nu\le1$. We first
approximate by continuous functions, subdivide in time and then
smooth in $z$. For each subset $S_0$ of the indices we split
off a copy of the family with weight and time set
\[
 b_{S_0}=b\prod_{\nu\in S_0}g_\nu\prod_{\nu\notin S_0}(1-g_\nu),
                 \qquad J_{S_0}=\bigcup_{\nu\in S_0}\overline I_\nu .
\]
The weights sum exactly to $b$, preserving $B$. On the interior
of $I_\nu$ the weights counted in $D_b$ sum to $b g_\nu$. Since
$\Pi$ is contractive in $L^1$, we thus obtain a sequence of finite
splittings with $D_b\to B\one_{\Qo\setminus E}$ in $L^1(\Qo)$.
We apply \eqref{eq:timed} for each splitting and take an almost
everywhere convergent subsequence. By continuity and
\eqref{eq:asymp} we can pass to the locally uniform limit in
\sect{sec:limits}(i). Where $B-D_b$ tends to zero we use
$H(q,0,s)=F(q,s)$, giving the second line of \eqref{eq:allocated}.
\end{proof}

\subsection{The first coefficient}
We next verify \eqref{eq:asymp}--\eqref{eq:logmean} for a Gaussian
average. We will also need estimates for other densities in
\sect{sec:stopping}.

For $a\ge0$ the integral of $e^{-2u}g_\pm(e^u)$ over $[a,a+1]$
is at most $e^{-3a}I_f(e^{a+1})$, uniformly bounded by
\eqref{eq:boundedmass}. Starting with $b_j=l_j=j$, we choose a
common subsequence such that
\begin{equation}\label{eq:cpm}
 c_\pm=\lim_j\frac1{l_j}\int_{b_j}^{b_j+l_j}
                        e^{-2u}g_\pm(e^u)\dd u\in[0,\infty).
\end{equation}

\begin{lemma}\label{lem:log}
Let $Z$ have a continuously differentiable density $\rho_Z$ with
$|\rho_Z(y)|+|\rho_Z'(y)|\le C e^{-c y^2}$. Define
$\ell_Z(v)=v^{-1}\EE f(\sqrt v\,Z)$ for $v\ge1$ and extend it
constantly to $0\le v<1$. Then $\ell_Z$ is bounded,
$u\mapsto\ell_Z(e^{2u})$ is Lipschitz and
\begin{equation}\label{eq:logZ}
 \lim_j\frac1{l_j}\int_{b_j}^{b_j+l_j}\ell_Z(e^{2u})\dd u
                  =c_+\EE Z_+^2-c_-\EE Z_-^2 .
\end{equation}
\end{lemma}

\begin{proof}
For $v\ge1$ a change of variables gives
$\ell_Z(v)=v^{-3/2}\int_\R f(x)\rho_Z(x/\sqrt v)\dd x$.
Differentiation in $u=\frac12\log v$ replaces $\rho_Z(y)$ by
$-3\rho_Z(y)-y\rho_Z'(y)$. For either kernel we split into
unit bands of $|x|/\sqrt v$. By \eqref{eq:boundedmass}, with a
possibly smaller $c'>0$,
\begin{equation}\label{eq:bands}
 v^{-3/2}\int_\R |f(x)| e^{-c' x^2/v}\dd x
 \le v^{-3/2}\sum_{j=0}^\infty e^{-c' j^2} I_f((j+1)\sqrt v)
 \le C\sum_{j=0}^\infty e^{-c' j^2}(j+1)^3 .
\end{equation}
This proves boundedness of $\ell_Z$ and the Lipschitz bound in $u$.

For fixed $y\ne0$, put $u'=u+\log|y|$. Then
$e^{-2u}f(e^u y)=y^2\sgn(y)e^{-2u'}g_{\sgn(y)}(e^{u'})$,
with the subscript indicating the sign of $y$.
On the nonnegative logarithmic axis the shift of the interval in
\eqref{eq:cpm} costs at most $C y^2(1+|\log|y||)$ before division
by $l_j$, by the unit interval bound. The part with $u'<0$ has
absolute integral at most $C|y|e^{-b_j}$ since $|f(x)|\le C|x|$ for
$|x|\le1$. Both bounds are integrable for the law of $Z$. Taking
expectations and dividing by $l_j$ proves \eqref{eq:logZ}.
\end{proof}

For a standard Gaussian the two half-line second moments coincide.
We can now identify the coefficient outside the averaging set.

\begin{corollary}\label{cor:firstk}
Under \eqref{eq:boundedmass} and \sepcond,
$\mathcal P((c_+-c_-)/2)$ holds.
\end{corollary}

\begin{proof}
We apply \lem{lem:allocate} to $H(q,v,s)=\EE F(q,s+\sqrt v\,G)$.
By \cor{cor:gaussian} we have \eqref{eq:Hstart}, and
\eqref{eq:Hbounds} follows from \eqref{eq:growth} and Gaussian
moments. If $v\ge1+|s|^2$, the translated density in the scaled
variable has center in $[-1,1]$, so \eqref{eq:bands} gives
$|H|\le C(1+v)$. Otherwise the original growth gives
$|H|\le C(1+|s|^p)$. On compact state intervals, shifting the
Gaussian in \eqref{eq:bands} by $s/\sqrt v$ changes
$v^{-1}\EE f(s+\sqrt v\,G)$ by $O(v^{-1/2})$ by the Gaussian
derivative bound. The bounded perturbation contributes $O(v^{-1})$.
Thus \eqref{eq:asymp} holds with $\ell_G$. Finally,
$\EE G_+^2=\EE G_-^2=1/2$, so \eqref{eq:logZ} gives
$k'=(c_+-c_-)/2$.
\end{proof}

\section{Removing the extra term and replacing the graph by chords}\label{sec:stopping}

The coefficient $k=(c_+-c_-)/2$ in \cor{cor:firstk} need not
vanish. To obtain $k=0$ in \eqref{eq:properties}, we let a scalar
martingale move by Gaussian increments with probability depending
on its current value. This changes the balance of its half-line
second moments while preserving its mean. Once $\mathcal P(0)$
holds, a different stopping rule gives linear interpolation of
the reaction on any finite interval.

\subsection{Finite compositions}
Let $\mathcal A=\{k\in\R:\mathcal P(k)\text{ holds}\}$, which is
nonempty by \cor{cor:firstk}. For $k\in\mathcal A$, combining
\eqref{eq:properties} with \eqref{eq:choice} gives
$\theta F\Ra\theta T_{B,\psi}F$, where
\begin{equation}\label{eq:move}
 T_{B,\psi}F(q,s)=
 \psi(q,s)\EE F(q,s+\sqrt B\,G)
         +(1-\psi(q,s))(F(q,s)+kB).
\end{equation}
Here $B$ is a finite projection and $\psi(q,s)\in[0,1]$ is
measurable in $q$ and uniformly Lipschitz in $s$. Initially we
require common compact support in $s$. Then $T_{B,\psi}F-f$ is
uniformly bounded and Lipschitz in $s$, since $B$ is bounded and
the Gaussian average has uniform local Lipschitz bounds. Hence
we can repeat the operation.

Write $T_i$ for \eqref{eq:move} with $B_i,\psi_i$ and
$k_i\in\mathcal A$. To evaluate $T_1\cdots T_m F$ at fixed $q$
we start at $s$. At step $i$ we move by $\sqrt{B_i}\,G_i$ with
probability $\psi_i$ evaluated at the current state. Otherwise we
stay and add $k_i B_i$ to the accumulated amount. By successive
conditioning, the composition equals the expected value of
$F(q,\cdot)$ at the final state plus the expected accumulated amount.
We apply the transfers to functions in reverse order, starting
with $T_m$. All use the same interval $I$.

For probabilities without compact state support, we multiply
each $\psi_i$ by a smooth cutoff equal to one on $[-R,R]$ and
let $R\to\infty$. We couple the two processes using the same
Gaussian and uniform variables until they first disagree. All
positions are bounded by $|s|+\sum_i\|\sqrt{B_i}\|_\infty |G_i|$,
and all accumulated amounts in absolute value by
$\sum_i|k_i|\|B_i\|_\infty$. For fixed $m,B_i$ this gives locally
uniform convergence in $s$ of the expectations and a common bound
$C(1+|s|^p)$. Hence the locally uniform limit in \sect{sec:limits}(i)
applies whenever the resulting reaction is admissible.

The set $\mathcal A$ is closed by the same limit for each fixed
$F,B,E$. It is also convex. Indeed, for $k_1,k_2\in\mathcal A$
and a constant $\lambda\in[0,1]$ we use the two-step composition
with variances $\lambda B$ and $(1-\lambda)B$ and both probabilities
equal to $\one_E$. On $E$ the Gaussian variances add to $B$.
On $\Qo\setminus E$ the total addition is
$(\lambda k_1+(1-\lambda)k_2)B$.

\subsection{An iteration of the coefficient}
We now vary the coefficient while keeping the prescribed Gaussian
average. Recall the fixed constants $c_\pm$ in \eqref{eq:cpm}.

\begin{proposition}\label{prop:zero}
Under \eqref{eq:boundedmass} and \sepcond,
$[-c_-,c_+]\subset\mathcal A$. In particular $\mathcal P(0)$ holds.
\end{proposition}

\begin{proof}
We first construct a finite process starting at zero whose terminal
value $Z$ has arbitrarily small ratio $\EE Z_+^2/\EE Z^2$. We
implement it at large variances in \lem{lem:allocate} while leaving
the prescribed Gaussian average at small variances unchanged.

\parthead{Step 1. The scalar process}
Fix $0<\delta<1/4$ and a large $R$. Choose a smooth
$0\le\psi\le1$ supported in $(-2R,\delta)$ and equal to one on
$[-R,\delta/2]$. Let $U_i$ be uniform on $[0,1]$ and $G_i$
standard Gaussian, all independent. Define
\[
 X_0=x,\qquad
 X_i=X_{i-1}+m^{-1/2}G_i\one_{\{U_i\le\psi(X_{i-1})\}},
                   \qquad i=1,\ldots,m.
\]
Write $\EE_x$ for expectation from $x$, let $Z=X_m$ for $x=0$ and put
\begin{equation}\label{eq:momgate}
 D_*=\EE Z^2=m^{-1}\sum_{i=1}^m\EE_0\psi(X_{i-1})\le1,\qquad
 A_*=\EE Z_+^2 .
\end{equation}
The identity for $D_*$ follows from orthogonality of the martingale
increments. We can choose $R$ and then $m$ so that
\begin{equation}\label{eq:gatebounds}
                 D_*\ge c\delta,\qquad A_*\le4\delta^2
\end{equation}
for an absolute $c>0$. Indeed, for the unstopped walk
$S_i=m^{-1/2}\sum_{j\le i}G_j$ the probability of reaching
$[a,\infty)$ by step $m$, for $a>0$, is at most $2\PP(G\ge a)$.
After the first crossing, the remaining sum is conditionally
symmetric, so the conditional probability of ending at or above
$a$ is at least $1/2$. Applying the same bound to $-S_i$, we see
that the probability of staying in $[-R,\delta/2]$ is at least
$\PP(|G|<\delta/2)-2\PP(G\ge R)\ge c\delta$ for large $R$.
On this event all steps move, giving the lower bound by
\eqref{eq:momgate}.

A position at or above $\delta$ stays fixed, so
$Z_+\le\delta+m^{-1/2}\max_{i\le m}|G_i|$. By fourth moments,
$m^{-1}\EE\max_i |G_i|^2\le
(m^{-2}\sum_{i=1}^m\EE G_i^4)^{1/2}=\sqrt{3/m}$.
The $L^2$ triangle inequality therefore gives $A_*\le4\delta^2$
for sufficiently large $m$.

\parthead{Step 2. An average for every finite projection}
Fix $k\in\mathcal A$. For prescribed $F,B$ as in \defn{def:choice}
choose $v_0>1+\|B\|_\infty$ and a continuous cutoff
$\beta:[0,\infty)\to[0,1]$ equal to zero on $[0,v_0]$ and one on
$[2v_0,\infty)$. For any finite projection $W$ we use $m$ steps of
\eqref{eq:move} with variance $W/m$, coefficient $k$ and common
move probability
\[
 p_v(s)=1-\beta(v)+\beta(v)\psi(s/\sqrt v),\qquad v=W(q),
                    \qquad p_0(s)=1.
\]
Denote the average by $H(q,v,s)$, including the additions $kv/m$
for steps without movement. For $v\le v_0$ every step moves and
$H(q,v,s)=\EE F(q,s+\sqrt v\,G)$. For $v\ge2v_0$ it is
\begin{equation}\label{eq:largegate}
 \EE_x F(q,\sqrt v\,X_m)+
       kv\left(1-m^{-1}\sum_{i=1}^m\EE_x\psi(X_{i-1})\right),
                                      \qquad x=s/\sqrt v .
\end{equation}

We check the hypotheses of \lem{lem:allocate}. By dominated
convergence the finite composition is continuous in $(v,s)$,
with bound $C(1+|s|^p+v^{p/2})$. For the Lipschitz bound in
\eqref{eq:Hbounds}, consider one step. If the inner function
satisfies the second line of \eqref{eq:Hbounds}, averaging its
translates preserves this bound with a possibly larger power
of $1+v$, by Gaussian moments. Differentiation of $p_v(s)$ adds
a term involving a bounded derivative supported where $v\ge v_0$
and $|s|\le 2R\sqrt v$. There the growth bound is polynomial in
$1+v$. By local Lipschitz continuity the derivative bound holds
almost everywhere in $s$ and integrates to the difference estimate.
Induction gives \eqref{eq:Hbounds} for some fixed integer $d$.
For fixed $W$ the result is admissible, so the cutoff argument
for \eqref{eq:move} gives \eqref{eq:Hstart} for every $W$.

For bounded $v$ or $|s|\ge\sqrt v$, the growth estimate already
gives the bound in \eqref{eq:asymp}. For $v\ge2v_0$ and $|x|\le1$,
we split the first term of \eqref{eq:largegate} according to the
first step that moves. The event of no move contributes at most
$|F(q,s)|$ to this term. Immediately after a first move the scaled
position has a Gaussian density centered at $x\in[-1,1]$, times
a weight at most one. Each later step transforms a density $d_0$ by
\begin{equation}\label{eq:kernel}
 d_0\longmapsto(1-\psi)d_0+\varphi_{1/m}*(\psi d_0),
\end{equation}
where $\varphi_{1/m}$ is the centered Gaussian density of variance
$1/m$. Since $\psi$ is smooth and compactly supported, after finitely
many steps the density and its first derivative still have Gaussian
upper bounds. Summing over first moves and using \eqref{eq:bands}
bounds the continuous contribution by $C(1+v)$. The accumulated
amount is bounded by $|k|v$. This proves the first part of
\eqref{eq:asymp}.

For $s$ in a fixed compact interval and sufficiently large $v$,
$\psi(s/\sqrt v)=1$, so the first move is certain. Replacing $x$
by zero in its density changes it by at most $C|x|e^{-c y^2}$ at
$y$. Each operation \eqref{eq:kernel} preserves such a bound with
new constants. Thus the expectations of the subsequent move
probabilities change by $O(|x|)$ as well. Using \eqref{eq:bands}
once more, we obtain the second part of \eqref{eq:asymp} with
\[
                 \ell(v)=\ell_Z(v)+k(1-D_*) .
\]
Here $Z$ has a density satisfying \lem{lem:log}, since from zero
the first move is certain. All bounds may depend on $m,R,\delta,v_0$.

\parthead{Step 3. The two limiting coefficients}
Since $B<v_0$, the first line in \eqref{eq:allocated} is the
Gaussian average prescribed in \eqref{eq:properties}. By
\eqref{eq:logZ} and $\EE Z_-^2=D_*-A_*$ we obtain
\begin{equation}\label{eq:affine}
 k\in\mathcal A\ \Longrightarrow\
 (1-D_*)k+(c_++c_-)A_*-c_-D_*\in\mathcal A .
\end{equation}
The map in \eqref{eq:affine} is independent of $F,B,E$, so we may
iterate it with the same parameters. Its slope $1-D_*$ lies in
$[0,1)$ by \eqref{eq:gatebounds}. By closedness the fixed point
$-c_-+(c_++c_-)A_*/D_*$ lies in $\mathcal A$. Since
$A_*/D_*\le (4/c)\delta$ by \eqref{eq:gatebounds}, letting
$\delta\downarrow0$ gives $-c_-\in\mathcal A$. Replacing $\psi(s)$
by $\psi(-s)$ preserves $D_*$ and replaces $A_*$ by $D_*-A_*$.
The same argument gives $c_+\in\mathcal A$. Convexity now yields
$[-c_-,c_+]\subset\mathcal A$.
\end{proof}

\subsection{Linear interpolation on a measurable set}
With $k=0$ we can stop a scalar martingale without an additive
term. For $a<b$ let $L_{a,b}F(q,\cdot)$ agree with $F(q,\cdot)$
outside $[a,b]$ and interpolate linearly between $F(q,a)$ and
$F(q,b)$ inside.

\begin{lemma}\label{lem:chord}
For $F$ in \eqref{eq:perturb} and any measurable $E\subset\Qm\cap\Qo$,
\[
 \theta F\Ra \theta\big(\one_E L_{a,b}F+(1-\one_E)F\big).
\]
The new scalar reaction before multiplication by $\theta$ again
has the form \eqref{eq:perturb}.
\end{lemma}

\begin{proof}
First suppose a finite projection $B$ is positive almost everywhere
on $E$. Choose smooth $0\le\psi_n\le1$ supported in $[a,b]$ and
equal to one on $[a+\eps_n,b-\eps_n]$ with $\eps_n\downarrow0$.
By \prop{prop:zero} we can use $n^2$ steps of \eqref{eq:move}
with variance $B/n$, probability $\one_E\psi_n$ and $k=0$.
At a fixed $q\in E$ with $v=B(q)>0$, let $Y_i$ be the resulting
martingale starting at $Y_0=s\in[a,b]$. After leaving $[a,b]$
it stays fixed. The overshoot is bounded by
\[
 D_n=\sqrt{v/n}\max_{i\le n^2}|G_i|,\qquad
 \EE D_n^h\le C_h v^{h/2} n^{2-h/2}.
\]
Choosing $h$ large gives convergence to zero in every fixed finite
moment, uniformly for bounded $v$.

Let $Q_0(y)=(y-a)(b-y)$. At each step,
\begin{equation}\label{eq:martstop}
 \begin{gathered}
 \EE Q_0(Y_{i+1})=\EE Q_0(Y_i)-(v/n)\EE\psi_n(Y_i),\\
 Q_0(Y_i)\ge-(b-a)D_n-D_n^2 .
 \end{gathered}
\end{equation}
Summing over $0\le i<n^2$ shows that the average of
$\EE\psi_n(Y_i)$ is at most $C_{a,b,v}/n$. For all $y$,
$Q_0(y)\le(b-a)\eps_n+(b-a)^2\psi_n(y)$. Since $\EE Q_0(Y_i)$
is nonincreasing, its last value has upper limit at most zero,
uniformly in $s\in[a,b]$. By \eqref{eq:martstop} the expected
negative part also tends to zero. Inside $[a,b]$ the distance to
the nearer endpoint is at most $2Q_0(y)/(b-a)$. Outside, it is
bounded on this process by $D_n$. Hence
\[
 \sup_{s\in[a,b]}\EE_s\dist(Y_{n^2},\{a,b\})\longrightarrow0 .
\]
Let $l$ be the affine function agreeing with $F(q,\cdot)$ at $a$
and $b$. By the martingale property $\EE_s l(Y_{n^2})=l(s)$.
The Lipschitz bound on compact intervals and the overshoot moments
give $\EE_s(F(q,Y_{n^2})-l(Y_{n^2}))\to0$ uniformly on $[a,b]$.
For $s\notin[a,b]$ the starting state never moves. The common growth
bound $C(1+|s|^p)$ uses only an upper bound on $v$, so the locally
uniform limit in \sect{sec:limits}(i) proves the assertion in this case.

For arbitrary $E$ let $B_j$ be the sum of the first $j$ projections
in the countable covering list of \sect{sec:visits}. For each fixed
$j$ we interpolate on $E\cap\{B_j>0\}$. These sets increase to $E$
up to a null set. The resulting interpolations have a common growth
bound independent of $j$, so the same locally uniform limit applies
again. The change $L_{a,b}F-F$ is bounded, Lipschitz and supported
in $[a,b]$ as a function of state, since the values agree at the
endpoints. Thus the new reaction retains the form \eqref{eq:perturb}.
\end{proof}

\subsection{Slopes at infinity and the sign of an intercept}
We now send the two chord endpoints to opposite infinities. We
will obtain either a fixed nonnegative potential or one sign of
forcing.

\begin{proposition}\label{prop:bounded}
Under \eqref{eq:boundedmass} and \sepcond, at least one of
\textup{(i)}, \textup{(iii)} of \prop{prop:enough} holds.
\end{proposition}

\begin{proof}
For $R,S>0$ put $\alpha(R)=f(R)/R$ and $\beta(S)=-f(-S)/S$.
Both slopes are nonnegative. We distinguish two cases.

\parthead{Case 1. A common finite limiting slope}
Suppose $\alpha(R_j),\beta(S_j)\to\mu<\infty$ along sequences
$R_j,S_j\to\infty$. On $\Qm\cap\Qo$ we apply \lem{lem:chord}
successively to $[-S_j,0]$ and $[0,R_j]$. The value $f(0)=0$
stays fixed. The resulting reactions converge locally uniformly
in $s$ to $\mu s$ there, with a common growth bound since the
slopes are bounded. Using local controls on $\Qc$ and the locally
uniform limit in \sect{sec:limits}(i) gives (i) of \prop{prop:enough}.

\parthead{Case 2. No common finite limiting slope}
We claim that for suitable $R_j,S_j\to\infty$ the chords
\begin{equation}\label{eq:divchord}
 l_j(s)=
 \frac{R_jS_j}{R_j+S_j}\big(\alpha(R_j)-\beta(S_j)\big)
 +s\,\frac{R_j\alpha(R_j)+S_j\beta(S_j)}{R_j+S_j}
\end{equation}
tend uniformly on each compact state interval to infinity with a
fixed sign $\sigma$. Indeed, if both slopes are bounded at infinity,
choose subsequences tending to distinct finite limits. If $\alpha$
is unbounded at infinity, take $S_j=j$ and $R_j\ge j$ with
$\alpha(R_j)\ge2\beta(j)+1$. The intercept is at least
$j\alpha(R_j)/4$ and the slope at most $\alpha(R_j)$, so
$l_j(s)\to+\infty$ locally uniformly. If we use an unbounded
$\beta$ instead, interchanging the two sides gives the negative sign.

For bounded $h\ge0$ supported in $\Qm$ and $M>1$, choose $j$ so
$[-S_j,R_j]$ contains $[-M,M]$ and
$\sigma(l_j(s)-f(s))\ge1+\|h\|_\infty$ for $|s|\le M$.
Take $\zeta_M\in C_c^\infty(-M,M)$ with $0\le\zeta_M\le1$ and
$\zeta_M=1$ on $[-M+1,M-1]$. By \lem{lem:chord} we can use the
chord on any measurable subset of $\Qm\cap\Qo$ and leave $f$
unchanged elsewhere. We apply \eqref{eq:choice} with probability
\[
        \frac{\zeta_M(s)h(q)}{\sigma(l_j(s)-f(s))}
             \quad (|s|\le M),
\]
extended by zero elsewhere. This gives
$\theta f\Ra\theta(f+\sigma\zeta_M h)$. The new reactions have a
common growth bound independent of the intercepts in
\eqref{eq:divchord}. For fixed bounded $h$ we let $M\to\infty$
by the locally uniform limit in \sect{sec:limits}(i). For arbitrary
nonnegative $h\in N$ supported in $\Qm$ we use bounded truncations
and pass to the strong $N$ limit of additive sources in
\sect{sec:limits}(ii). This gives (iii) of \prop{prop:enough}.
\end{proof}

\section{Excluding a second time of complete refocusing}\label{sec:geometry}

We now verify the separation hypothesis \sepcond\ used in
\prop{prop:density}. A set of exceptional pairs $(t,s)$ of area
zero can project onto an entire interval of first times $t$.
We therefore eliminate $s$ before estimating the exceptional set.

\begin{example}\label{ex:diameter}
In the unit ball start at $(0,0,-1/2)$ in the positive third
coordinate direction. The first collision is at $c=3/2$.
At a time $t<c$ vary the direction by a transverse vector $\eta$,
and put $a=c-t$, $b=s-c>0$. To first order the collision time
does not change and the collision point and normal both vary by
$a\eta$. Differentiating the reflection law gives the new direction
variation $(1-2a)\eta$. Thus the position variation at $s$ is
$[a+b(1-2a)]\eta$. For $0<t<1/6$ it vanishes on the graph
$b=a/(2a-1)\in(3/4,4/5)$, before the next collision. This graph
has area zero and projects onto the entire indicated interval.
The diameter rays themselves have zero phase volume. For a cylindrical
patch with the other principal curvature zero, the other transverse
factor would be $a+b$. At the same focus only the smaller singular
value vanishes.
\end{example}

In Figure~\ref{fig:refocus} the segment on the $t$-axis is the
projection of the exceptional graph. At $t=1/10$ we have $a=7/5$.
The solid line in the right panel gives the first-order factor in
a direction of unit curvature, the dashed line the factor in a flat
direction. At $b=7/9$ the two factors are $0$ and $98/45$.
Thus the angular differential has rank zero on the sphere, where
both directions have unit curvature, and rank one on the cylinder.

\begin{figure}[tbp]
\centering
% Example 13.1. Coordinates below are in mm.
% Left:  X = 288 t, Y = 600 (b-0.74), b = (1.5-t)/(2-2t).
% Right: X = 52 b, Y = 8 + 14 F, with origin shifted 78 mm to the right.
\begin{tikzpicture}[x=1mm,y=1mm,font=\small,
  every node/.style={inner sep=1.4pt},
  axis/.style={-{Stealth[length=1.9mm,width=1.4mm]},line width=.5pt},
  guide/.style={densely dotted,line width=.65pt,draw=black!65},
  curved/.style={draw=waveblue,line width=1.15pt},
  flat/.style={draw=waveorange,dash pattern=on 3.8pt off 2.1pt,line width=1.05pt},
  endpoint/.style={circle,inner sep=0pt,minimum size=4.6pt,
                   draw=waveblue,fill=white,line width=.9pt}]
  \node at (23,49) {Exceptional time pairs};
  \draw[axis] (0,-.7) -- (0,43) node[left=1.1mm] {$b$};
  \draw[axis] (-.7,0) -- (55,0) node[right] {$t$};
  \draw[guide] (0,36) -- (48,36) -- (48,0);
  \draw[guide] (0,{68/3}) -- (28.8,{68/3}) -- (28.8,0);
  \draw[curved] plot[domain=0:1,samples=61,variable=\u]
    ({48*\u},{(72+288*\u)/(12-2*\u)});
  \draw[curved] (0,0) -- (48,0);
  \foreach \xx/\yy in {0/6,48/36,0/0,48/0}
    \node[endpoint] at (\xx,\yy) {};
  \fill[waveblue] (28.8,{68/3}) circle[radius=2.35pt];
  \node[left] at (-.7,6) {$3/4$};
  \node[left] at (-.7,{68/3}) {$7/9$};
  \node[left] at (-.7,36) {$4/5$};
  \node[below] at (0,-.9) {$0$};
  \node[below] at (28.8,-.9) {$1/10$};
  \node[below] at (48,-.9) {$1/6$};
  \begin{scope}[shift={(78,0)}]
    \node at (25,49) {First variations at $t=1/10$};
    \draw[axis] (0,-.8) -- (0,44);
    \draw[axis] (-.8,8) -- (57,8) node[right] {$b$};
    \draw[guide] ({52*7/9},8) -- ({52*7/9},{8+14*98/45});
    \draw[flat] (0,27.6) -- (52,41.6);
    \draw[curved] (0,27.6) -- (52,2.4);
    \fill[waveblue] ({52*7/9},8) circle[radius=2.35pt];
    \fill[waveorange] ({52*7/9},{8+14*98/45})
      ++(-.79,-.79) rectangle ++(1.58,1.58);
    \node[left] at (-.7,8) {$0$};
    \node[left] at (-.7,27.6) {$7/5$};
    \node[below] at ({52*7/9},7.1) {$7/9$};
    \draw (52,7.3) -- (52,8.7);
    \node[above] at (52,9) {$1$};
    \node[above] at (14,33.7) {$a+b$};
    \node at (13.2,13.1) {$a+(1-2a)b$};
  \end{scope}
\end{tikzpicture}
\caption{The projection of the refocusing times and the two transverse factors.}
\label{fig:refocus}
\end{figure}

\subsection{The optical statement used for smooth walls}\label{sec:formal}
For a fixed finite list of transverse contacts, we replace each
wall graph by its real formal Taylor series at the contact point.
At each occurrence we solve for the intersection parameter by the
formal implicit function theorem with the prescribed center.
The unit normal and reflected direction are then well defined as
series. The centers must belong to the same chain, with each
outgoing line at the center serving as the next incoming line.

For one reduction in \cor{cor:general} we use the following
three-dimensional implication of Peng and Wu
\cite[Theorem~D, p.~2, proof on p.~60]{PW}. Let $P_1,\ldots,P_m$
be the successive contact points of such a formal chain, with
incoming and outgoing unit directions $u_{j-1},u_j$ at $P_j$.
Append a fixed Euclidean isometry $g(X)=OX+b_0$ with $O\in O(3)$
and $b_0\in\R^3$. If the composition fixes the oriented input line
as a formal identity in all four local coordinates on oriented
lines, then at the center
\begin{equation}\tag{OA}\label{eq:action}
 \mathfrak A=\sum_{j=1}^m(u_{j-1}-u_j)\cdot P_j-(Ou_m)\cdot b_0=0 .
\end{equation}
The cited conclusion holds for the full formal series. It allows
repeated contacts, signed lengths including zero, and a separate
real formal graph at each occurrence. The graphs need not converge.
The isometry is fixed as the line variables vary. It need not
preserve $\Om$ or have finite order.

The earlier preprint \cite[Theorem~B, pp.~2--3]{PWold} states the corresponding
optical result. We use the later version \cite{PW}, whose Theorem~B
concerns periodic trajectories. For the optical argument,
\cite[Lemma~12.2 and Remark~12.3, pp.~51--52]{PW} requires a
refinement of the field tower over the original base. In
\cite[Lemma~5.2, p.~22]{PWold} a refinement after extension of
scalars sufficed for the hypothesis.

In \prop{prop:poly} we prove \pwp\ for the polynomial case of
\thm{thm:independent} and for concentric spheres. For strictly
convex domains with real analytic boundary we use analytic
continuation in \sect{sec:convex}. Propositions~\ref{prop:acute}
and~\ref{prop:disperse} establish \sepcond\ directly under
\eqref{eq:normals} and \eqref{eq:disperse}, respectively.

\subsection{The bad set in five variables}
A formal identity on oriented lines is much stronger than closure
of a single ray. We show how such an identity arises in the proof
of \sepcond.

\begin{proposition}\label{prop:geom}
Suppose \pwp\ holds for the contact lists of the arcs in our
families, including subarcs and their reversals, with any appended
fixed isometry. Then the families satisfy \sepcond.
\end{proposition}

\begin{proof}
At a noncollision time $t$, equality $\mathcal K_z(s)=\mathcal K_z(t)$
means precisely that the position differential in both angular
variables vanishes at elapsed time $s-t$, by \eqref{eq:Ut}. For
$s<t$ we reverse the initial velocity. We can therefore work
with elapsed time $h>0$ and an interior initial position $x$.
Let $\eta=(\eta_1,\eta_2)$ be local angular coordinates on the
unit sphere, with initial velocity $v=v(\eta)$. We first eliminate
$h$. We then show that a flat zero of the remaining condition
would yield a fixed isometry contradicting \pwp.

\parthead{Step 1. Eliminating the time}
On a fixed regular sequence let $q(h,x,\eta)$ be the final
position and $V(x,\eta)$ the unit velocity on the final segment,
which we extend smoothly across its endpoints. By \eqref{eq:oneform}
at unit momentum,
\begin{equation}\label{eq:canonical}
              V\cdot d_{x,\eta}q=v\cdot dx,\qquad q_h=V.
\end{equation}
We seek solutions of the $3\times2$ matrix equation $q_\eta=0$
at fixed $h$. At any such point $V_\eta$ has rank two. Otherwise
the differential of the fixed-time phase map would have a nonzero
kernel, contrary to local invertibility. Since $\partial_h q_\eta
=V_\eta$, the implicit function theorem lets us solve one scalar
component of $q_\eta=0$ for $h=\tau(x,\eta)$ locally. This leaves
the condition
\begin{equation}\label{eq:bad}
                B(x,\eta)=q_\eta(\tau(x,\eta),x,\eta)=0 .
\end{equation}
We differentiate $q$ in $\eta$ before substituting $h=\tau(x,\eta)$.
If the final time is a collision, \eqref{eq:reflectdiff} gives the
same zero condition on either side, so we can use either extension.
Without reflections $q_\eta=h v_\eta$ has rank two. By second
countability we can take countably many contact charts and charts
for the implicit solution.

\parthead{Step 2. A flat zero gives a fixed motion}
Suppose every partial derivative of every entry of $B$ vanishes
at an actual bad point $(x_*,\eta_*)$. We work in the ring of
real formal power series in $(x,\eta)$ centered there and put
$Q'=q(\tau(x,\eta),x,\eta)$. By \eqref{eq:canonical}--\eqref{eq:bad},
\begin{equation}\label{eq:Qprime}
 Q'_{\eta_i}=V\tau_{\eta_i},\qquad (D_xQ')^T V=v+\nabla_x\tau .
\end{equation}
Commuting the two angular derivatives gives
$V_{\eta_1}\tau_{\eta_2}=V_{\eta_2}\tau_{\eta_1}$.
Since $V_\eta$ has rank two at $(x_*,\eta_*)$, some $2\times2$
minor has nonzero constant term and is invertible in the formal
ring. Thus $\tau_{\eta_1}=\tau_{\eta_2}=0$ and both $\tau$ and
$Q'$ are independent of $\eta$. This is where the two independent
angular variables enter.

Let $M=D_xQ'$ and $c_1=\nabla_x\tau$. If the constant term of $M$
had a nonzero null vector $e$, then by the second identity in
\eqref{eq:Qprime} at $x=x_*$, $e\cdot v$ would be constant as
a formal series in $\eta$. In rational stereographic coordinates
with denominator nonzero at $v_*=v(\eta_*)$, clearing denominators
would give a polynomial identity and hence an identity on the
whole sphere. This is impossible. Thus $M$ is invertible. From
$|V|=1$ we obtain
\[
               (v+c_1)^T M^{-1}M^{-T}(v+c_1)=1 .
\]
For each spatial coefficient the same stereographic argument gives
an identity on the sphere. Comparing $v$ with $-v$ and using
invertibility gives $c_1=0$. Evaluating at coordinate vectors and
normalized sums of two coordinate vectors gives
$M^{-1}M^{-T}=I_3$, or equivalently $M^TM=I_3$. Differentiating
this last identity shows that
$D_{ijk}=\partial_{ij}Q'\cdot\partial_kQ'$ is symmetric in $i,j$
and skew in $j,k$. Indeed
\[
 D_{ijk}=D_{jik}=-D_{jki}=-D_{kji}=D_{kij}=D_{ikj}=-D_{ijk}.
\]
Hence $D_{ijk}=0$. Since the columns of $M$ form a basis,
$\partial_{ij}Q'=0$ for all $i,j$. Consequently, for constants
$R\in O(3)$, $a_0\in\R^3$ and $h_*>0$,
\begin{equation}\label{eq:motion}
             Q'=Rx+a_0,\qquad V=Rv,\qquad \tau=h_* .
\end{equation}
These are identities of formal series at $(x_*,\eta_*)$.

\parthead{Step 3. All four oriented line parameters}
We restrict $x$ to the plane through $x_*$ perpendicular to $v_*$.
For any point $y$ on a nearby oriented line its intersection with
the plane is
\[
          y+v\,\frac{v_*\cdot(x_*-y)}{v_*\cdot v}.
\]
The denominator has constant term one. Thus the two plane
coordinates and two angular coordinates are independent formal
coordinates on oriented lines. At each contact the derivative of
the implicit equation with respect to the impact time is the
nonzero normal velocity up to a nonzero factor. By uniqueness of
the formal implicit solution, successive substitutions in the
Taylor series of the wall graphs give exactly the Taylor series
of the actual branch. The centers are the actual contacts.

By \eqref{eq:motion} the last line passes through $Rx+a_0$ with
direction $Rv$. Thus appending the single fixed isometry
$g(X)=R^T X-R^Ta_0$ gives the formal identity on oriented lines
in all four variables. At the center write $u_0=v$, $u_m=V$.
Summing the scalar products of each segment displacement with
its unit direction, we find
\begin{equation}\label{eq:actiontime}
 \begin{aligned}
 h_*&=\sum_{j=1}^m (u_{j-1}-u_j)\cdot P_j+ V\cdot Q'-v\cdot x\\
    &=\sum_{j=1}^m (u_{j-1}-u_j)\cdot P_j+v\cdot R^Ta_0
       =\mathfrak A .
 \end{aligned}
\end{equation}
This includes a final segment of zero length. The closing term
in \pwp\ is $-(R^TV)\cdot(-R^Ta_0)=v\cdot R^Ta_0$. Thus
\eqref{eq:actiontime} contradicts \pwp\ since $h_*>0$.

\parthead{Step 4. A null exceptional set}
By Step~3 no actual bad point is a flat zero. At each such point
some entry of $B$ has a first nonzero partial derivative of finite
positive order $j$. Some derivative $d$ of that entry of order
$j-1$ then satisfies $d=0$ and $\nabla d\ne0$ there. The regular
parts of these level sets, over the countably many contact charts,
implicit charts, entries and multi-indices, form a countable union
of smooth hypersurfaces in the five variables $(x,\eta)$. They cover
all initial positions and directions admitting \emph{any} later
time of complete refocusing, since we eliminated $h$ in Step~1.

Taking the product with the momentum length preserves nullity.
Time reversal handles earlier times. At each fixed $t$ the preimage
of this measurable null cover under $\Phi_t$ is null on the regular
interior branches by volume preservation. Collision times $t$ lie
on finitely many graphs per family. Fubini's theorem now gives
\sepcond, including the quantifier over every second time.
\end{proof}

\section{Two verifications on smooth domains}\label{sec:smooth}

We can also verify \sepcond\ by varying an oriented line or the
wall itself. For a strictly convex analytic boundary we follow the
line all the way to tangency. For smooth boundaries in a normal
graph chart we vary the first two derivatives at just one contact.
This second argument gives a residual set of domains.

\subsection{Strictly convex domains with real analytic boundary}\label{sec:convex}
Suppose a component is strictly convex with real analytic boundary.
The set of oriented lines meeting its interior is open and connected
in line space. Indeed, it is the image of the product of the
component and the unit sphere under
$(x,v)\mapsto(v,x-(x\cdot v)v)$. By strict convexity every such
line meets the boundary transversely at its forward exit. By the
analytic implicit function theorem, reflection there defines a
real analytic map $\mathcal B$ of this open set to itself. Thus
every positive iterate is analytic on the same connected set.

If a fixed motion $g(X)=OX+b_0$ after $m$ such reflections induces
the formal identity at one line, then $g\mathcal B^m$ is the
identity throughout the open set by analytic continuation. The
action in \eqref{eq:action} is constant there. In its differential
the terms containing $dP_j$ vanish since $u_{j-1}-u_j$ is normal
to the boundary. For $0<j<m$ the terms with $du_j$ vanish since
$P_{j+1}-P_j$ is parallel to $u_j$ and $|u_j|=1$. What remains is
\[
           P_1\cdot du_0-g(P_m)\cdot d(Ou_m)=0
\]
since $Ou_m=u_0$ and $g(P_m)$ lies on the line through $P_1$
in direction $u_0$.

To evaluate the constant, we approach any oriented tangent line
by interior lines. By compactness and strict convexity their
forward exits tend to the point of tangency. The limiting direction
is tangent there, so the reflected lines have the same limit. By
induction this holds after any fixed number of reflections. Hence
$g$ fixes every oriented tangent line. Every unit direction is
parallel to such a line, as one sees by taking a supporting plane
with perpendicular normal. Thus $O=I_3$ and the translation $b_0$,
parallel to every direction, is zero. Each summand of the action
tends to zero at tangency. This proves \pwp\ for all actual chains
required in \prop{prop:geom}, also in reverse time.

\subsection{Variation of the last contact}
We now vary a smooth boundary within a fixed topology. Let $\Sigma$
be the boundary of a reference domain with outward unit normal
$\nu_0$. We choose an open neighborhood $\mathcal O$ of zero in
$C^\infty(\Sigma)$ small enough that
\begin{equation}\label{eq:graphs}
             X_\varphi(Y)=Y+\varphi(Y)\nu_0(Y),\qquad Y\in\Sigma ,
\end{equation}
parametrizes the boundary of a domain $\Om_\varphi$ for each
$\varphi\in\mathcal O$. We take the interior by deforming the
reference domain in a tubular neighborhood, and require that the
new and old outward normals have positive scalar product at
corresponding points. The topology here is that of uniform
convergence of derivatives of every order.

\begin{proposition}\label{prop:residual}
There is a countable intersection of open dense subsets of
$\mathcal O$ such that on every domain in the intersection, almost
every interior point and direction has no later time of complete
refocusing on any regular arc. In particular \sepcond\ holds for
all regular families on that domain.
\end{proposition}

\begin{proof}
To vary the last contact without disturbing the earlier ones we
first exclude repeated contacts. For each finite number of contacts
we use finite-dimensional polynomial perturbations and then express
the required measure statement by countably many open conditions.

\parthead{Step 1. Independent changes of the wall}
For $m\ge1$ let $\mathcal R_m$ be the open set of triples
$(\varphi,x,v)\in\mathcal O\times\R^3\times\mathbb S^2$ for which
$x\in\Om_\varphi$ and the first $m$ contacts are transverse, with
distinct contact points $P_1,\ldots,P_m$ and no other contact
through the $m$th hit. By the successive implicit functions for the
impact times, these data and their angular derivatives are continuous
on $\mathcal R_m$ and smooth on finite-dimensional slices.

Let $V_m$ be the restrictions to $\Sigma$ of real polynomials in
three variables of degree at most $3(m-1)+2$. At $m$ distinct
base points $Y_i=X_\varphi^{-1}(P_i)$ we can prescribe values
and first and second tangential derivatives independently.
Indeed, for a fixed $i$ take a product of cubes of affine functions,
one vanishing at each $Y_j$ for $j\ne i$ and nonzero at $Y_i$.
This product is invertible to second order at $Y_i$ and vanishes
through order two at the other points. We multiply by a quadratic
in two affine coordinates that restrict to local coordinates at
$Y_i$, then sum over $i$.

A variation $\dot\varphi\in V_m$ with zero values at all $Y_i$
and zero first derivatives at $Y_1,\ldots,Y_{m-1}$ leaves the path
through $P_m$ fixed for small parameter values. Transversality and
openness exclude an intervening hit. By varying the first derivatives
at $Y_m$ we can vary the unit normal $n$ at $P_m$ in both tangent
directions. Indeed, differentiating $n\cdot\partial_i X_\varphi=0$ gives
$\dot n\cdot\partial_i X_\varphi=-(n\cdot\nu_0)\partial_i\dot\varphi$.
If we fix the first derivatives at $Y_m$ too, we can vary the
symmetric form of $S=D_{\tan}n$ arbitrarily. In coordinates
$\partial_i n\cdot\partial_j X_\varphi=-n\cdot\partial_{ij}X_\varphi$,
so the variation of the form is
$-(n\cdot\nu_0)\partial_{ij}\dot\varphi$. We can keep all earlier
second derivatives fixed in this variation.

\parthead{Step 2. Two exceptional sets on a slice}
Fix any base graph $\varphi$ and consider $\varphi+u$ with $u\in V_m$
and $\varphi+u\in\mathcal O$. We restrict all sets in this step
to $\mathcal R_m$. Write $w$ for the incoming unit velocity at $P_m$,
$c=w\cdot n>0$ and $O=I_3-2nn^T$. A first repetition at the next
hit requires
\[
              Ow=\frac{P_i-P_m}{|P_i-P_m|}\quad(i<m).
\]
For fixed incoming data the variation of $Ow$ is
$-2(c\dot n+n(w\cdot\dot n))$. Its tangential projection is
$-2c\dot n$, so the variation has rank two. By Step~1 we can vary
$\dot n$ in both directions with the right-hand side fixed. Thus
each equality defines a submanifold of codimension two in $(u,x,v)$.

For refocusing after $P_m$, let $B$ and $D$ be the derivatives
with respect to the initial angles of the position and unit velocity
just before $P_m$, evaluated at the fixed reference time of that hit.
Both have range in $w^\perp$, and the stacked matrix has rank two.
Using $O$ to express the outgoing variations in the incoming frame,
we obtain the angular position derivative at time $b>0$ after
the hit on the extended outgoing segment,
\begin{equation}\label{eq:lastvar}
 B+b(D-2cT^* S T B),\qquad T e=e-w(n\cdot e)/c,\quad e\in w^\perp .
\end{equation}
Indeed the variation of the hit is $T B$ and the fixed-time
position variation after reflection is $OB$ by \eqref{eq:reflectdiff}.
Differentiating the velocity as in Step~2 of the proof of
\prop{prop:acute} gives \eqref{eq:lastvar}. The adjoint is for the Euclidean metrics
on the transverse and tangent planes.

At a zero of \eqref{eq:lastvar}, $Be=0$ implies $De=0$, hence
$e=0$ by the rank of the stacked matrix. Thus $B$ is invertible.
Keeping the earlier jets through order two and the last jet through
order one fixed, we obtain the variation $-2bc T^*\dot S T B$.
It has rank three as a map from symmetric forms $\dot S$ to
$2\times2$ matrices. The distance $b$ is a free variable. Taking
three independent components in local frames, we see that the zero
set is locally contained in a smooth submanifold of codimension
three in $(u,x,v,b)$. Its projection to $(u,x,v)$ has measure zero,
since a smooth map from a lower dimensional chart has null image
and we need only countably many charts. A focus at a collision is
included by taking the preceding segment up to its endpoint.
Before the first hit the free angular derivative has rank two at
positive time.

By Fubini, for almost every $u$ in the slice both exceptional
sets are null in $(x,v)$, including the projection over \emph{all}
$b>0$. This holds in every neighborhood of $u=0$.

\parthead{Step 3. Passage to the space of graphs}
Fix a compatible product metric on $\mathcal O\times\R^3\times\mathbb S^2$.
For positive integers $m,j$ we restrict $(\varphi,x,v)$ to distance
at least $1/j$ from the complement of $\mathcal R_m$, with $|x|\le j$.
In \eqref{eq:lastvar} we take $1/j\le b\le j$. On this restriction
both exceptional conditions in Step~2 define closed sets, even
after projecting out $b$ by compactness of $[1/j,j]$. Their union
has a closed fiber in the compact set $\{|x|\le j\}\times\mathbb S^2$.
The fiber volume is upper semicontinuous in $\varphi$ by the reverse
Fatou inequality applied to its indicators. Thus the condition that
this volume be less than $1/k$ is open, and it is dense by Step~2.

By the Baire theorem the intersection over positive integers $m,j,k$
is dense in $\mathcal O$. Each first repetition occurs after a finite
sequence of distinct contacts. The tests in \eqref{eq:lastvar}
cover all remaining regular arcs. This proves the almost everywhere
assertion. Reversing $v$ gives the past, and the fixed-time change
of variables in \eqref{eq:oneform} gives \sepcond\ as in Step~4 of
the proof of \prop{prop:geom}.
\end{proof}

\section{The uniform time, examples and limits of the argument}\label{sec:conclusion}

The table summarizes the alternatives of \prop{prop:enough}
obtained for each class of reactions. When $M_f$ is unbounded on
$[1,\infty)$, we take the limiting coefficients $\kappa_\pm$
along a common subsequence in \lem{lem:power}. Every row uses the
regular covering \eqref{eq:cover}.

\begin{center}
\begin{tabular}{@{}llll@{}}
\toprule
Reaction & Uses \sepcond & Result & Alternative\\
\midrule
$s^3$ & No & \prop{prop:cubic} & (ii)\\
$M_f$ unbounded, $\kappa_+=\kappa_-$ & No & \prop{prop:equal} & (ii)\\
$M_f$ unbounded, $\kappa_+\ne\kappa_-$ & Yes & \prop{prop:unequal} & (iii)\\
$M_f$ bounded & Yes & \prop{prop:bounded} & (i) or (iii)\\
\bottomrule
\end{tabular}
\end{center}

Figure~\ref{fig:route} shows how we obtain families satisfying
both \eqref{eq:cover} and \sepcond\ under GCC.
The dashed paths are the two conditional arguments in
\cor{cor:general}. Only the paths through \pwp\ invoke the
conclusion of \prop{prop:geom}.

\begin{figure}[tbp]
\centering
% Geometry for the last two rows of the reaction table.
% Theorem letters refer to Peng and Wu [PW2] as used in Corollary 1.3.
\begin{tikzpicture}[x=1mm,y=1mm,font=\small,
    every node/.style={inner sep=1.5pt},
    premise/.style={anchor=west,align=left},
    line/.style={line width=.85pt,-{Stealth[length=2.3mm,width=1.7mm]}},
    direct/.style={line,draw=waveblue},
    conditional/.style={line,draw=waveorange,dash pattern=on 3.6pt off 2pt},
    proof/.style={anchor=west,align=left},
    result/.style={draw=black!65,fill=black!2,rounded corners=2pt,line width=.75pt,
                   align=center,minimum width=25mm,minimum height=26mm}]
  \node[premise] at (0,52) {\eqref{eq:normals} or \eqref{eq:disperse}};
  \node[premise] at (0,42) {Residual set of smooth domains};
  \node[premise] at (0,32) {Strictly convex, analytic boundary};
  \node[premise] at (0,21) {Concentric spheres or\\polynomial condition of \thm{thm:independent}};
  \node[premise] at (0,9) {Peng and Wu, Theorem D};
  \node[premise] at (0,-1) {Peng and Wu, Theorem B};
  \foreach \yy in {52,42,32,21} \draw[direct] (61,\yy) -- (69,\yy);
  \foreach \yy in {9,-1} \draw[conditional] (61,\yy) -- (69,\yy);
  \node[proof] at (70,52) {Props.~\ref{prop:acute} or~\ref{prop:disperse}};
  \node[proof] at (70,42) {Prop.~\ref{prop:residual}};
  \node[proof] at (70,32) {\S\ref{sec:convex} $\to$ \pwp};
  \node[proof] at (70,21) {Prop.~\ref{prop:poly} $\to$ \pwp};
  \node[proof] at (70,9) {\pwp};
  \node[proof] at (70,-1) {\eqref{eq:null} $\to$ Prop.~\ref{prop:periods}};
  \node[result] (end) at (135,26)
    {Families\\satisfying\\\eqref{eq:cover} and \sepcond};
  \draw[direct] (102,52) -- (135,52) -- (end.north);
  \draw[direct] (102,42) -- (116,42) -- (116,36) -- (end.west |- 0,36);
  \draw[waveblue,line width=.85pt] (102,32) -- (105,32) -- (105,21);
  \draw[waveblue,line width=.85pt] (102,21) -- (105,21);
  \draw[waveorange,line width=.85pt,dash pattern=on 3.6pt off 2pt]
    (82,9) -- (105,9) -- (105,21);
  \fill (105,21) circle[radius=1.2pt];
  \draw[line] (105,21) -- node[above=1.1mm,align=center] {Prop.\\\ref{prop:geom}} (end.west |- 0,21);
  \draw[conditional] (102,-1) -- (135,-1) -- (end.south);
\end{tikzpicture}
\caption{Separated families under GCC. The dashed paths use \cite{PW}.}
\label{fig:route}
\end{figure}

\begin{proof}[Proof of \thm{thm:independent}]
Fix $L$ before choosing either endpoint state. Under \balcond,
\lem{lem:power} gives $\kappa_+=\kappa_-=1/2$, so \prop{prop:equal}
gives (ii) of \prop{prop:enough}. This uses only $L>\gc(W)$ and
the regular covering of \sect{sec:rays}.

For the geometric alternatives we first verify \sepcond. On
components satisfying \eqref{eq:normals} or \eqref{eq:disperse}
we obtain \sepcond\ directly from \prop{prop:acute} or
\prop{prop:disperse}, respectively.

On a strictly convex component with real analytic boundary we use
analytic continuation as in \sect{sec:convex}. On a component
with the specified polynomial patches, the Taylor graph at every
transverse collision satisfies \eqref{eq:poly}, including at a
repeated contact. We apply \prop{prop:poly} to the polynomial
patches and also to components bounded by concentric spheres.
In all three cases \pwp\ holds on the required subarcs, so
\prop{prop:geom} gives \sepcond.

If $M_f$ is bounded on $[1,\infty)$, \prop{prop:bounded} gives
(i) or (iii). Otherwise take one common subsequence in
\lem{lem:power}. Equal coefficients give (ii) by \prop{prop:equal},
and unequal coefficients give (iii) by \prop{prop:unequal}.
In (iii) we use \eqref{eq:time} for $\theta=1$ and \app{app:bridge}
for nonzero compactly supported $\theta$. For $\theta=0$ we take
$H_+=0$. These choices of length are independent of $f$ and of
both endpoint states.

In all cases \eqref{eq:approach} uses a single interval $[0,3L]$.
The local contraction in \eqref{eq:fixedpoint} then brings the
wave exactly to rest at $4L$. For $Z_T=(w_0,w_1)$ we reverse the
connection from $(w_0,-w_1)$ to rest and obtain \eqref{eq:goal}
at $T=8L$. This works for every admissible $L$, with the same $L$
on all connected components.
\end{proof}

\begin{proof}[Proof of \thm{thm:residual}]
Take the countable intersection of open dense sets given by
\prop{prop:residual}. For every domain in this intersection and
every GCC region the regular families of \sect{sec:rays} satisfy
\sepcond. We apply the proof of \thm{thm:independent} on that
fixed domain and region. No limit of controls on varying domains
is needed.
\end{proof}

\begin{proof}[Proof of \cor{cor:general}]
Under \cite[Theorem~D]{PW} we have \pwp\ for each Taylor chain
in \prop{prop:geom}. There we verified the four independent line
variables, transverse substitutions, fixed isometry and action
in \eqref{eq:actiontime}, obtaining \sepcond.

Alternatively, under \cite[Theorem~B]{PW} we have \eqref{eq:null}
for the auxiliary smooth domains used in \app{app:periods}.
By \prop{prop:periods} we can then choose families satisfying both
\eqref{eq:cover} and \sepcond. In either case the proof of
\thm{thm:independent} under \sepcond\ completes the argument.
\end{proof}

\subsection{Examples}
The normalized mass $M_f$ distinguishes reactions with the same
upper growth bound. The following examples illustrate the roles
of the growth index, the balance condition \balcond\ and the geometry.

\begin{example}
Besides the cubic in \prop{prop:cubic}, consider
$f(s)=s\sqrt{1+s^2}\log(2+s^2)$. Differentiating at infinity gives
$|f^{(j)}(s)|=O(|s|^{2-j}\log |s|)$ for $1\le j\le3$, so
\eqref{eq:dlz} holds with any $2<p_0<5$. Integration on
$[R/2,R]$ gives $M_f(R)\ge c\log R$ for large $R$ and the
matching upper bound follows by integration on $[0,R]$.
Here $r=2$ and oddness gives \balcond.
\end{example}

\begin{example}\label{ex:balance}
Condition \balcond\ also permits a persistent pointwise imbalance.
Let $0<\eta<1$ and $0\le\zeta\le1$ be smooth on $(0,\infty)$,
zero below $1$ and one above $e$. Put
\[
 f(s)=s^3+\eta |s|^3\zeta(|s|)\sin((\log|s|)^2)
       \quad(s\ne0),\qquad f(0)=0 .
\]
Then $sf(s)\ge0$ and \eqref{eq:dlz} holds with any $3<p_0<5$.
Indeed on $x>e$ the $j$th derivative of
$x^3\exp(\ii(\log x)^2)$ is $x^{3-j}\exp(\ii(\log x)^2)$
times a polynomial of degree at most $j$ in $\log x$.
Here $I_f(R)=R^4/2$, whereas
\[
 I_+(R)-I_-(R)=O(1)+2\eta\int_1^{\log R} e^{4u}\sin(u^2)\dd u
                         =O(R^4/\log R).
\]
For the last estimate write $\sin(u^2)=-(\cos(u^2))'/(2u)$,
integrate by parts and split the remaining integral at
$\frac12\log R$. Thus \balcond\ holds even though
$(g_+-g_-)/(g_++g_-)$ has both $\eta$ and $-\eta$ as limit points.
\end{example}

\begin{example}
For $f(s)=s_+^4$ the function is $C^3$ and $M_f(R)=R^2/5$.
The limiting coefficients are $1,0$ and \prop{prop:unequal}
gives the positive sign on the left of the equation.
For $f(s)=s^2\zeta(s)$ with $0\le\zeta\le1$ smooth, zero on
$(-\infty,0]$ and one on $[1,\infty)$, we have instead
$M_f(R)\to1/3$. The logarithmic coefficients in \eqref{eq:cpm}
are $1,0$. Starting from the coefficient $1/2$ in \cor{cor:firstk},
we obtain $\mathcal P(0)$ by \prop{prop:zero} and then interpolate
without an extra term by \lem{lem:chord}. Both examples are covered
without an
external optical theorem for a boundary neighborhood or for any
GCC region in a spherical shell.
\end{example}

\begin{example}
Consider the domain inside a nonspherical ellipsoid and outside
a smaller nonspherical ellipsoid strictly contained in it. Each
defining quadric is irreducible over $\C$ since its homogenization
has rank four, and its top form is not proportional to
$\mathfrak q$. The polynomial condition of \thm{thm:independent}
therefore applies despite the inner obstacle. The principal axes
of the two ellipsoids need not be aligned.
\end{example}

\subsection{Conclusion}
The duration $T=8L$ is determined by linear observability and,
for one sign of forcing, the existence of a solution of
\eqref{eq:positive}. All choices depending on the endpoint states
fit within that time. The argument gives no optimal time or
uniform cost estimate.

Theorem~\ref{thm:independent} covers the full boundary-neighborhood
problem and the cubic equation under GCC. The residual set in
\thm{thm:residual} is dense, though the Baire argument supplies
no membership test for a given smooth boundary. For arbitrary
smooth domains and general reactions, both reductions in
\cor{cor:general} use \cite{PW} only to obtain \sepcond. Peng
and Wu use their Theorem~D on formal optical action in the proof
of periodic nullity \cite[\S21.6, Proposition~21.6, pp.~88--89]{PW}.

\appendix
\section{An independent optical argument for polynomial walls}\label{app:optics}

We prove \pwp\ for two classes of chains. The argument uses the
dependence of the flight time on the normalization of a line
direction. A nonzero constant action would express a square root
in terms of contact points and unnormalized directions. We will
embed a field containing these data in a Laurent series field
where that square root cannot exist.

Recall $\mathfrak q(X)=X_1^2+X_2^2+X_3^2$. We complexify all
formal series and use the bilinear scalar product. At a contact
we consider real formal graphs satisfying
\begin{equation}\label{eq:poly}
 \begin{gathered}
 F(P)=0,\qquad F\in\R[X_1,X_2,X_3]\text{ irreducible over }\C,\\
 F=0\text{ has a nonsingular real patch},\qquad
 \mathfrak q\nmid F_e,\quad e=\deg F ,
 \end{gathered}
\end{equation}
where $F_e$ is the top homogeneous part of $F$. We require
$F(P)=0$ as a formal identity on the graph. The condition is
invariant under real Euclidean motions.

For the following proposition we assume, as in \sect{sec:formal},
that a chain of $m$ transverse reflections followed by one fixed
Euclidean isometry $g(X)=OX+b_0$ induces the formal identity in
all four local coordinates of the oriented input line.

\begin{proposition}\label{prop:poly}
For a transverse formal chain in dimension three as in
\sect{sec:geometry}, the conclusion \pwp\ holds if all but at most
two contacts satisfy \eqref{eq:poly}. Exceptions are counted with
multiplicity. It also holds if all contacts are on concentric
spheres.
\end{proposition}

\begin{proof}
We reduce the claim to a field embedding, construct the embedding
at one contact and extend it through the polynomial contacts from
both sides. For concentric spheres we use conservation of angular
momentum instead.

\parthead{Step 1. A constant action}
If $m=0$, a fixed isometry preserving every nearby oriented line
has linear part $I_3$ and translation parallel to every direction,
hence zero. For $m\ge1$ we differentiate $\mathfrak A$ in \pwp.
The terms with $dP_j$ vanish because $u_{j-1}-u_j$ is normal.
Those with $du_j$ for $0<j<m$ vanish since $P_{j+1}-P_j$ is a
multiple of $u_j$ and $u_j\cdot du_j=0$. Thus
\[
 d\mathfrak A=P_1\cdot du_0-g(P_m)\cdot d(Ou_m)=0 .
\]
Indeed $Ou_m=u_0$ and $g(P_m)$ lies on the first line. Thus
$\mathfrak A$ is a real constant $c$. Suppose $c\ne0$.

Choose any incoming segment with direction $u_j$ and use
orthonormal coordinates in which $(u_j)_3$ has nonzero constant
term. Let
\[
 \kappa=1/(u_j)_3,\qquad w_l=\kappa u_l,\qquad
 w_j=(a,b,1),\qquad \kappa^2=1+a^2+b^2 .
\]
The unnormalized vectors $w_l$ propagate by the same reflections
and satisfy $Ow_m=w_0$. Thus any subfield of the complex formal
fraction field containing all $P_l$ and $w_l$ contains
\begin{equation}\label{eq:root}
 \kappa=\frac{\sum_{l=1}^m(w_{l-1}-w_l)\cdot P_l-(Ow_m)\cdot b_0}{c}.
\end{equation}
We will embed a field containing these data in a Laurent series
field $\mathcal L((T))$ so that $1+a^2+b^2$ maps to $T$. This
contradicts \eqref{eq:root} since every nonzero square in
$\mathcal L((T))$ has even $T$-adic order.

\parthead{Step 2. Starting at an arbitrary contact}
We regard the list as cyclic with a specified link $g$ from the
last line to the first. Choose a starting contact, one of the
exceptions if there is any, and use its incoming direction in
Step~1. Let $P,n$ be its position and a nonzero normal obtained
from the graph, and put $J_0=\C(P,n)$.

The two graph coordinates and the incoming slopes $a,b$, centered
at their reference values, form four independent formal coordinates.
Indeed, each preceding reflection is locally invertible on lines
by the same transverse implicit equation in reverse. At this contact
a point on the graph and the direction determine the line, and
conversely the transverse line determines its contact and direction.
Thus $P,n$ depend only on the graph variables. Clearing denominators
and comparing coefficients in the two independent slope variables
shows that $a,b$ are algebraically independent over $J_0$.

Let $\mathcal L$ be an algebraic closure of $J_0(a)$. We map $b$
to a root in $\mathcal L[[T]]$ of $b^2=T-1-a^2$ with nonzero
constant term. The root exists by recursive solution and is
transcendental over $J_0(a)$ since $T$ is. Thus we have an embedding
of $J_0(a,b)$ in $\mathcal L((T))$ sending $1+a^2+b^2$ to $T$.

We call the constant term of a series in $\mathcal L[[T]]$ its
\emph{reduction}. The reductions of $P,n$ are unchanged. The
reduced incoming direction represents a generic point of the
projective conic $\mathfrak q=0$ over $J_0$. That is, in a
direction chart its coordinates have transcendence degree one
over $J_0$ and satisfy only the conic relation. Indeed $a$ is
transcendental over $J_0$ and the rank-three form is irreducible.
The reflection
\[
                 w\longmapsto w-2n(n\cdot w)/(n\cdot n)
\]
is defined over $J_0$ since $n$ is a real graph normal. It is
invertible and preserves $\mathfrak q$. Thus the reduced outgoing
direction is also generic over $J_0$. Both reduced vectors are
nonzero.

We next verify genericity of the two reduced lines over $\C$.
In a direction chart a null line is specified by a point of the
conic and two free intercept coordinates. We call the line generic
when these coordinates have transcendence degree three over $\C$.
The position $P$ has transcendence degree two or three since its
graph contains two independent coordinates.

If $P$ has transcendence degree three, the point and direction together have
transcendence degree four. Recovering $P$ from the line requires
at most one more coordinate, so the line has transcendence
degree three. If $P$ has transcendence degree two, it is a generic point of an irreducible
surface with nonzero gradient there in characteristic zero. A
generic null direction over $\C(P)$ is transverse since the conic
lies in no projective line. Thus the line is not contained in the
surface and $P$ is algebraic over the line. Again each line has
transcendence degree three. A fixed Euclidean motion preserves
this property.

\parthead{Step 3. Continuing through a contact satisfying \eqref{eq:poly}}
Suppose we have embedded the field of data accumulated so far.
Let the current line have a power series anchor $X$ and direction
$w$ with nonzero reduction $\bar w$ and generic reduced line.
We can use an intercept with a coordinate plane as anchor, taking
a component of $w$ with nonzero reduction. The leading coefficient
of the restriction
\[
                        F(X+t w)
\]
has nonzero reduction because $\mathfrak q\nmid F_e$ and the reduced
direction is generic on the conic. For \emph{any} root $t_0$ of
the reduced polynomial put $P'=\overline X+t_0\bar w$. The pair
$(P',[\bar w])$ recovers the reduced line and so has transcendence
degree at least three over $\C$. On the surface $F=0$ the point
$P'$ has transcendence degree at most two, and the direction on
the conic has transcendence degree at most one over $\C(P')$.
Thus $P'$ is generic on the irreducible surface and $[\bar w]$
is generic on the conic even over $\C(P')$. It follows that
\[
 \nabla F(P')\ne0,\qquad \mathfrak q(\nabla F(P'))\ne0,\qquad
                         \nabla F(P')\cdot\bar w\ne0.
\]
The middle inequality uses the nonsingular real patch and the
last uses the fact that the conic lies in no projective line.
All reduced roots are therefore simple and finite. Each lifts
uniquely to $\mathcal L[[T]]$ by dividing at each order by the
nonzero derivative. Since the degree has not dropped, the
restriction splits completely over $\mathcal L((T))$.

The \emph{actual} intersection parameter is algebraic over the
accumulated field. Its minimal polynomial divides the restriction
$F(X+t w)$. We extend the embedding by choosing a root of this
minimal polynomial under the embedding. This preserves all earlier
algebraic relations, including those from previous occurrences of
the same wall. At the actual contact, differentiating the graph
relation in its two independent coordinates shows that the graph
normal is parallel to the gradient, which is nonzero as a formal
vector. Reflection in that gradient gives a power series vector.
Its reduction is generic on the conic over $\C(P')$ by invertibility
of the reduced reflection. By Step~2 for a contact point of
transcendence degree two, the next reduced line is again generic.
The argument works in either direction along the chain.

\parthead{Step 4. The last intersection}
If $m=1$, Step~2 already provides the data. Otherwise we leave
the other exceptional contact to the end, or choose any different
contact to be last if there is no second exception. Starting on
both sides of the first chosen contact, we apply Step~3 until we
reach both lines incident to the last contact. At the specified
link we use $g$ or $g^{-1}$ according to the direction of
continuation. Each field extension is over \emph{all} earlier
data, including those from the other side.

In the actual formal fraction field the two final lines are
nonparallel. If they were parallel, reflection would preserve
or reverse the direction identically. Preservation contradicts
transversality. Reversal would require the incoming vector to be
parallel to the normal depending only on the two graph coordinates.
This contradicts the independent slope coordinates at that contact,
even when the reference direction is normal to the wall.
A nonzero $2\times2$ minor now recovers the intersection rationally
from the two lines. Its image may have a pole, which is allowed in
$\mathcal L((T))$. We have all the data in \eqref{eq:root}, a
contradiction.

\parthead{Step 5. Concentric spheres}
We place the origin at the common center and start at the first
contact in the original order, using the embedding of Step~2.
Along a line with anchor $X$ and direction $w$ the angular momentum
$J=X\times w$ is independent of the anchor and unchanged by
reflection in any sphere about the origin. Hence
\[
       \mathfrak q(J)=\mathfrak q(X)\mathfrak q(w)-(X\cdot w)^2
\]
is fixed through the entire chain before applying $g$. Its image
has nonzero reduction $-(P_1\cdot\bar w_0)^2$, since $P_1\ne0$ and
the initial reduced direction is generic on the conic over $J_0$.
For the next sphere of radius $R$ the discriminant of the quadratic
$\mathfrak q(X+tw)=R^2$, divided by four, is
\[
       (X\cdot w)^2-\mathfrak q(w)(\mathfrak q(X)-R^2)
                    =R^2\mathfrak q(w)-\mathfrak q(J).
\]
Its image is a power series with nonzero constant term, even
when the current position or direction has a pole. Both square
roots belong to $\mathcal L[[T]]$. Since $\mathfrak q(w)$ maps to
$T$, both intersection parameters belong after embedding to
$\mathcal L((T))$. As in Step~3 we extend the embedding using the
minimal polynomial of the actual parameter. Reflection is rational
with denominator $R^2$ at the new position. Repeating this procedure
embeds all the data in \eqref{eq:root} in $\mathcal L((T))$, a
contradiction.
\end{proof}

\begin{example}\label{ex:ramify}
The condition $\mathfrak q\nmid F_e$ in \eqref{eq:poly} matters
for the splitting argument in Step~3. For instance take
$F(X)=\mathfrak q(X)^3-X_3^4-1$, which is smooth at $(1,0,0)$.
In coordinates $U=X_1+\ii X_2$, $V=X_1-\ii X_2$, $Z=X_3$, the
polynomial $(UV+Z^2)^3-Z^4-1$ is irreducible over $\C(V,Z)$ as
a polynomial in $U$, since $Z^4+1$ has simple zeros and is not a
cube. Its coefficients are relatively prime in $\C[V,Z]$.
Take $X_3=0$, $w_3=1$, $\mathfrak q(w)=T$, $d=X\cdot w$ and
$q=\mathfrak q(X)$. The restriction is
$(Tt^2+2dt+q)^3-t^4-1$. With $T=s^2$, $t=s^{-3}z$, multiplication
by $s^{12}$ gives constant term $z^4(z^2-1)$ for $d,q$ regular at
zero. Its simple roots $\pm1$ lift to branches with leading order
$T^{-3/2}$ for $t$. Thus complete splitting over integer Laurent
series cannot be inferred for a general wall by this method.
\end{example}

\section{A positive solution for a compactly supported coefficient}\label{app:bridge}

We construct $H_+$ in \eqref{eq:positive} for nonzero
$0\le\theta\in C_c^\infty(\Om)$. We need positivity only where
$\theta>0$, but the nonlocal part of $PH_+$ must have the form
$\theta a$ with $a\ge0$. We start the motion slowly, join two
nearly stationary states by a local control and smooth the joins
by convolution in time.

Let $A=-\Delta_D$, $b=\theta$, $K=\supp b$, $\phi=A^{-1}b$ and
\[
 S_0(s)=A^{-1/2}\sin(s\sqrt A),\qquad C_0(s)=\cos(s\sqrt A).
\]
By the spectral theorem $S_0(s)b$ is uniformly bounded in
$D(A)=H^2\cap H^1_0$, hence in $C(\overline\Om)$ by Sobolev
embedding. Fix $0<d<\dist(K,\partial\Om)$. By finite propagation
and the three-dimensional Kirchhoff formula, for $x\in K$ and $0<s<d$,
\[
 S_0(s)b(x)=\frac{s}{4\pi}\int_{\mathbb S^2} b(x+se)\dd e\ge0.
\]
If $b(x)>0$ this is positive for small $s$. For every $x\in K$
the ball of radius $d/2$ around $x$ contains an open ball where
$b>0$. Thus by continuity and compactness,
\begin{equation}\label{eq:firstpositive}
 \inf_{x\in K}\int_0^{d/2}S_0(s)b(x)\dd s=c>0 .
\end{equation}

\parthead{The initial interval}
For an integer $m\ge2$ and $S_*>2$ put $F(t)=(t/S_*)^m$ and
\begin{equation}\label{eq:slow}
 h(t)=\int_0^t F(t-s)S_0(s)b\dd s,\qquad 0\le t\le S_* .
\end{equation}
Then $h[0]=0$ and $Ph=F(t)b$. We show that $m$ can be fixed
independently of $S_*$ so that $h(t,x)>0$ for $0<t\le S_*$
wherever $b(x)>0$.

For $0<t\le d$ positivity follows from the spherical average
formula. For $t>d$ write $\lambda=m/t$. In the quotient $h(t)/F(t)$
the integral over $[0,d/2]$ contributes at least
$c(1-d/(2t))^m$ by \eqref{eq:firstpositive}. The part from $d$
to $t$ is bounded in absolute value by $Ct(1-d/t)^{m+1}/(m+1)$.
The ratio of this bound to the positive contribution is at most
$C(c\lambda)^{-1}\exp(-\lambda d/2)$. Fix $\Lambda$ so that the
ratio is less than one for all $\lambda\ge\Lambda$.

For $0<\lambda\le\Lambda$ we use $S_0(s)b=-\partial_s C_0(s)\phi$.
Integrating by parts and using the spectral formula for the
resolvent, we obtain
\begin{align*}
 h/F&=\phi-\int_0^\infty\lambda(1-\lambda s/m)_+^{m-1}
                                      C_0(s)\phi\dd s,\\
 (A+\lambda^2)^{-1}b
     &=\phi-\int_0^\infty\lambda e^{-\lambda s} C_0(s)\phi\dd s .
\end{align*}
After the substitution $u=\lambda s$, both probability densities
dominate $(1-u/m)_+^m$, whose integral is $m/(m+1)$. Thus their
$L^1$ distance is at most $2/(m+1)$ and the two expressions differ
in $D(A)$ by at most $2\|\phi\|_{D(A)}/(m+1)$. The resolvent
$(A+\lambda^2)^{-1}b$ is strictly positive on $K$ by the strong
minimum principle on each component meeting $K$. The lower bound
is uniform on $[0,\Lambda]\times K$ by continuity in $D(A)$ and
Sobolev embedding. We may therefore fix one sufficiently large $m$.

\parthead{The joining interval}
With this $m$, on $S_*-2\le t\le S_*$ we have
\begin{equation}\label{eq:nearsteady}
 \nn{h(t)-\phi}_{D(A)}+\nn{h_t(t)}_{D(A)}\le C_m/S_*.
\end{equation}
Indeed, integrating by parts in \eqref{eq:slow} gives
$h=F\phi-\int_0^t F'(t-s)C_0(s)\phi\dd s$. Integrating by parts
again using $C_0=\partial_s S_0$ bounds this integral in $D(A)$
by $C F'(t)$ since $F'(0)=0$ and $F''\ge0$. Direct differentiation
gives the same bound for $h_t$. On this interval we have
$1-F(t)\le 2m/S_*$ and $F'(t)\le m/S_*$.

Fix $\ell_*>\gc(W)$ with $\gc(W)<l_0<l_1<\ell_*$ as in
\sect{sec:analysis}. On $[S_*,S_*+\ell_*]$ we solve $Ph=b+g_*$
to join $h[S_*]$ to $(h(S_*),-h_t(S_*))$. After subtracting the
steady state $\phi$, this is a free linear control problem between
states of $\HH$ norm $O(1/S_*)$. By \lem{lem:hum} and
\eqref{eq:nearsteady} the local source $g_*$ in $\omega_0$ and the
connecting wave satisfy
\[
 \nn{g_*}_{L^2_{t,x}}+
 \sup_{S_*\le t\le S_*+\ell_*}\nn{(h(t)-\phi,h_t(t))}_\HH
       \le C/S_* .
\]
On $[S_*+\ell_*,2S_*+\ell_*]$ we use the time reversal of
\eqref{eq:slow}. The resulting wave has duration $T_0=2S_*+\ell_*$
and zero states at both ends. We extend it by zero to the line.
Put $a_0(t)=F(t)$ on $[0,S_*]$, $a_0(t)=1$ on
$[S_*,S_*+\ell_*]$, $a_0(t)=F(T_0-t)$ on $[S_*+\ell_*,T_0]$
and $a_0(t)=0$ elsewhere. Both traces agree at every join, so
$Ph=a_0 b+g_*$ in distributions.

\parthead{Positivity across the join}
Choose a smooth nonnegative probability density $\varrho$ supported
in $[-1,1]$ and strictly positive on $(-1,1)$. We convolve $h,a_0,g_*$
in time with $\varrho$ to obtain $H_+,a,g_H$. Whenever $[t-1,t+1]$
meets the joining interval it lies in $[S_*-2,S_*+\ell_*+2]$.
There
\[
 A(H_+-\phi)=(a-1)b+g_H-\varrho''*(h-\phi)
\]
has $L^2_x$ norm $O(1/S_*)$ by \eqref{eq:nearsteady}, the energy
estimate on the joining interval and Cauchy--Schwarz in time.
By elliptic regularity and Sobolev embedding, $H_+>0$ on $K$ for
large $S_*$. At other times in $(-1,T_0+1)$ the convolution samples
a positive part of the initial interval or its reversal, so
$H_+>0$ where $b>0$. For every sufficiently large prescribed $L$
we take $S_*=(L-\ell_*-2)/2$ and translate by one in time to obtain
\eqref{eq:positive} on $[0,L]$. All parameters can be fixed before
either endpoint state is given.

\section{Integrability of continuous energy solutions}\label{app:unique}

Fix a finite interval and suppose that $u$ satisfies \eqref{eq:wave}
in distributions with $\one_\omega g\in N$, $u[\cdot]\in C\HH$
and homogeneous Dirichlet condition. We prove that $f(u)\in N$ and
$u\in S$. Every control in \eqref{eq:goal} gives such a force.

For $p\le3$ we have $f(u)\in N$ by the Sobolev embedding
$H^1_0\hookrightarrow L^6$. Suppose $3<p<5$ and set
\[
 \alpha_0=(p-3)/2,\qquad
 \frac1{m(\alpha)}=\frac12+\frac{\alpha}{3}.
\]
Initially $f(u)\in L^1 L^{m(\alpha_0)}$ since $m(\alpha_0)=6/p$.
We improve the exponent in finitely many steps. Suppose
$f(u)\in L^1 L^{m(\alpha)}$ for some $0\le\alpha\le\alpha_0$.
For dyadic $R\ge1$ let $P_R$ be the orthogonal spectral projection
of $\sqrt{-\Delta_D}$ onto $[R,2R)$. Interpolating the $L^2$
bound and the $L^6$ Sobolev bound for $P_R$ and then dualizing gives
\[
 \nn{P_R h}_2\le C R^\alpha\nn{h}_{m(\alpha)}.
\]
Already at the first step the source is in $L^1 H^{-1}$, so we
may test the distributional equation against Dirichlet eigenfunctions
by density in $H^1_0$. The projected equation has source norm in
$N$ at most $C R^\alpha$. We divide the time interval into at most
$1+C R^\alpha$ pieces on each of which this norm is at most one.
At each left endpoint we use the energy of the \emph{given}
solution, bounded independently of $R$. Applying \eqref{eq:wavebound}
on each piece and summing, we obtain
\[
 \nn{P_R u}_{L^4 L^{12}}^4\le C R^\alpha,\qquad
 \nn{P_R u}_{L^\infty L^2}\le C R^{-1}.
\]
Put $\delta=(5-p)/10$, $b=\alpha+\delta<1$, $B=4+b$.
Combining four powers of the $L^4 L^{12}$ norm with $b$ powers of
the $L^\infty L^2$ norm gives
\[
 \nn{P_R u}_{L^B L^{q_b}}^B\le C R^{-\delta},
 \qquad \frac1{q_b}=\frac{4/12+b/2}{B}
                   =\frac16-\frac{1-b}{3B}.
\]
The $B$th roots are summable over dyadic $R$, and the frequencies
below one span a finite-dimensional space. The sum agrees with
$u$ by its $L^2$ expansion, so $u\in L^B L^{q_b}$. Interpolating
with $L^\infty L^6$ if $p>B$, or using the finite time interval if
$p\le B$, we obtain
\[
 u\in L^p L^q,\qquad
 \frac1q=\frac16-\frac{1-b}{3\max(p,B)} .
\]
It follows that $f(u)\in L^1 L^{m(\alpha')}$ with
\[
 \alpha'=\max\left(0,\alpha_0-\frac{p(1-b)}{\max(p,B)}\right)
          \le \max\left(0,\alpha-\frac{5-p}{5}\right).
\]
Indeed $1-p/\max(p,B)\le (5-p)/5$ and $b=\alpha+(5-p)/10$.
After finitely many steps we reach $\alpha'=0$, so $f(u)\in N$.

In both ranges of $p$, testing against each eigenfunction gives
the Duhamel formula for $Pu=\one_\omega g-\theta f(u)\in N$.
By \eqref{eq:wavebound}, $u\in S$. Uniqueness of trajectories in
\sect{sec:trajectories} thus gives uniqueness in the continuous
energy class. This argument requires no nonlinear energy identity.

\section{Reduction to the measure of periodic rays}\label{app:periods}

We give a second way to obtain enough families for the proof of
\cor{cor:general}. It uses only the following consequence of
\cite[Theorem~B, p.~2]{PW} for smooth three-dimensional domains.
\begin{equation}\tag{P}\label{eq:null}
\begin{gathered}
 \text{On every bounded connected smooth domain in $\R^3$, the regular}\\
 \text{periodic states have measure zero on the collision section.}
\end{gathered}
\end{equation}
The collision section consists of boundary points $X$ paired with
outgoing unit velocities $v$ directed into the domain. Its measure
is $|\nu(X)\cdot v|\dd S_X\dd S_v$. A period consists of finitely
many positive flights with open segments inside the domain,
transverse first hits, specular reflection and return to the same
point and velocity. These are the conventions of \cite{PW}.
We use \eqref{eq:null} on auxiliary smooth domains. The wave
equation and the observation region stay fixed.

To apply \eqref{eq:null} we need a set of actual returns of positive
measure. If the required families did not exist, the freedom to
choose directions in \eqref{eq:cover} would give such a set.
We first show how to incorporate a fixed closing isometry into
an ordinary collision map.

\subsection{Realizing a closing motion by plane reflections}
Consider a smooth local chain of $m\ge1$ transverse reflections
on surface patches, possibly repeated. Write $X_i$ for the contact
points, $u_{i-1},u_i$ for the incoming and outgoing unit velocities
at $X_i$ and $\mathcal R_i$ for the reflection maps on oriented
lines. Assume the flights between successive contacts have positive
length. We use Lebesgue measure in any smooth chart of oriented
lines. Each $\mathcal R_i$ is a local diffeomorphism since we can
take the point and incident velocity as coordinates and reverse
the reflection.

\begin{lemma}\label{lem:fold}
Assume \eqref{eq:null} and fix an isometry $g$. The set of input
lines for which
\begin{equation}\label{eq:lastflight}
 Dg\,u_m=u_0,\qquad g^{-1}X_1=X_m+d_m u_m
 \quad\text{for some }d_m>0
\end{equation}
has measure zero.
\end{lemma}

\begin{proof}
Suppose the set of lines satisfying \eqref{eq:lastflight} has
positive measure. We choose a density point without normal incidence
at any hit. The excluded condition has codimension two in the point
and velocity coordinates at a hit. Near this reference line we will
realize $g\mathcal R_m\cdots\mathcal R_1$ by a return in a single
smooth bounded connected domain. Only the center of the construction
uses the lengths in \eqref{eq:lastflight}.

\parthead{Step 1. Directions of the new segments}
Using the data of the reference line, put $X_{m+1}=g^{-1}X_1$,
so $X_{i+1}=X_i+d_i u_i$ with $d_i>0$ for $1\le i\le m$.
We will place copies of the original patches at vertices $P_i$ by
\[
 F_i(X)=P_i+O_i(X-X_i).
\]
Choose $O_i\in O(3)$ for $1\le i\le m$ and set $P_{m+1}=P_1$,
$O_{m+1}=O_1Dg$. Thus $F_{m+1}=F_1g$. Between $P_i$ and $P_{i+1}$
we want a group of straight segments of total length $d_i$ whose
intervening plane reflections compose to $F_{i+1}F_i^{-1}$.

Each group begins with direction $O_i u_i$ and ends with
$v=O_{i+1}u_i$. A turn from $e$ to $e'$ uses a reflection with
normal parallel to $e-e'$. We keep consecutive directions
nonparallel. We insert twelve unit directions containing the
vertices of a regular tetrahedron centered at zero, with any
four in the list affinely independent. We first rotate the
tetrahedron to avoid directions parallel to the first and last
ones, then add directions avoiding finitely many planes and points
at each choice.

Let $A$ be the product of the linear reflections up to and including
the turn to $v$. Then $O_{i+1}O_i^T A^{-1}$ fixes $v$. On
$v^\perp$ it is a product of at most two reflections. To realize
one with normal $n\perp v$, choose directions $a,b$ in
$\operatorname{span}(v,n)$ with $v,a,b$ pairwise nonparallel.
The product of the three turns $v\to a\to b\to v$ fixes the
orthogonal complement of this plane and on the plane has determinant
$-1$ and fixes $v$. This gives the required reflection with three
transverse impacts. The full list now has linear part $O_{i+1}O_i^T$.
At $P_i$ the two directions are the images of the original pair
under $O_i$, also at $P_1$ by \eqref{eq:lastflight}.

\parthead{Step 2. Lengths and incidence}
Index all segments cyclically by $j$, with directions $e_j$, lengths
$l_j$ and starting vertices $Y_j$. Let $I_i$ be the index set of
group $i$, whose first vertex is $P_i$. The system
\begin{equation}\label{eq:foldlength}
 l_j>0,\qquad \sum_{j\in I_i}l_j=d_i,\qquad
 \sum_j l_j e_j=0
\end{equation}
is feasible. We can first give each group zero displacement.
Assign small positive lengths to all segments outside its
tetrahedron. The remaining four lengths solving the total length
and displacement equations are then positive by the strict
barycentric inequalities. In subsequent perturbations we preserve
each group's total length and the total displacement of the cycle.

We can avoid every incidence of $Y_a$ with the supporting line
of a nonincident segment $j$. The two arcs from $Y_{j+1}$ to
$Y_a$ and from $Y_a$ to $Y_j$ are nonempty. After dropping $j$,
at least one of the arcs, say $C$, still contains four affinely
independent directions from a single twelve-element list. For
the other arc $D$ the unwanted condition is
\[
 \operatorname{proj}_{e_j^\perp}\sum_{k\in D}l_k e_k=0 .
\]
We can correct any small change of lengths on $D$ and $j$ that
preserves the group totals by adjusting those four lengths on
$C$ with their sum unchanged. This restores closure and preserves
positivity.

If the segment of $D$ adjacent to $j$ lies in the same group as
$j$, we exchange length between these two nonparallel segments.
The projection changes. If $D$ contains an entire group, we
exchange length within it between two directions with distinct
projections. In the remaining case $D$ lies in the single
neighboring group at one end of $j$. Either two projections
differ or all equal the nonzero one adjacent to $j$, in which
case the incidence is impossible. Thus each forbidden condition
cuts out at most a proper affine subspace of the solution space
in \eqref{eq:foldlength}. Avoiding this finite union leaves the
vertices distinct and at positive distance from all nonincident
segments.

\parthead{Step 3. A smooth domain}
At each added vertex we place the specified reflecting plane
through that vertex. The affine product in group $i$ carries
$P_i+d_i O_i u_i$ to $P_{i+1}$. Indeed each turn fixes its vertex
and maps the remaining displacement to the remaining length times
the next direction. The product agrees with $F_{i+1}F_i^{-1}$ on
this point and has the same linear part. Thus the two maps agree
on all of space. Reflection at a plane acts by that plane isometry
on every nearby oriented line meeting it.

Choose disjoint small balls at the vertices missing all nonincident
segments. In each ball we realize the patch as part of the boundary
of a smooth obstacle. In coordinates flattening the patch, both
incident segments except for their common endpoint lie strictly
below the plane locally. We take a small ball above the plane,
tangent at the origin. We multiply its lower graph by a smooth
cutoff with values in $[0,1]$. In tangential coordinates the cutoff
is zero near the origin and one outside half the radius. The modified
ball lies above the plane with the required flat patch. We pull
back and remove all these closed obstacles from a large ball.
The result is smooth, bounded and connected, since paths can be
diverted along disjoint exterior collars of the obstacles. Interior
crossings of the segments present no problem.

By clearance away from the vertices and transversality near them,
the prescribed hits are transverse first hits also for nearby lines.
With incoming lines at $P_1$ as coordinates, the return map is
\[
 (F_{m+1}\mathcal R_m F_m^{-1})\cdots
 (F_2\mathcal R_1 F_1^{-1})
 =F_1g\mathcal R_m\cdots\mathcal R_1F_1^{-1}.
\]
Passage to the outgoing collision section is a smooth change of
coordinates with positive measure density. The lines satisfying
\eqref{eq:lastflight} near the density point therefore give a set
of regular periodic states of positive measure on this one domain,
contrary to \eqref{eq:null}.
\end{proof}

\subsection{Open families with enough directions}
The closing isometry $g(X)=R^T(X-a_0)$ is the inverse of the
forward motion in \eqref{eq:motion}. It may vary from one
exceptional line to another. To use \lem{lem:fold} we must extract
a single motion from a hypothetical loss of all usable directions.
We discard closed sets of lines so that the retained families
are open as in \defn{def:family}.

\begin{proposition}\label{prop:periods}
Assume \eqref{eq:null}. On any smooth bounded $\Om\subset\R^3$
satisfying GCC with $W$, for every $L>\gc(W)$ there is a countable
collection of regular families satisfying \eqref{eq:cover} and
\sepcond. Consequently \eqref{eq:null} suffices for the conclusion
of \cor{cor:general}.
\end{proposition}

\begin{proof}
We first identify the closed sets to discard. We then show that
discarding too many lines would contradict \lem{lem:fold}, treating
the case of zero closing length separately.

\parthead{Step 1. Closed exceptional sets}
We start with the regular local families of \sect{sec:visits}.
Shrink each chart so that on each segment we can take line
coordinates using a fixed plane transverse to the reference line
and meeting the interior of that segment. The line coordinates on
different segments are related by local diffeomorphisms. Consider
two segments separated by $m\ge2$ hits in flight order, with the
notation of \lem{lem:fold}. From a point $x$ on the first segment
with unit direction $v=u_0$, the position on the last at elapsed
time $h$ is
\[
 q(h,x,v)=Q^0+hV,\quad V=u_m,\quad
 Q^0=X_m-\left(|X_1-x|+\sum_{i=1}^{m-1}d_i\right)V,
 \qquad d_i=|X_{i+1}-X_i|.
\]
Here $Q^0,V$ depend smoothly on $(x,v)$. We differentiate in the
two angular variables at fixed $x$ using the unit sphere metric,
then evaluate at $x$ on the chosen transverse plane. With the
Hilbert--Schmidt inner product set
\begin{equation}\label{eq:linetests}
\begin{aligned}
 R&=Vv^T+D_vV(I_3-vv^T),&
 h_*&=-\tfrac12\langle D_vV,D_v Q^0\rangle,\\
 a&=Q^0+h_*V-Rx,&
 \Delta_*&=h_*-\sum_{i=1}^{m-1}d_i .
\end{aligned}
\end{equation}
On this chart of oriented lines we discard the relatively closed set
\begin{equation}\label{eq:closedlines}
 R^TR=I_3,\qquad d_{\rm line}(R,h_*,a)=0,\qquad \Delta_*\ge0 .
\end{equation}
We do so for all such pairs of segments in both time directions.

On the remaining open set \sepcond\ holds. Indeed, Steps~1 and~2
of the proof of \prop{prop:geom} through \eqref{eq:motion} use no
optical theorem. At a flat zero of \eqref{eq:bad} they give the
formal identities $V=R_0v$ and $Q^0=R_0x+a_0-h_0R_0v$ for
constants $R_0\in O(3)$, $a_0\in\R^3$ and $h_0>0$. These identities
persist on shifting to the chosen plane. For a fixed shift
$x\mapsto x+\alpha v$ within the segment, $V$ stays fixed and
$Q^0$ changes by $\alpha V$. We choose the shift taking the
reference point to the plane, then restrict to it. Since the
squared Hilbert--Schmidt norm of $D_v(R_0v)$ is two, the three
quantities $R,h_*,a$ have constant Taylor series there, and
$\Delta_*>0$ for two interior times. Such a line has been discarded.

Nonflat zeros give a null set as in Step~4 of the proof of
\prop{prop:geom}. For one contact, \eqref{eq:onehit} excludes
complete refocusing for almost every initial phase point without
using \eqref{eq:normals}. On any single segment the kernels are
pairwise distinct. Hence for a fixed initial phase point and a
second time at a collision or endpoint, each segment has at most
one matching first time. This removes only finitely many first
times per initial phase point. These sets are measurable by
continuity on the closed segments.

\parthead{Step 2. A single motion}
By \sect{sec:visits} we can cover almost every point of
$\Qm\times\Lambda$ by countably many open product charts of time,
interior position, unit direction and momentum length with
$\chi=1$ and the current segment fixed. For the retained families
the weaker coverage in \eqref{eq:cover} suffices. Fix a time in
one chart, with position ball $U\subset\Om$ and direction disk
$V_0\subset\mathbb S^2$. In this chart the tests in
\eqref{eq:closedlines} are independent of momentum length and
depend only on the oriented line of the current segment. Indeed,
the other segments are determined by the fixed forward and backward
sequence of transverse hits. The current segment can differ from
both tested segments.

Suppose that on a set of positions of positive measure in $U$
almost every direction in $V_0$ is discarded. For each such
position the finite union of closed sets covers $V_0$ and one
of them contains an open disk. Using a countable basis, we can
choose one test and one connected open disk $V_1\subset V_0$ with
\eqref{eq:closedlines} holding on $X\times V_1$ for a set
$X\subset U$ of positive volume. By continuity the condition for
a fixed disk can be checked on a countable dense subset. Since
the differential in \eqref{eq:closedlines} vanishes, the triple
$(R,h_*,a)$ is constant across $V_1$ for each fixed $x\in X$.

Take a density point $x_0\in X$. The cone of directions $V_1$
occupies a fixed positive fraction of each small ball about $x_0$.
Thus we can choose $y_0\in X$ in this cone, distinct from $x_0$.
For all $x\in X$ sufficiently close to $x_0$, the direction from
$x$ to $y_0$ belongs to $V_1$. This gives the same oriented line
at both points, with the segment between them inside $U$. Hence
the triple at $x$ agrees with that at $y_0$. We have one triple
on a product of positive measure, even when the set of positions
has empty interior.

Projection of $(x,v)$ to the oriented line is locally a coordinate
projection with one remaining coordinate along the line. A null
set of lines has null inverse image, also after changing to the
first of the two tested segments. Thus \eqref{eq:closedlines}
holds with the same triple on a set of input lines of positive
measure. For the fixed isometry $g(Y)=R^T(Y-a)$ we have
\begin{equation}\label{eq:closezero}
 Dg\,u_m=u_0,\qquad g^{-1}X_1=X_m+\Delta_* u_m .
\end{equation}
This follows from $Rv=V$ and \eqref{eq:linetests}.

\parthead{Step 3. A zero closing length}
By \lem{lem:fold} the subset where $\Delta_*>0$ has measure zero.
We may therefore restrict to a set of positive measure with
$\Delta_*=0$, so $gX_m=X_1$ there. At its density points the
differentials of $gX_m$ and $X_1$ coincide, since a nonzero
derivative of their difference would exclude an open cone of
increments. Each contact map has rank two in line coordinates.
Thus $Dg$ carries the tangent plane at $X_m$ onto the one at
$X_1$ and intertwines the two linear reflections.
By \eqref{eq:closezero} it follows that $Dg\,u_{m-1}=u_1$.

If $m=2$, the map on lines after the first reflection is a local
diffeomorphism, so the orthogonal matrix $Dg$ fixes $u_1$ on a set
of directions of positive area. Hence $Dg=I_3$. The constant
translation would equal $-d_1u_1$ for all these lines, which is
impossible.

If $m\ge3$, we remove both end contacts $X_1$ and $X_m$. For
the shortened chain from $X_2$ through $X_{m-1}$,
\[
 g^{-1}X_2=X_{m-1}+(d_{m-1}+d_1)u_{m-1}.
\]
The new input lines still have positive measure. This contradicts
\lem{lem:fold} with closing length $d_{m-1}+d_1>0$, even for
$m=3$.

We conclude that in each product chart almost every position has
a positive area of retained directions. By Fubini and the interval
of momentum lengths this gives \eqref{eq:cover}. We cover the
retained open sets of initial phase points by countably many
subcharts with compact closure inside them. By Step~1 each
satisfies \sepcond. Applying the proof of \thm{thm:independent}
under \sepcond\ proves the final assertion.
\end{proof}

\section*{Acknowledgment of AI assistance}
OpenAI Codex assisted in developing and checking the mathematical
arguments, reviewing the literature, drafting and revising the
manuscript, preparing the figures, and writing and running the
verification code. Google Antigravity (Neon XHigh) assisted with
the exposition of the proofs, proposed two additional diagrams
and helped prepare and run the scripts for building and checking
the manuscript.

\end{document}